\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=27mm,bottom=26mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.91]{helvet}
\usepackage{microtype,xcolor,fancyhdr,booktabs,titlesec,enumitem}
\usepackage[hyphens]{url}
\usepackage{hyperref,bookmark}
\newcommand{\paperbyline}{Eike Kiltz}
\newcommand{\paperaffiliation}{Ruhr University Bochum and Max Planck Institute for Security and Privacy}
\newcommand{\paperdate}{16 December 2026}
\newcommand{\papertitle}{Elliptic Curve Discrete Logarithms in $L[1/2,2]$ Time}
\title{\papertitle}
\author{\paperbyline}
\date{\paperdate}
\definecolor{ink}{HTML}{18324B}
\definecolor{accent}{HTML}{006858}
\definecolor{muted}{HTML}{395571}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
  pdftitle={Elliptic Curve Discrete Logarithms in L[1/2,2] Time},
  pdfauthor={\paperbyline},pdfsubject={Research preprint},bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1}
\fancypagestyle{first}{\fancyhead{}}
\titleformat{\section}{\large\sffamily\bfseries\color{ink}}{\color{accent}\thesection}{.65em}{}
\titleformat{\subsection}{\normalsize\sffamily\bfseries\color{ink}}{\color{accent}\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .6ex minus .4ex}{1.2ex plus .2ex}
\titlespacing*{\subsection}{0pt}{1.9ex plus .4ex minus .3ex}{.85ex plus .2ex}
\titlespacing*{\paragraph}{0pt}{1.4ex plus .3ex minus .2ex}{.6em}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=1.7em}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Arad}{A_{\mathrm{rad}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\bOne}{\mathbf{1}}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\OO}{\mathcal O}
\newcommand{\ee}{\mathbf e}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dd}{\operatorname{div}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\cc}{\mathcal C}
\newcommand{\bbP}{\mathbb P}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{D_*}
\newcommand{\bb}{\mathcal B}
\newcommand{\eee}{\mathrm e}
\newcommand{\R}{\mathbb R}
\newcommand{\wpv}{\mathcal W}
\begin{document}
\pdfbookmark[0]{Elliptic Curve Discrete Logarithms in L[1/2,2] Time}{title}
\thispagestyle{first}
\noindent{\small\sffamily\bfseries\color{accent}RESEARCH PREPRINT\hfill
  \normalfont\small\sffamily\color{muted}\paperdate}\par
\vspace{1.35em}
\noindent{\sffamily\bfseries\color{ink}\fontsize{23}{26}\selectfont
  Elliptic Curve Discrete Logarithms\\[2pt]
  in \boldmath$L[1/2,2]$ Time\par}
\vspace{.52em}
\noindent{\large\paperbyline}\par
\noindent{\small\color{muted}\paperaffiliation}\par
\vspace{.60em}
{\color{accent}\hrule height .65pt}
\vspace{.55em}
\begingroup\small
\noindent\textbf{Abstract.}
We compute discrete logarithms on arbitrary elliptic curves $E/\F_q$
in $L_q[1/2,2]$ bit time, improving Zhang's $L_q[1/2,\sqrt{12}]$ bound.
Given a prime factorization of $\#E(\F_q)$ or the order of the base
point $P$, our deterministic algorithm meets this worst-case time bound
using $2^{O(\sqrt{\log q})}$ working bits. Without order information, our Las Vegas
algorithm achieves the same time bound in expectation and uses at most
$L_q[1/2,1/2]$ working bits on every run.
\par
For $Q=[x]P$ with $P$ of known prime order $\ell$ and
$\log q=(\log\ell)^{O(1)}$, the deterministic bounds are $L_\ell[1/2,2]$
time and $2^{O(\sqrt{\log\ell})}$ working bits.
In the main case, $P$ and $Q$ give two generators of a subgroup
$H\subset E^4$ of order $\ell^2$ encoding $x$. We sum a product of four
theta functions over $[\ell]Z+H$. On small torsion grids, the zeros
of this sum reveal four linear equations from which we reconstruct
a polynomial determining $x$. We split the sum into two nested sums
of length $\ell$. Consistent scaling preserves cancellation and lets us
evaluate the outer sum using only $2^{O(\sqrt{\log\ell})}$ inner sums.
Large hidden constants currently make this attack impractical for
NIST P-256 and secp256k1.\par
\endgroup

\section{Introduction}\label{sec:intro}

Let $k=\F_q=\F_p[t_0]/(f)$, where $p$ is prime, $f$ is monic irreducible
of degree $m$ and $q=p^m$. We use the power basis of $k$. Let $E/k$ be
a nonsingular curve
\begin{equation}\label{eq:curve}
 E:\qquad y^2+a_1xy+a_3y=x^3+a_2x^2+a_4x+a_6
\end{equation}
with origin $O$. Given $P,Q\in E(k)$, we seek the least $x\ge0$ with
$[x]P=Q$ or report that none exists. We count bit operations on binary
inputs and take expectations over independent random bits for each
fixed input. Space counts the peak working bits on any execution prefix,
including suspended computations and any random bits still stored.
As $b\to\infty$, write
\[
 L_b[1/2,c]=\exp\!\left((c+o(1))\sqrt{\ln b\,\ln\ln b}\right).
\]

\begin{theorem}[Prime order]\label{thm:prime}
Suppose $\ell=\ord(P)$ is a given prime and $Q\in\langle P\rangle$.
For any fixed polynomial bound on $\log q$ in terms of $\log\ell$,
a deterministic algorithm computes the discrete logarithm in worst-case bit
time $L_\ell[1/2,2]$ using at most $2^{O(\sqrt{\log\ell})}$ working bits.
\end{theorem}

\begin{corollary}[General inputs]\label{cor:general}
Given $E,P,Q$ as above, a Las Vegas algorithm computes $\ord(P)$ and
either the least nonnegative logarithm or a determination of nonmembership
in expected bit time $L_q[1/2,2]$ using at most $L_q[1/2,1/2]$ working bits.
Given a prime factorization of either $\ord(P)$ or $\#E(\F_q)$, a deterministic
algorithm achieves the same time bound in the worst case with
$2^{O(\sqrt{\log q})}$ working bits.
\end{corollary}

The cofactor is unrestricted. Only integer factorization uses randomness.

\begin{remark}[Practical impact]
For standard 256-bit curves such as NIST P-256 and secp256k1,
the prime group order $\ell$ is close to $2^{256}$.
Ignoring the hidden factors in $L_\ell[1/2,2]$ gives
$\exp(2\sqrt{\ln\ell\,\ln\ln\ell})\approx 2^{87}$.
The hidden constants are large, so our bound does not imply a practical
attack. At this size, Pollard's rho method remains the most efficient
known classical algorithm for computing discrete logarithms on these curves.
\end{remark}

The main open problem is to reduce these constants enough to make the attack practical.

\subsection{Why two complete sums improve the constant}

Zhang gives each candidate $i$ a weight that vanishes unless $[i]P=Q$
\cite[Proposition~3.2 and Section~4.2]{Z}. We replace this test by a
sum of simpler terms. The zeros of the sum reveal $x$ through cancellation.

\emph{Encoding $x$ in a plane.}
For $\ell>3$ and $\ell\ne p$, Section~\ref{sec:plane} constructs planes
$V_X=\langle u(X),v(X)\rangle\subset\F_\ell^4$ that meet pairwise only
at zero and satisfy $V_X=V_X^\perp$ for the usual dot product.
Each coordinate has the form $a+bX$, so
$[a+bx]P=[a]P+[b]Q$ gives the generators $u(x)P,v(x)P$ of
$H\subset E^4$ without knowing $x$. Here $wP=([w_i]P)_{i=1}^4$.

\emph{Reading the zeros.}
By Lemma~\ref{lem:matrix}, $V_x$ is the kernel modulo $\ell$ of an
integer matrix $M$ with $MM^\top=\ell I_4$. Write $m_i$ for its rows.
The complete sum $S_{V_x}(Z)$ adds a product of four theta functions
over $[\ell]Z+H$ with compatible scales. Both generator indices run
independently over $\F_\ell$. For a point $T_r$ of prime order
$r>4$, $r\ne p,\ell$, Proposition~\ref{prop:descent} gives
\[
 S_{V_x}(zT_r)=0
 \quad\Longleftrightarrow\quad
 m_i\cdot z=0\pmod r\quad\text{for some }i,\qquad z\in\F_r^4 .
\]
Testing all $r^4$ points reveals the four hyperplanes. Since
$m_i\cdot m_i=\ell$, each determines $(m_i\cdot z)^2$ modulo $r$.
We reconstruct $F(W,z)=\prod_i(W-(m_i\cdot z)^2)$ over $\Z$ by
the Chinese remainder theorem without matching rows across primes.
Modulo $\ell$, $F(W,u(X))=W^4$ exactly when $u(X)\in V_x$.
The planes meet only at zero, so this singles out $X=x$
(Section~\ref{sec:recovery}).

\emph{Composing the sums.}
Sum first along $u(x)P$, then along $v(x)P$. The inner sums are
values of one theta function on a quotient of $E^4$. Their common
normalization preserves cancellation in the outer sum
(Sections~\ref{sec:lifts}--\ref{sec:complex}). By Theorem~\ref{thm:sum},
the outer sum needs only $2^{O(\sqrt{\log\ell})}$ such values, each
costing one inner sum. This leaves the leading constant unchanged.

\emph{From $\sqrt{12}$ to $2$.}
Both methods split an $n$-bit index into $d$ blocks of radix
$Y=B^g\approx2^{n/d}$. Here $n$ measures the bit length of $q$ for Zhang
and of $\ell$ for Theorem~\ref{thm:prime}. Omitting factors
$2^{O(\sqrt n)}$, the costs are
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
 & Interpolation points & Frequencies per point & Cost per frequency & Total\\
\midrule
Zhang & $Y^2$ & $Y^4$ & $n^{d/2}$ & $Y^6n^{d/2}$\\
This work & $1$ & $Y^2$ & $n^{d/2}$ & $Y^2n^{d/2}$\\
\bottomrule
\end{tabular*}
\end{center}
Zhang's multipliers reach $Y$ and enter the interpolation degree
quadratically \cite[(4.6), (5.2), (7.4)]{Z}. We absorb place values
into precomputed points via $[cB^j]P=[c]([B^j]P)$. A projection and a
trace keep the number of interpolation variables fixed
(Sections~\ref{sec:projection}--\ref{sec:variables}).

Expanding the denominator in Zhang's weight also introduces a series
index of size up to $Y^2$ \cite[(5.8), Section~6.2 and Proposition~8.1]{Z}.
This requires up to $2g$ base-$B$ digit levels. Our sum needs only
$g$, reducing the frequency count from $(B^2)^{2g}$ to $(B^2)^g$.
Balancing $\kappa n/d$ against $(d/2)\log_2 n$ in the logarithm of
$Y^\kappa n^{d/2}$ gives the constant $\sqrt{2\kappa}$. Thus the
change from $Y^6$ to $Y^2$ lowers the constant from $\sqrt{12}$ to $2$.

\subsection{Earlier subexponential algorithms}

On 28 October 2026, Akshima, Renas Bacho, Yu-Hsuan Huang, Eike Kiltz,
Aysan Nishaburi, Samin Nooripoor, Noah Tittelbach and Emiel Wiedijk
\cite{ABH} announced the first general-purpose classical subexponential
algorithm for elliptic curve discrete logarithms over prime fields.
For $p>3$ of bit length $b$, their initial result for prime-order curves
gave expected time $2^{O(b/(\log b)^{1/4})}$. The December revision
covers arbitrary cofactors when the order of $P$ is given
\cite[Corollary~2]{ABH}.

On 31 October 2026, Kaarel Kaarelson \cite[Theorem~1]{Kaa} released
an index-calculus algorithm for arbitrary group structure with expected
time $p^{2/h+o(1)}$ for each fixed integer $h\ge2$.

Liu, Zhang and Ren \cite[Theorem~1.1]{LZR} gave a deterministic version
of the Bochum approach. Assuming the Cauchy--Hermite Boolean tensor
contraction construction, they obtain worst-case time
$2^{O(b/\sqrt{\log\log b})}$ for prime-order curves over $\F_p$.
Under the same assumption, Saroha \cite{Sar} extended the result to
arbitrary elliptic curves over prime fields and included a membership test.

In a preprint dated 16 December 2026, released on GitHub on
15 December UTC, Kaiyi Zhang \cite[Theorem~1.2]{Z} obtained a deterministic
single-tape bound of $L_q[1/2,\sqrt{12}]$ over arbitrary finite fields. His working
notes \cite{ZCM} also propose the constant $\sqrt6$ for certain ordinary
curves with complex multiplication. Two posts on X on 16 December discuss
this improvement for special curves. Miller \cite{Mill} sketches a
two-dimensional scalar decomposition for $j=0$, including secp256k1.
Chai and Fan \cite[Appendix~A]{CF} state a deterministic
$L_p[1/2,\sqrt6]$ bound for ordinary prime-field families of bounded
CM discriminant with an $\F_p$-rational endomorphism-ring generator of bounded
odd degree. We do not use these proposed improvements.

\subsection{The cost of a complete sum}

Write $0\le j<\ell$ in $d$ radix-$Y$ blocks, each a row of $g$ base-$B$
digits, with $Y=B^g$. Following Zhang \cite{Z}, put
\[
 n=3+\lceil\log_2\ell\rceil,\qquad X_n=\sqrt{n\log_2 n},\qquad
 \D=2^{O(\sqrt n)}.
\]
The factor $\D$ may vary, with $\log_2\D=o(X_n)$. For
$d\asymp\sqrt{n/\log_2 n}$, \eqref{eq:parameters} gives
$g=O(\sqrt{\log n})$ and $\log_2Y=n/d+O(\sqrt n)$.

\emph{One frequency per column.}
For $B=\Arad^2+1$, represent a digit by
$v+\Arad w\bmod B$, carrying into the next column. Zhang's weights
sum to one over all representations of a column and depend only on
the sum of $v^2+w^2$ over its $d$ rows. A single table of $O(dB^2)$
entries therefore handles the whole column. Fourier inversion uses
one frequency per table, giving at most
$(B^2n^{O(1)})^g\le\D Y^2$ choices
(Appendices~\ref{app:weights}--\ref{app:tables}).

\emph{One interval per row.}
Fixing the first block where $j$ differs from $\ell$, starting at the
most significant end, restricts each row to an interval of length
at most $Y$. We smooth the two steps of its indicator at half-integers.
Every integer is at least $1/2$ from either step, so halving the smoothing
width eventually permits exact rounding. Each halving adds one correction
per endpoint,
giving $O(\log Y+\log n)$ terms per row (Appendix~\ref{app:interval}).
Expanding the $d$ tests gives at most $(C\sqrt{n\log_2 n})^d
\le\D n^{d/2}$ choices for an absolute constant $C$.

For each choice of frequencies and interval terms the remaining
Gaussian sum costs at most $\D$. The binary logarithm of the time
bound $\D Y^2 n^{d/2}$ is therefore
\begin{equation}\label{eq:balance}
 \underbrace{\frac{2n}{d}}_{\text{columns}}
 +\underbrace{\frac d2\log_2 n}_{\text{rows}}+O(\sqrt n).
\end{equation}
At $d\sim2\sqrt{n/\log_2 n}$ the two leading terms each contribute $(1+o(1))X_n$.
Processing the choices successively uses $\D$ working bits.

\subsection{Organization}

Sections~\ref{sec:digits}--\ref{sec:interpolation} evaluate one sum.
Sections~\ref{sec:plane}--\ref{sec:recovery} compose two sums and recover
$x$. Sections~\ref{sec:general}--\ref{sec:deterministic} handle general inputs
and deterministic sampling. Appendices~\ref{app:weights}--\ref{app:constant}
prove the numerical bounds.

\subsection*{Disclosure of AI use}
\addcontentsline{toc}{subsection}{Disclosure of AI use}
The author used GPT Astra 6.3 to help develop the algorithm and its
proofs, draft and revise the manuscript, and check the arguments and
complexity estimates. Most parts of the work have not been checked and
understood by a human.

\section{Encoding a complete sum}\label{sec:digits}

The task in this section is to sum over $0\le j<\ell$. We use Zhang's
notation for the digit parameters, changing the choice of $d$ to minimize
\eqref{eq:balance}. Set
\begin{equation}\label{eq:parameters}
\begin{aligned}
 a&=\lceil\sqrt n\rceil,&
 d&=\left\lceil\sqrt{4n/\lceil\log_2 n\rceil}\right\rceil,&
 g&=\lceil a/d\rceil,\\
 \Arad&=2^{\lceil n/(2a)\rceil},&
 B&=\Arad^2+1,& Y&=B^g .
\end{aligned}
\end{equation}
Then $B$ is odd, $\log_2 B=n/a+O(1)$ and $a\le gd<a+d$.
In particular $Y^d\ge B^a>2^n$, $gd=O(\sqrt n)$ and
$\log_2Y=n/d+O(\sqrt n)$. The number of levels in a group is
$g=O(\sqrt{\log n})$.

\subsection{One weight for each level}

Write the ordinary radix-$Y$ digits of $j$ as $y_i$. Use the following
redundant expansion for these digits, with integer variables of either sign,
\begin{equation}\label{eq:digits}
 j=\sum_{i=0}^{d-1}Y^iy_i,\qquad
 y_i=\sum_{\nu=0}^{g-1}B^\nu(v_{i\nu}+\Arad w_{i\nu})+Yz_i.
\end{equation}
Partition $[0,\ell)$ by the most significant digit where $j$ differs
from $\ell$. Each part fixes the higher digits, bounds this digit from
above, and allows all lower digits. Thus we have at most $d$ disjoint
boxes, each specified by $d$ affine intervals of length at most $Y$.

At each level $\nu$ impose
\[
 R_\nu=\sum_{i=0}^{d-1}(v_{i\nu}^2+w_{i\nu}^2)\le H_d,\qquad
 H_d=\left\lfloor d(4B)^2/12\right\rfloor .
\]
Give this block weight $c_{R_\nu}$ from \cite[Lemma~6.1]{Z}, proved
in Appendix~\ref{app:weights}. The total weight of the representations of
any prescribed vector of residues $v+\Arad w\bmod B$ is one. On the
remaining variables impose a single ball
\[
 \sum_i z_i^2\le d C^2,\qquad
 C=\left\lceil 1+\frac{(1+\Arad)\sqrt{H_d}}{B-1}\right\rceil .
\]
Indeed, for fixed $y$ one can first choose its representation modulo $B$,
subtract the contribution of the lowest level, divide by $B$, and repeat.
Each step has total weight one conditional on the preceding choices.
After $g$ steps $z$ is determined. Summing the geometric series in
\eqref{eq:digits} gives $|z_i|\le C$, so the top ball retains every such
choice. Thus every $j$ occurs with total weight one.

Let $w$ now denote the whole tuple of signed variables, and put
$a(w)=D_w\prod_\nu c_{R_\nu}$, where $D_w$ is the product of the $g$
positive common denominators. The subscript on $D_w$ stands for the
weights. The denominator is independent of the tuple.
For any list of values $F(j)$ in an unramified coefficient ring,
\begin{equation}\label{eq:mass}
 \sum_{\mathrm{boxes}}\;\sum_{w}a(w)F(j(w))=
 D_w\sum_{j=0}^{\ell-1} F(j).
\end{equation}
Both the table sizes and the bit length of $D_w$ are bounded by $\D$.
If $e=v_p(D_w)$, compute the left side to precision $p^{u+e}$, divide
its power-basis coordinates by $p^e$, and invert the unit $D_w/p^e$
modulo $p^u$. Equality \eqref{eq:mass} requires all occurrences of an
index to refer to the same lifted value.

\subsection{An exact numerical lemma}

\begin{lemma}\label{lem:numerical}
Use the boxes and integer weights above. Allow a fixed number of further
balls or spheres centered at the origin on disjoint blocks of altogether
$O(\sqrt n)$ additional integer variables. Their squared radii are
nonnegative integers at most $\D$. Suppose that on the quadratic constraints the integral
quadratics $Q_\lambda(w)$ have positive values with supplied upper bounds
at most $\D$. Their coefficients have bit length polynomial in $n$.
One can compute
\begin{equation}\label{eq:numerical}
 \sum_{\mathrm{boxes}}\;\sum_w a(w)
                  \prod_\lambda b_\lambda^{Q_\lambda(w)}
 \quad\text{in bit time}\quad T=\D Y^2 n^{d/2}=2^{(2+o(1))X_n}.
\end{equation}
The computation uses at most $\D$ working bits. There are at most
$\D$ factors. The bases may be rational polynomials in
a fixed number of variables or elements of a common rational algebra given by
one monic relation in a power basis. Degrees, algebra rank and coefficient
bit lengths, including those of the defining relation, are bounded by $\D$.
Integral polynomial outputs may also be
specialized in a finite unramified ring of bit size at most $\D$.
\end{lemma}

\begin{proof}
First work with polynomial representatives. Write $b_\lambda=A_\lambda/d_\lambda$
with integral numerator and positive denominator. For an integer
$W_\lambda>\max Q_\lambda$ of size at most $\D$, clearing
$d_\lambda^{W_\lambda}$ introduces the factor
$d_\lambda^{W_\lambda-Q_\lambda}$. All exponents stay positive.
A zero base kills the product. Submultiplicativity of the coefficient
$1$-norm bounds both the degree and the logarithmic height of the sum
by $\D$. Indeed the number of tuples has logarithm $O(n)$ by the
quadratic constraints and all integer weights have at most $\D$ bits.

Apply Kronecker substitution with radix exceeding every individual
degree bound, including those for the products. The resulting univariate
degrees are still at most $\D$. Choose odd auxiliary primes $b$ exceeding
twice the sum of the base degrees plus twice the output degree plus two.
Discard primes killing an entire base. Their number is bounded by the
bit length of the product of one nonzero coefficient per base. Elementary
prime estimates give enough primes of size $\D$ for their product to
exceed twice the coefficient bound. Interpolate away from the roots of
all bases. Use signed Chinese remaindering before reducing the defining
relation or restoring rational denominators.

At a good node in $\F_b$, enumerate the powers of a generator. The
product is now one power of that generator with an integral quadratic
exponent modulo $b-1$. Appendix~\ref{app:tables} reduces the computation
to a sum over frequencies. The bounds of
Appendices~\ref{app:interval}--\ref{app:errors} give the following cost
for the node, including exact recovery,
\[
 \D (B^2 n^{O(1)})^g\,
 2^{O(\sqrt n+d\log\log(n+4))}
 (1+\log_2(2Y)+\log_2(n+2))^d .
\]
Here $(B^2)^g=Y^2$, $n^{O(g)}\le\D$ and $d\log\log n=O(\sqrt n)$.
The last factor is at most $n^{d/2}2^{O(d\log\log n)}$.
The number of nodes and the remaining exact arithmetic cost at most
$\D$. Processing frequencies successively needs only $\D$ working
bits by Appendix~\ref{sec:numerical-space}.
This yields \eqref{eq:balance} and \eqref{eq:numerical}.
\end{proof}

\section{Complete sums from coherent samples}\label{sec:summation}

Let $A$ be an abelian scheme of relative dimension $g_0=4$ over the
unramified lift of a finite field, allowing a finite unramified extension.
Let $L$ be a symmetric line bundle defining a principal polarization,
rigidified at the origin, and $\theta$ a section with nonzero reduction
as a section. For a list of points $Z_i$ put $Z(v)=\sum_i[v_i]Z_i$.
The labels $v$ belong to a free abelian group, even when the points
satisfy relations.

\begin{definition}\label{def:coherent}
Use the rigidified comparison
\begin{equation}\label{eq:cube}
 L_{Z(v)}\simeq
 \bigotimes_i L_{Z_i}^{\,v_i^2}\ \otimes
 \bigotimes_{i<j}
 \left(\frac{L_{Z_i+Z_j}}{L_{Z_i}L_{Z_j}}\right)^{v_iv_j}.
\end{equation}
Products, quotients and negative powers of lines denote tensor operations
and duals. A \emph{coherent frame} on the list consists of generators
of the duals of the singleton and mixed lines on the right, extended
to each label by \eqref{eq:cube}. Applying these functionals to
$\theta(Z(v))$ gives \emph{coherent samples}.
\end{definition}

The theorem of the cube gives \eqref{eq:cube} by bilinearity of
$L_{z+t}/(L_zL_t)$ and the symmetric identity $[a]^*L\simeq L^{a^2}$
\cite{AV,FC}. The rigidification makes the comparisons compatible with
pullback and integral linear substitutions. A change of frame thus
multiplies a sample by a product of units raised to homogeneous
quadratic powers. At a zero of $\theta$ the comparison still makes
sense on the lines. We use section notation also for scalar values
when the frame has been specified.

\begin{theorem}[Fourfold summation]\label{thm:sum}
Suppose we are given coherent samples on a free list and integer labels
on that list for an offset $W$, a direction $V$ and an ordered
$\F_{m_0}$-basis $G_1,\ldots,G_{2g_0}$ of the full grid $A[m_0]$.
The list length and the total bit length of the label substitutions
are polynomial in $n$. Here $m_0\ne p$ is a sufficiently large fixed
prime as in \eqref{eq:grid}. All samples
are reductions from one lift with actual lifted grid torsion. Their values
belong to a computed unramified power-basis ring with residue field $k$
satisfying $2^{\Omega(n)}\le |k|$ and $\log |k|=n^{O(1)}$.
For $u\le\D$ the scalar
\begin{equation}\label{eq:sum}
                 \sum_{j=0}^{\ell-1}\theta(2W+2jV)
\end{equation}
can be computed deterministically modulo $p^u$ in bit time $T$ of
\eqref{eq:numerical}, plus at most $\D$ sample evaluations
at precision $p^{u+v_p(D_w)}$. The procedure uses at most $\D$ working
bits in addition to the space for a single active sample evaluation.
It requires only the sample values and the indicated label operations.
\end{theorem}

The doubling in \eqref{eq:sum} makes the required section a coordinate in
the level-four embedding. This explains the choice of argument even
when two is the residue characteristic.

\subsection{Outline of the proof}

We first reduce the range of the coefficients. Replace $W+jV$ using
\eqref{eq:digits} by a linear combination of one offset and the
appropriate place multiples of $V$. Shift each signed coefficient by
a known bound to make it nonnegative, subtracting the corresponding
combination from the offset on the free list. The offset has coefficient
one. There are now $s=O(\sqrt n)$ marks, with coefficients bounded by
$\D$. We retain the original signed variables for the balls and weights.
The new coefficients are affine functions of them, so all quadratic
exponents in those coefficients remain quadratic.

Two size bounds govern the rest of the proof. A fixed number of
coordinates for each of $s$ points still leaves $O(s)$ variables.
Listing all monomials of degree $\D$ in them would exceed our time
bound. Instead we project each point into a fiber of fixed degree
$\delta=4!\,4^4=6\,144$. Even the product of the $s$ fiber degrees is
only $\delta^s=\D$. A trace over this product, with a factor selecting
each desired point, leaves a polynomial in a fixed number of variables.

The selection is valid at the given input. During interpolation those
factors need not select a point, so the Fourier calculation includes
every branch of every fiber. A bound on the first nonzero Fourier
coefficient makes this a finite reconstruction. Each branch requires
only a fixed number of extra lattice coordinates in
Lemma~\ref{lem:numerical}, and the result is specialized back to the
input ring after integral interpolation.

\section{Level-four coordinates from theta values}\label{sec:coords}

We first construct a projective embedding in which the summand in
\eqref{eq:sum} is a distinguished coordinate. Write
\[
  g_0=\dim A=4,\qquad N=4,\qquad \mathcal L=L^N,\qquad
  b=N^{g_0},\qquad \delta=g_0!N^{g_0}.
\]
Riemann--Roch gives $h^0(A,\mathcal L)=b$ and
$(c_1(\mathcal L)^{g_0}\cdot A)=\delta$. The embedding is
projectively normal in arbitrary characteristic
\cite[Corollary~1.2]{C}. In particular the monomials of degree $a$ in
a basis span $H^0(A,\mathcal L^a)$ for every $a\ge 1$.

In the frames of \eqref{eq:cube} we can evaluate the sections
\begin{align*}
 T_*(z)&=\theta(2z),\\
 T_{a,b',c}(z)&=\theta(z+a)\theta(z+b')\theta(z+c)\theta(z-a-b'-c).
\end{align*}
In the second line the four shifts sum to zero on the free list of
labels. Thus all terms pairing $z$ with a shift cancel in
\eqref{eq:cube}. What remains is the frame of $\mathcal L$ at $z$,
together with a scalar frame depending only on the shifts. For $T_*$
we use $[2]^*L\simeq L^4$. This section is nonzero on the special
fiber since $[2]$ is surjective, including in characteristic two.

\subsection{The span of the products}

\begin{lemma}\label{lem:span}
Over the algebraic closure of the residue field, the sections
$T_{a,b',c}$ span $H^0(A,\mathcal L)$.
\end{lemma}

\begin{proof}
Write $\bar k$ for this field and $V_0=H^0(A,\mathcal L)$. The theorem
of the cube expresses the bundle of the product on $A\times A^3$ as
the exterior product of $\mathcal L$ and a bundle on the shift space
$A^3$. For each triple of shifts the product is nonzero as a section,
since $A$ is integral. We therefore have a morphism
$A^3\to\bbP(V_0)$ sending a triple to its product line. If $U$ is the
span of these lines on geometric points, the morphism factors through
$\bbP(U)$ by reducedness of $A^3$.

Let $K=A[N]$ be the kernel of the polarization of $\mathcal L$.
Translation by a point $t$ of $K$ adds $t$ to each of the four shifts,
and their sum remains zero. A lift of $t$ to the theta group acts on
the product line by this translation. Indeed the two resulting
bundle identifications differ by a unit pulled back from the base,
since $A$ is proper with geometrically connected fibers. This applies
over every $\bar k$-algebra. The factorization through $\bbP(U)$
persists under base change, so the translates of a spanning set of
lines still lie in $\bbP(U)$. Hence $U$ is stable under the full
theta group scheme.

We give the irreducibility argument in this case
\cite[Theorem~8.32]{M}. Put $\cc=\bar k[K]$. The theta group as a
$\mathbb G_m$-torsor over $K$ admits a section since $\cc$ is
semilocal. Let $M(x)$ be the invertible matrix of this section acting
on $V_0$ and let $\wpv\subseteq\cc$ be the span of its entries. At the
two universal points of $K\times K$ the commutator identity reads
\[
 M(y)M(x)M(y)^{-1}=e(y,x)M(x),
\]
where $e$ is the perfect commutator pairing. Applying any linear
functional to the $y$-coordinate shows that multiplication by the
corresponding coefficient of $e(y,x)$ preserves $\wpv$. These
coefficients span $\cc$. Indeed the isomorphism $K\simeq K^D$ given
by $e$ identifies the pairing with the canonical tensor in
$\cc^\vee\otimes\cc$ by Cartier duality. Using all linear functionals
here accounts for the possible nonreduced part of $K$.

It follows that $\wpv$ is an ideal. The entries of an invertible
matrix generate the unit ideal, so $\wpv=\cc$. Consequently
$\lambda\mapsto(\lambda(M_{ij}))_{ij}$ injects $\cc^\vee$ into
$\operatorname{End}(V_0)$. Both spaces have dimension $N^{2g_0}$.
Thus $U$ is stable under every endomorphism of $V_0$, and $U\ne0$
gives $U=V_0$.
\end{proof}

\subsection{Restriction to a fixed torsion grid}

We will use the same grid to choose the basis and to determine the
identities among its sections. The following bound is convenient
because it depends only on the numerical class.

\begin{lemma}\label{lem:grid}
Let $m_0\ne p$ be a prime and let $\mathcal N$ be numerically
equivalent to $L^j$ with $j\ge1$. If $m_0>g_0!j^{g_0}$, then
restriction of sections of $\mathcal N$ to $A[m_0]$ is injective.
\end{lemma}

\begin{proof}
Work over $\bar k$. Suppose the divisor of a nonzero section contains
the grid. Intersect all its translates by grid points and take the
reduced closed set $S$ underlying this intersection. It still contains
the grid and is stable under its translations.

For an irreducible component $C$ of any intermediate intersection
assign the number $j^{\dim C}\deg_L C$, where
$\deg_L C=(c_1(L)^{\dim C}\cdot C)$. A component contained in the
next divisor keeps its number. On a component cut properly, the sum
of the numbers of the resulting components is at most the original
number by the intersection formula. Starting with $A$ gives
\[
 \sum_{C\ \mathrm{component\ of}\ S} j^{\dim C}\deg_L C
 \ \le\ g_0!j^{g_0}<m_0 .
\]
Every orbit of components has size a power of $m_0$, so each
component is stable. For such a component of codimension $c>0$ we
have $C=[m_0]^{-1}([m_0]C)$ with the reduced structures, since
$[m_0]$ is \'etale with kernel the grid. The projection formula and
$[m_0]^*L\simeq L^{m_0^2}$ give
$\deg_L C=m_0^{2c}\deg_L([m_0]C)$. This contradicts the preceding
bound.
\end{proof}

For the bundle on the shift space in Lemma~\ref{lem:span}, the
restriction to any one shift variable has numerical class $2L$ in
additive notation. Precisely two factors depend on that variable,
one through inversion. A linear functional on $V_0$ annihilating the
grid products therefore annihilates all products, by three successive
applications of Lemma~\ref{lem:grid}. Applying the lemma also in $z$
tests linear independence by grid evaluation. We use the choice of
$m_0$ in \eqref{eq:grid} below.

Select a basis containing $T_*$ by a nonzero evaluation minor modulo
$p$. Choose an index $c$ whose value $\rho$ at the origin is a unit
and divide the entire basis vector by $\rho$. Write $F$ for the
result, so $F_c(0)=1$ and $\rho F_*(z)=\theta(2z)$ in the original
frames. The selected minor remains a unit on the lift, where the
dimension is still $b$. We shall change frames of $\mathcal L$
directly throughout, so that no fourth root of a scalar is needed.

\section{Addition identities in the chosen coordinates}\label{sec:addition}

Two identities suffice for evaluating the coordinates on integer
linear combinations. The first relates a sum and a difference. The
second constructs a triple sum from the three pairwise sums and will
supply the initial values for the first identity.

\subsection{The sum and the difference}

The theorem of the square with the rigidifications of \eqref{eq:cube}
identifies the bundle of $F(X+Y)\otimes F(X-Y)$ on $A^2$ with
$\mathcal L^2\boxtimes\mathcal L^2$. Normal generation in each factor
therefore gives an addition tensor $B_{\mathrm{add}}$ such that
\begin{equation}\label{eq:binary}
 F(X+Y)\otimes F(X-Y)
   =B_{\mathrm{add}}\bigl(F(X)^{\otimes2},F(Y)^{\otimes2}\bigr).
\end{equation}
Here and below the arguments of $F$ carry their integer labels,
including when they are torsion points. This convention makes the
fiber identifications in the section identities exact in the sampled
frames.

\subsection{The triple sum}

On $A^3$ put $\mathcal H=\mathcal L\boxtimes\mathcal L\boxtimes
\mathcal L$ and $\mathcal J=\bigotimes_{i<j}m_{ij}^*\mathcal L$,
where $m_{ij}$ adds the $i$th and $j$th arguments. Write $M$ for a
coordinate monomial separately of degree $a_*=49$ in each of
$F(X),F(Y),F(Z)$.

\begin{lemma}\label{lem:ternary}
For every choice of indices and $M$, the section
\begin{equation}\label{eq:ternary-left}
 F_i(X+Y+Z) F_j(X)F_k(Y)F_l(Z)\,M
\end{equation}
is a linear combination of the sections
\begin{equation}\label{eq:ternary-right}
 F_\alpha(X+Y)F_\beta(X+Z)F_\gamma(Y+Z)\,M',
\end{equation}
where $M'$ runs over the same list of monomials.
\end{lemma}

\begin{proof}
By \eqref{eq:cube} both displays are sections of
$\mathcal J\mathcal H^{a_*}$. The three pairwise factors in
\eqref{eq:ternary-right}, as their indices vary, generate
$\mathcal J$ at every point. Twist the exact Koszul complex of these
generators by $\mathcal J\mathcal H^{a_*}$. Breaking the complex into
short exact sequences shows that surjectivity on global sections at
the last map follows from
\[
 H^i(A^3,\mathcal H^{a_*}\mathcal J^{-i})=0\qquad(i\ge1).
\]
For $1\le i\le 3g_0=12$ the symmetric matrix of the bundle relative
to the product principal polarization is
\[
 N\bigl(a_* I_3-i(I_3+\mathbf1\mathbf1^\top)\bigr).
\]
Its least eigenvalue is $N(a_*-4i)>0$. Diagonalizing by rational
congruence and clearing denominators gives an isogeny under which the
bundle becomes numerically equivalent to an exterior product of
positive powers of $L$. It is therefore ample, so its higher
cohomology vanishes \cite{AV}. The remaining vanishings follow by
dimension. Finally, normal generation in the three factors gives the
monomials $M'$ as a spanning set for $H^0(A^3,\mathcal H^{a_*})$.
\end{proof}

\subsection{Determination by grid evaluation}

Take a prime $m_0\ne p$ satisfying
\begin{equation}\label{eq:grid}
 J_{\max}=N(\delta+a_*+g_0+5),\qquad m_0>g_0!J_{\max}^{g_0}.
\end{equation}
In any one argument the two section spaces above have numerical
classes $2NL$ and $(a_*+2)NL$, respectively. The bound also covers
all the powers used in Section~\ref{sec:projection}. Thus
Lemma~\ref{lem:grid}, applied one argument at a time, detects every
relation required here.

In \eqref{eq:binary} choose a basis among the products of quadratic
monomials, and in \eqref{eq:ternary-right} among the displayed
sections. The two ranks are, by Riemann--Roch,
\[
 (2N)^{2g_0},\qquad
 N^{3g_0}\det\bigl((a_*+1)I_3+\mathbf1\mathbf1^\top\bigr)^{g_0}.
\]
Both ranks are unchanged on lifting. Choose evaluation minors of
these sizes that are units, and solve for the coefficients in the
chosen bases. This gives both tensors from a fixed number of samples
independent of $n$. We compute the second tensor for every $M$ before
choosing the linear form used in the next section.

\section{A common denominator for all indices}\label{sec:clearing}

Let $Z_1,\ldots,Z_s$ denote the marks of
Section~\ref{sec:summation}, including the adjusted offset. In this
section $w$ denotes the vector of their nonnegative coefficients.
It is affine in the signed digits. We seek a polynomial expression
for $F(Z(w))$ up to a known scalar. The main point is to make the
denominator independent of $w$.

\subsection{Singleton and pair normalizations}

Choose a linear form $\omega$ in the $b$ coordinates whose value on
$F$ is a unit at every subset sum of the marks, including $0$, and at
every pair difference. These conditions can be tested with $\D$
sample calls. Modulo $p$ each condition excludes a hyperplane.
The product of the defining forms has degree at most $2^s+s^2$,
so the grid search of Section~\ref{sec:forms} finds a suitable form for large $n$.
On success put
\[
 b_i=\omega F(Z_i),\qquad b_{ij}=\omega F(Z_i+Z_j)\quad(i<j).
\]
Change the coherent frames for $\mathcal L$ so that these values
become one and write $F_w$ for the resulting vector at $Z(w)$. The
change is possible on the free list even if some marks coincide.
In the notation of \cite[Eq.~(3.1)]{Z}, write
\[
 A_i(w)=2w_i^2-w_i\sum_j w_j,\qquad B_{ij}(w)=w_iw_j .
\]
Then \eqref{eq:cube} gives $F(Z(w))=C(w)F_w$, where
\begin{equation}\label{eq:frame}
 C(w)=\prod_i b_i^{A_i(w)}\prod_{i<j}b_{ij}^{B_{ij}(w)}
     =\prod_i b_i^{w_i^2}
       \prod_{i<j}\left(\frac{b_{ij}}{b_i b_j}\right)^{w_iw_j}.
\end{equation}
We keep the bases in the last expression as separate scalar inputs.

\subsection{Values on the parity classes}

Let $X_i$ be a vector of homogeneous coordinates of $Z_i$ with a unit
coordinate, in the embedding given by $F$. We shall fix its scale in
Section~\ref{sec:projection}. For $\epsilon\in\{0,1\}^s$ we construct
a polynomial vector $P_\epsilon$ and a polynomial scalar $d_\epsilon$
such that
\[
 F_\epsilon=P_\epsilon/d_\epsilon .
\]
The indeterminates are the $X_i$, the coefficients of $\omega$, the
two addition tensors and $F(0)$. All coefficients of the polynomials
are integers.

Start with $F_0=F(0)$ and $F_{\ee_i}=X_i/(\omega X_i)$. For a pair put
\[
 U_{ij}=(1\otimes\omega)B_{\mathrm{add}}\bigl(X_i^{\otimes2},X_j^{\otimes2}\bigr),
 \qquad F_{\ee_i+\ee_j}=U_{ij}/(\omega U_{ij}).
\]
Indeed \eqref{eq:binary} gives a vector proportional to $F(Z_i+Z_j)$,
and the proportionality factor is a unit by the condition on the
difference. Division by $\omega U_{ij}$ fixes the prescribed scale.

For support of size at least three, write
$\epsilon=\alpha+\beta+\gamma$ with three nonempty disjoint
supports. Apply Lemma~\ref{lem:ternary} to the corresponding three
sums of marks. Contract the three individual factors and all their
extra powers in \eqref{eq:ternary-left} with $\omega$. The left side
becomes the vector
\[
 F_\epsilon
    \prod_{\eta\in\{\alpha,\beta,\gamma\}}(\omega F_\eta)^{a_*+1}.
\]
The right side only involves $F_\eta$ for the three smaller supports
and their pairwise unions. Thus division by the displayed scalar
completes the induction.

Carry out each operation on numerators and denominators, clearing
sums by products of denominators. Each step has bounded degree in a
bounded number of inputs and each chain of dependencies has length
$O(s)$. The degrees of the resulting $P_\epsilon,d_\epsilon$ are
therefore $2^{O(s)}$. By construction $d_\epsilon$ and
$\omega P_\epsilon$ are units at the given input.

\subsection{Doubling with a common denominator}

Set
\begin{equation}\label{eq:denominator}
 D=\prod_{\epsilon\in\{0,1\}^s}\bigl[d_\epsilon\cdot(\omega P_\epsilon)\bigr],
 \qquad e_0=1,\qquad e_h=4e_{h-1}+1\quad(h\ge1).
\end{equation}

\begin{proposition}\label{prop:clearing}
For $w\ge0$ with $\norm{w}_\infty\le 2^h$ there is an integral
polynomial vector $\mathcal P_{h,w}$ in the same indeterminates such
that
\[
 \mathcal P_{h,w}=D^{e_h}F_w .
\]
Its degree is $2^{O(s+h)}$. The identity holds wherever the singleton
and pair normalizations are defined, including at zeros of the
other factors of $D$.
\end{proposition}

\begin{proof}
For $h=0$ use $(D/d_w)P_w$. For $h\ge1$ write $w=2z+\epsilon$
with $\epsilon$ binary. Both $z$ and $z+\epsilon$ have entries at
most $2^{h-1}$. Contract the difference in \eqref{eq:binary} with
$\omega$. Since this difference has label $\epsilon$, we obtain
\[
 \mathcal P_{h,w}
 =d_\epsilon\,\frac{D}{\omega P_\epsilon}\,
  (1\otimes\omega) B_{\mathrm{add}}\bigl(
       \mathcal P_{h-1,z+\epsilon}^{\otimes2},
       \mathcal P_{h-1,z}^{\otimes2}\bigr).
\]
Each quotient of $D$ denotes the explicit product with the indicated
factor omitted. The four copies of the previous power of $D$ and one
additional copy give $e_h$. If $k_h$ bounds the degrees, the formula
gives
\[
 k_h\le4k_{h-1}+O(\deg D+2^{O(s)}),\qquad
 k_0,\ \deg D\le 2^{O(s)} .
\]
This proves the degree assertion.

For the last assertion first allow the marks and $\omega$ to vary
freely. Take all nonzero representatives of each mark, so the
parameter space is locally a product over $A^s$ with fiber
$\mathbb G_m^s\times\mathbb A^b$. Work over a geometric fiber or over
the unramified lift, where this parameter space is integral. The locus of
validity of all intermediate divisions is nonempty, since setting
all marks equal to zero works whenever $\omega F(0)\ne0$, and
hence it is dense. In the singleton and pair
frames $F_w$ is regular wherever those frames are defined, by
\eqref{eq:cube}. After multiplication by $D^{e_h}$ the equality of
regular expressions extends from the dense open set. We may now reduce
the identity modulo any power of $p$ or restrict it to a branch on
which an intermediate factor vanishes identically.
\end{proof}

Choose a single $h=O(\sqrt n)$ with $2^h$ bounding all shifted
coefficients. Then $e_h$, $\deg D$ and $k_h$ are all bounded by
$\D$. At the given input $D$ is a unit, computable using just the
$2^s$ parity classes.

\section{Finite projection and separation of the marked fibers}\label{sec:projection}

To eliminate the $s$ vectors $X_i$, we place each in a finite fiber
of a common projection. The projection must be computable from
samples, and its fibers over the given marks must be separable even
in small characteristic.

Choose linear forms $l_0,\ldots,l_{g_0},l$ in the coordinates of $F$.
The first $g_0+1$ define the projection
$\pi:A\to\bbP^{g_0}$ when they have no common zero. In the chart
$l_0\ne0$ write
\[
 X=\frac{F}{l_0(F)},\qquad y=(l_1(X),\ldots,l_{g_0}(X)),\qquad
 T=l(X).
\]
At $Z_i$ these values are $X_i,y_i,\hat t_i$, respectively.
The letter $T$ will also serve as the indeterminate of the fiber
equation.

\begin{proposition}\label{prop:projection}
For sufficiently large $n$ one can choose the forms deterministically
using at most $\D$ sample calls and $\D$ other bit operations so
that modulo $p$ the projection is finite
flat of degree $\delta$, the chart
contains every mark, and the geometric fiber at each $y_i$ consists
of $\delta$ distinct points separated by $T$. Grid evaluations and
the values at the marks certify these conditions. They determine
a monic equation $f(y,T)$ of degree $\delta$ in $T$ that gives the
characteristic polynomial of $T$ on the finite flat algebra, also
over the lift.
\end{proposition}

\begin{proof}
We first prove existence over $\bar k$. A general center misses $A$
by dimension. The resulting morphism is finite because its pullback
of $\mathcal O(1)$ is ample, and flat by miracle flatness since $A$
is smooth and the target regular. Its degree is $\delta$.

Fix a mark $P$ with $l_0(P)\ne0$. Its fiber is cut out by $g_0$
hyperplanes through $P$, which are general among such hyperplanes
as the remaining forms vary. Their intersection is transverse at
$P$ by the embedding. To check transversality at $Q\ne P$, note
that $L^2$ is globally generated by products of opposite translates
of $\theta$. It is ample and so defines a finite morphism. Outside
the finite fiber of $P$ under this morphism there is a section of
$L^2$ vanishing at $Q$ and nonzero at $P$. Its square vanishes to
order at least two at $Q$. Subtracting a multiple of this square
from a section of $\mathcal L$ prescribes vanishing at $P$ without
changing the first jet at $Q$. Thus hyperplanes through $P$ still
give all first jets at $Q$, also in characteristic two.

The finitely many exceptional points other than $P$ can be avoided.
For every remaining $Q$, imposing vanishing of the $g_0$ forms there
and dependence of their differentials has codimension $g_0+1$ in the
space of tuples of hyperplanes through $P$. Since $Q$ varies in
dimension $g_0$, the general tuple is transverse everywhere. A
general $l$ separates this fiber. Intersect the resulting nonempty
open conditions for the finitely many marks, allowing repetitions.

We next give the tests. Base point freeness is equivalent to
surjectivity of
\[
 \bigoplus_{j=0}^{g_0}H^0(A,\mathcal L^{g_0+1})
   \xrightarrow{\ (l_0,\ldots,l_{g_0})\ }
 H^0(A,\mathcal L^{g_0+2}).
\]
For necessity use the Koszul complex twisted by
$\mathcal L^{g_0+2}$, whose terms are sums of positive powers of
$\mathcal L$ and hence acyclic in positive degrees. Sufficiency
follows by evaluation at a putative base point. Normal generation
and Lemma~\ref{lem:grid} turn this into a rank test on the grid.

Now seek a homogeneous relation of degree $\delta$ among
$l_0,\ldots,l_{g_0},l$ with coefficient of $l^\delta$ equal to one.
Require consistency and full column rank on the remaining monomials,
again using the grid. To see the precise force of this test, adjoining
$l$ to the projection gives a finite map onto an integral hypersurface
in $\bbP^{g_0+1}$. If its degree as a map is $r$ and the hypersurface
has degree $e$, the projection formula gives $er=\delta$.
The point with only the last coordinate nonzero is outside the
hypersurface by base point freeness. Its equation therefore admits
a monic normalization in the last variable.

On a reduced fiber separated by $T$, this equation has $\delta$
distinct roots after dehomogenization, forcing $e=\delta$. The monic
relation is then unique, so all good choices pass the test.
Conversely, if $e<\delta$, multiplying the equation by the first
formal coordinate to the power $\delta-e$ gives a nonzero relation
among the remaining monomials. This contradicts full column rank.
Hence a successful test implies $e=\delta$ and $r=1$, including
the inseparable degree.

Dehomogenize the relation to obtain $f(y,T)$. On the generic fiber
the minimal polynomial of $T$ has degree $\delta$, so it equals the
characteristic polynomial. Equality extends over the affine chart
since the latter is defined over the base by finite flatness.
On a geometric fiber the characteristic polynomial is the product
of the factors $T-T(Q)$ over its support, each raised to the length
of the corresponding local algebra. Thus squarefreeness of
$f(y_i,T)$ tests both reducedness and separation. We also check
$l_0(F(Z_i))\ne0$ modulo $p$ for every $i$.

All minors have fixed size. Choose minors witnessing success over
$\bar k$ and express the relation by Cramer's rule. After clearing
the minors and the values of $l_0$ from the discriminants, the product
of their numerators and all required nonvanishing factors is a
nonzero polynomial of degree $O(1+s)$ in the chosen forms. Indeed
base point freeness already guarantees existence of a monic
degree-$\delta$ relation, by multiplying the hypersurface equation
by the appropriate power of the last variable. This degree bound
will suffice for the search below.

Finally the base point free system lifts, by properness, and gives
a finite flat projection of the same degree by the same ampleness
and flatness arguments. Over the fraction field the surviving
minors again give a unique monic equation. Cramer's rule places its
coefficients in the lift since the selected determinant is a unit.
Equality with the characteristic polynomial follows from the
generic fiber. These arguments apply also to a formal perturbation
of $l$, as the determinant retains its unit constant term.
\end{proof}

\subsection{Deterministic choice of the forms}\label{sec:forms}

For $\omega$ in Section~\ref{sec:clearing} and the projection tuple
above, the numbers of coefficients are $b$ and $(g_0+2)b$, both
absolute constants. In each case a nonzero polynomial of degree
at most $\D$ certifies success by its nonvanishing. A Cartesian
grid with more elements per coordinate than the degree contains a
successful tuple, by successive univariate interpolation.

Enumerate the field elements in the given power basis and double the
side length up to $|k|$, applying the stated tests at each tuple.
This avoids computing the certificate polynomial. Since
$|k|\ge 2^{\Omega(n)}$, a grid of side at most $\D$ suffices for
large $n$. The same argument works over any explicitly given
subfield of size $2^{\Omega(n)}$, since interpolation remains
injective over an extension. Both searches together take at most
$\D$ sample requests and $\D$ additional bit operations.

If a search exhausts its field without success, sum the $\ell$ labeled samples
directly. This occurs only for bounded $n$. A running index, a label
and an accumulator suffice, using $\D$ working bits.

\section{Selection of the marked points by a trace}\label{sec:trace}

The equation of the projection gives two operations. Its variation
under a change of $l$ recovers the coordinates of a point in a simple
fiber. A divided difference then selects the desired point by a trace.
We combine the two operations in a polynomial expression that can
also be evaluated away from the given fibers.

\subsection{Coordinates by differentiation}

Let $x_j$ be the $j$th ambient coordinate form. Replace $l$ by
$l+\lambda x_j$ in the monic system of
Proposition~\ref{prop:projection} and denote the resulting equation by
$f_{\lambda,j}$. Put
\[
 u_j(y,T)=-\left.\frac{\partial}{\partial\lambda}
                       f_{\lambda,j}(y,T)\right|_{\lambda=0}.
\]
At a point $X$ normalized by $l_0(X)=1$ with $t=l(X)$ we have
$f_{\lambda,j}(y,t+\lambda x_j(X))=0$. Differentiation gives
\begin{equation}\label{eq:coordinate}
              f_T(y,t)x_j(X)=u_j(y,t).
\end{equation}
In particular the coordinates at a simple root are determined by
$y$ and $t$. The coefficients of $f$ other than the leading one, the
coefficients of the $u_j$, the two addition tensors and the vector
$F(0)$ form a list $\bb$ of fixed length.
These are the only structural constants we shall need.

\subsection{The weighted polynomial}

Use the working precision $p^{u+v_p(D_w)}$ of Theorem~\ref{thm:sum}.
Represent each entry of the $y_i$, each $\hat t_i$, and each scalar
base in \eqref{eq:frame} by an integer polynomial in $\xi$, the
generator of the unramified power basis. A unit $b'$ with an integral
quadratic exponent $Q$ can be written at the input as
\[
 (b')^Q=(b')^{Q+J}\bigl((b')^{-1}\bigr)^J,\qquad J>\max |Q|,
\]
where the maximum is taken over the digit bounds. We use this
convention to make all exponents strictly positive. Choose the two
polynomial representatives independently, the second representing
the inverse in the working ring. All degrees, coefficient bit lengths
and exponent bounds are at most $\D$. Denote the resulting polynomial
version of $C(w)$ by $\widetilde C(w,\xi)$. Keep the coefficients of
$\omega$ as indeterminates.

Write $w^\circ$ for a signed digit tuple of Section~\ref{sec:digits}
and $w=w(w^\circ)$ for the corresponding shifted coefficients. Using
Proposition~\ref{prop:clearing} define
\begin{equation}\label{eq:weighted-polynomial}
 P(X_1,\ldots,X_s)=
 \sum_{\mathrm{boxes}}\ \sum_{w^\circ} a(w^\circ)
        \widetilde C(w,\xi)\,(\mathcal P_{h,w})_* .
\end{equation}
Its coefficients belong to $\mathcal R=\Z[\bb,\omega,\xi]$ and its
total degree is bounded by $\D$. At the given input we have, by
\eqref{eq:mass} and \eqref{eq:frame},
\[
 \rho\,P(X_1,\ldots,X_s)
     =D^{e_h}D_w\sum_{j=0}^{\ell-1}\theta(2W+2jV)
\]
in the working ring. The definition of $P$ will only be used to
establish polynomial identities. Expanding it would entail a growing
number of point coordinates.

\subsection{A trace over monic algebras}

Choose $K\le\D$ bounding the degree of $P$ in each block $X_i$.
Set
\[
 f_i(T)=f(y_i,T),\qquad u_i(T)=(u_j(y_i,T))_{j=1}^b,\qquad
 q_i(T)=\frac{f_i(\hat t_i)-f_i(T)}{\hat t_i-T}.
\]
Here $u_i(T)$ denotes the whole specialized vector, and $q_i$ is a
polynomial divided difference. Over $\mathcal R$ form the finite free
algebra
\[
 \mathcal E=\bigotimes_{i=1}^{s}
              \bigl(\mathcal R[t_i]/(f_i(t_i))\bigr),
\]
with all tensor products over $\mathcal R$. Define
\begin{equation}\label{eq:trace}
 \begin{aligned}
 G(t_1,\ldots,t_s)
   &=\left(\prod_i f_i'(t_i)^K\right)
       P\!\left(\frac{u_1(t_1)}{f_1'(t_1)},\ldots,
                \frac{u_s(t_s)}{f_s'(t_s)}\right),\\
 R&=\Tr_{\mathcal E/\mathcal R}
       \left(G(t_1,\ldots,t_s)\prod_i q_i(t_i)\right).
 \end{aligned}
\end{equation}
The first line denotes polynomial substitution after homogenizing
each block to degree $K$. A monomial of degree $k$ in block $i$
retains the factor $f_i'(t_i)^{K-k}$. Thus the expression is defined
before any localization. The trace in the second line is the trace
of multiplication.

\begin{lemma}\label{lem:selector}
After specialization to the working ring,
\begin{equation}\label{eq:selector}
        R=P(X_1,\ldots,X_s)\prod_i f_i'(\hat t_i)^{K+1}.
\end{equation}
Every factor $f_i'(\hat t_i)$ is a unit.
\end{lemma}

\begin{proof}
Over any commutative ring let $f$ be monic with $f(a)=0$ and put
$q(T)=(f(T)-f(a))/(T-a)$. In the free algebra defined by $f(t)=0$
we have $(t-a)q(t)=0$. Multiplication by $q(t)g(t)$ therefore takes
$h(t)$ to $h(a)g(a)q(t)$. In the power basis this is a column times
a row, of trace $q(a)g(a)=f'(a)g(a)$.

Trace in a free basis commutes with specialization. At the given
input $f_i(\hat t_i)=0$ for every $i$. Applying the calculation in
all factors gives $G(\hat t_1,\ldots,\hat t_s)\prod_i f_i'(\hat t_i)$.
Equation~\eqref{eq:coordinate} now gives \eqref{eq:selector}. The
derivatives are units by the squarefreeness test modulo $p$.
\end{proof}

This selection uses no division by the rank of the algebra, even in
characteristics two and three. At the auxiliary complex values used
below, $f_i(\hat t_i)$ may be nonzero. Indeed there we only have
$(t_i-\hat t_i)q_i(t_i)=-f_i(\hat t_i)$. We shall compute the full
trace \eqref{eq:trace} on those fibers and apply
Lemma~\ref{lem:selector} only after returning to the input.

\section{An integral polynomial in a fixed number of variables}\label{sec:variables}

While \eqref{eq:weighted-polynomial} involves $s$ blocks of coordinates,
the trace has eliminated all of them. The projected coordinates and the
bases of the quadratic powers have already been encoded in the one
indeterminate $\xi$. It remains to bound the degree cost of these
eliminations.

\begin{proposition}\label{prop:degree}
The trace $R$ belongs to $\Z[\bb,\omega,\xi]$. An upper bound
$D_1\le\D$ on its total degree can be computed in $\D$ bit operations
without enumerating the indices of \eqref{eq:sum}.
\end{proposition}

\begin{proof}
The rank of $\mathcal E$ is $\delta^s=2^{O(s)}$. In the power basis
of its $i$th factor, multiplication by $t_i$ has companion matrix
$C_i$ with entries of degree at most one in the coefficients of the
monic polynomial $f_i$. Thus
\[
 \Tr_{\mathcal E/\mathcal R}\left(\prod_i t_i^{k_i}\right)
      =\prod_i\tr(C_i^{k_i}).
\]
Each factor on the right is an integral polynomial of degree at most
$k_i$ in those coefficients. This proves integrality and gives a
degree estimate term by term.

To make the bound effective, first propagate degrees for the
$2^s$ parity classes. At products add the respective numerator and
denominator bounds. At sums clear the product of the denominators
and take the maximum of the resulting numerator bounds. Sum the
factor degrees in \eqref{eq:denominator} and iterate the recurrence
of Proposition~\ref{prop:clearing}, using the degrees of the explicit
factors in that proof. For each external power, the sum of absolute
coefficients of its quadratic times the square of a common bound
$\ge1$ on the digit magnitudes bounds the absolute exponent. These
estimates give a uniform bound $K_P\le\D$ for the total degree of
$P$, since taking the sum over digit tuples only requires a maximum
for degree. We may take $K=K_P$.

Let $E_0$ be one plus the largest degree of an external polynomial
representative. Since $\delta$ is fixed, a computable constant times
$E_0$ bounds the degrees of $f_i,u_i,f_i',q_i$, including $T$. Denote
this common bound by $E_1$. Before tracing, the degree in all variables
in \eqref{eq:trace} is at most $K_P+s(K+1)E_1$. The companion matrix
estimate shows that
\[
       D_1=(1+E_1)\bigl(K_P+s(K+1)E_1\bigr)
\]
suffices. We may enlarge this bound to include the degree of
$D^{e_h}\prod_i q_i(t_i)f_i'(t_i)^K$ as well. All these estimates use
only $\D$ operations on integers of bit length at most $\D$.
\end{proof}

The number of entries of $\bb$ and of $\omega$ depends only on the
fixed embedding. Consequently there are at most $\D$ monomials of
degree at most $D_1$ in $\bb,\omega,\xi$. We seek integer coefficients
on these monomials whose polynomial agrees with \eqref{eq:trace} on
the family of complex theta data with the selected minors nonzero.
Proposition~\ref{prop:degree} guarantees existence. Any solution on
this family will suffice, regardless of its values off the family.

Indeed the structural entries at the input lift to characteristic
zero by the unit minors. The external representatives in $\xi$ may
differ from exact lifts of the corresponding inputs. Since all
divisions in \eqref{eq:trace} have been cleared, congruence to the
working precision suffices for specialization and
\eqref{eq:selector} then applies. Sections~\ref{sec:family}--%
\ref{sec:interpolation} construct and solve the required equations
using $\D$ applications of Lemma~\ref{lem:numerical}. The power basis
in the proof of Proposition~\ref{prop:degree} serves to bound degrees.
The actual computation of the trace will use all branches of the
projection.

\section{Theta coordinates over the complex numbers}\label{sec:family}

To determine the polynomial of Section~\ref{sec:variables}, we shall impose
identities on a family of complex abelian varieties. There are two reasons
for passing to this family. The data in $\bb$ admit expressions in theta
constants of fixed level, and the sum defining the trace admits a Fourier
expansion in which all the exponents are quadratic. We use the first
description to bound the number of coefficients needed from the second.

\subsection{The choice of a basis}

The variety, line bundle, sections, points and frame choices occurring in
any one instance on the characteristic-zero lift descend to a finitely
generated field over $\Q$. Such a field embeds in $\C$. After choosing a
symplectic basis of periods, the complex variety has the form
\[
 A_\tau=\C^{g_0}/(\Z^{g_0}+\tau\Z^{g_0}),
 \qquad \tau=\tau^\top,\quad \operatorname{Im}\tau>0 .
\]
Two symmetric line bundles representing the same principal polarization
differ by a point of order dividing two in the dual variety. Thus their
rigidified fourth powers are isomorphic. In the standard trivialization on
the universal cover, a basis for the sections of $\mathcal L$ is given by
\begin{equation}\label{eq:theta}
 \Theta_r(z)=
 \sum_{\substack{m\in\Z^{g_0}\\ m\equiv r\bmod N}}
 \exp\!\left(\pi i\,m^\top\tau m/N+2\pi i\,m^\top z\right),
 \qquad r\in(\Z/N\Z)^{g_0}.
\end{equation}
Indeed, translation by an integer vector fixes each series, and translation
by $\tau a$, $a\in\Z^{g_0}$, multiplies it by
$\exp(-\pi iN a^\top\tau a-2\pi iN a^\top z)$, as one sees by replacing
$m$ by $m+Na$. The Fourier supports are disjoint, and the number of
sections is $N^{g_0}$ by Riemann--Roch. Expanding the quadratic form for
a sum of periods gives precisely the factors in \eqref{eq:cube} for
$\mathcal L$. The comparison is fixed at the origin by rigidification.
For the uniformization and the principal theta bundle see \cite{AV,BL}.

Write $\Theta$ for the column of these functions and let
\begin{equation}\label{eq:complex-basis}
   \gamma=(\mathsf G\Theta(0))_c,\qquad
   F(z)=\mathsf G\Theta(z)/\gamma,\qquad \mathsf G\in\GL_b(\C).
\end{equation}
Here $c$ is the coordinate chosen in Section~\ref{sec:coords}, and we
work where $\gamma\ne0$. This accounts for every normalized basis.
The row indexed by $*$ may vary freely with the basis, since we specialize
it to the required section only at the end. The coefficients of the
projection forms and of $\omega$ are also free parameters.
The projected points $y_i$, the values $\hat t_i$ and the scalar bases
in \eqref{eq:frame} are the prescribed polynomials in the single variable
$\xi$ from Section~\ref{sec:trace}. Thus the number of parameters is
independent of $s$.

\subsection{The torsion grid}

A marking sends the ordered grid basis $G_1,\ldots,G_{2g_0}$ to
a basis of the period labels $(\Z/m_0\Z)^{2g_0}$. We take all
$|\GL_{2g_0}(\F_{m_0})|$ choices, a fixed number. For each, lift its
matrix to one integer matrix. Use this lift on all integer combinations
of the chosen basis labels, so that a grid
argument is represented by $z=(\tau a+a')/m_0$ with $a,a'\in\Z^{g_0}$.
Set $L_0=Nm_0^2$ and put
\[
  \vartheta_\lambda(\tau)=
  \sum_{\substack{v\in\Z^{g_0}\\v\equiv\lambda\bmod L_0}}
   \exp(\pi i\,v^\top\tau v/L_0),
  \qquad \lambda\in(\Z/L_0\Z)^{g_0}.
\]
With $v_m=m_0m+Na$, completing the square in \eqref{eq:theta} gives
\begin{equation}\label{eq:completed-grid}
 \exp(\pi iN a^\top\tau a/m_0^2)\,\Theta_r(z)=
 \sum_{\substack{m\in\Z^{g_0}\\m\equiv r\bmod N}}
 \exp(2\pi i\,m^\top a'/m_0)
 \exp\!\left(\pi i\,v_m^\top\tau v_m/L_0\right).
\end{equation}
The phase on the right is constant on each residue class of $v_m$
modulo $L_0$, since this class fixes $m$ modulo $Nm_0$. Consequently
every completed grid entry is a linear
combination of the $\vartheta_\lambda$ over a fixed cyclotomic field.

The exponent of the prefactor in \eqref{eq:completed-grid} is quadratic
in the free labels. It contributes the same scalar to both sides of
\eqref{eq:binary}, and likewise to \eqref{eq:ternary-left} and
\eqref{eq:ternary-right}. It
also preserves every homogeneous projection relation. The same reasoning
applies to the change from the original coherent grid frames to the
analytic frames, by \eqref{eq:cube}. Hence we may compute the selected
coefficients using the completed entries.

Fix the minors chosen in Sections~\ref{sec:addition}--\ref{sec:trace}.
Divide the grid entries by the common origin coordinate as in
\eqref{eq:complex-basis}. Each entry is now homogeneous of degree zero
in the theta constants. Cramer's rule, also for the differentiated
systems, gives expressions
\begin{equation}\label{eq:structural-fractions}
        \bb_j=H_j/H .
\end{equation}
Here $H$ and all $H_j$ are homogeneous of the same fixed degree $e$ in
$\vartheta$, with coefficients polynomial in $\mathsf G$ and the linear forms
over the cyclotomic field. We may take for $H$ a product of the origin
factor and the cleared minors, including the minor for absence of base
points. We take each factor with sufficient multiplicity for the
differentiations.

\section{A finite test for theta identities}\label{sec:cutoff}

Let $R^\circ$ be a candidate polynomial of degree at most $D_1$ in
$\bb,\omega,\xi$. By Section~\ref{sec:variables}, after the substitution
\eqref{eq:structural-fractions} the difference
\[
        H^{D_1}(R^\circ-R)
\]
is homogeneous of degree $eD_1$ in $\vartheta$. The following bound
applies with the remaining parameters fixed arbitrarily.

\begin{lemma}\label{lem:theta-cutoff}
There is an effectively computable constant $C_0$ depending only on
$g_0,L_0$ with the following property. If a homogeneous polynomial
$\Phi$ of degree $h'$ over $\C$ satisfies $\Phi(\vartheta)\ne0$ as a
function of $\tau$, some Fourier coefficient of $\Phi(\vartheta)$ at
$\exp(2\pi i\,\tr(T\tau))$ is nonzero with $\tr(T)\le C_0h'$.
\end{lemma}

\begin{proof}
For $h'=0$ take $T=0$. Suppose $h'>0$. On the column $\vartheta$,
a translation $\tau\mapsto\tau+S$ by an integral symmetric matrix acts
by the diagonal entries $\exp(\pi i\,\lambda^\top S\lambda/L_0)$,
since $L_0$ is even. Unimodular changes of basis permute the classes.
Poisson summation gives the transformation under $\tau\mapsto-\tau^{-1}$
as $\det(-i\tau)^{1/2}$ times the matrix
\[
 \left(L_0^{-g_0/2}
    \exp(-2\pi i\,\lambda^\top\mu/L_0)\right)_{\lambda,\mu}.
\]
The two Fourier signs agree on the column since
$\vartheta_{-\lambda}=\vartheta_\lambda$. These transformations generate
the full integral symplectic group.

Let $\mathcal U$ be the group generated by the constant matrices in these
formulas. They normalize the finite group generated by translations on
$(\Z/L_0\Z)^{g_0}$, its characters acting diagonally, and the scalars in
$\mu_{2L_0}$. Indeed the Fourier matrix interchanges translations and
characters, and the ratio of a translated quadratic diagonal to itself is
a character times a scalar in $\mu_{2L_0}$. A matrix commuting with this
finite group is diagonal by the characters and scalar by the translations.
Thus the kernel of conjugation on the finite group consists of scalars.
The determinants of the generators have bounded finite order, since the
Fourier matrix has fourth power one. This bounds the orders of the
scalars in the kernel as well. Hence $\mathcal U$ is finite, and we can
enumerate it by closure under a finite list of generators. For the
translations take symmetric elementary matrices, and for changes of
basis take permutations, sign changes and elementary shears.

If $\Phi(\vartheta)\ne0$, the transformation formulas give
$\Phi(U\vartheta)\ne0$ for every $U\in\mathcal U$. The product
\[
      \prod_{U\in\mathcal U}\Phi(U\vartheta)^8
\]
is therefore a nonzero Siegel modular form of full level and weight
$k=4h'|\mathcal U|$. Right multiplication by each generator permutes
the factors. Under inversion the scalar for each factor is
$\det(-i\tau)^{4h'}=\det(\tau)^{4h'}$, so the character is trivial.
Holomorphy follows from the convergent expansions with positive
semidefinite indices and the transformation law.

We give a direct trace bound using torsion specializations as in
\cite[Lemma~2.1 and Eqs.~(2.3)--(2.4)]{S}. For a nonzero scalar
full-level Siegel modular form $F$ of genus $g$ and even weight $k$,
let $n_F$ be the least trace in its Fourier support. We claim
\begin{equation}\label{eq:trace-cutoff}
             n_F\le \frac{gk}{12}(4/3)^{g-1}.
\end{equation}
For $g=1$ this is the elliptic valence bound. For $g>1$, permute a
least diagonal entry $m$ of a minimum-trace index into the last
position. Then $m\le n_F/g$. The $m$th Fourier--Jacobi coefficient
$\phi_m$ is nonzero. When $m=0$, positive semidefiniteness forces
the last row and column of these indices to vanish. The resulting
nonzero form of genus $g-1$ has least trace at least $n_F$, so
induction suffices.

Suppose $m>0$. Write the indices contributing to $\phi_m$ as
$\left(\begin{smallmatrix}T&R/2\\R^\top/2&m\end{smallmatrix}\right)$
with $R$ a column. Integral shears replace $R$ by $R+2m\lambda$
without changing the coefficient or the Schur complement
$T'=T-RR^\top/(4m)$. Choose the representative with $|R_i|\le m$.
Since the transformed index still has trace at least $n_F$,
\[
        \tr T'\ge n_F-m-(g-1)m/4
                     \ge \frac{3(g-1)}{4g}n_F .
\]
For rational columns $\alpha,\beta$ of length $g-1$, consider
\[
 e^{2\pi i m(\alpha^\top\tau\alpha+\beta^\top\alpha)}
       \phi_m(\tau,\tau\alpha+\beta).
\]
For each original pair $(T,R)$ the corresponding Fourier index is
$T'+(m\alpha+R/2)(m\alpha+R/2)^\top/m$.
Thus each has at least the displayed trace. Some such specialization
is nonzero, since for $\alpha=0$ vanishing at every rational $\beta$
would imply vanishing on the real slice and hence everywhere.
By \cite[Lemma~2.1]{S} the weight-$k$ slash action permutes a finite
list of specializations with denominator dividing some fixed integer
$N'$ clearing $\alpha,\beta$, with labels taken modulo $N'\Z^{g-1}$.
Take the orbit
of the nonzero one. Its $r$ members are all nonzero and their product
is a full-level form of genus $g-1$ and weight $rk$. Trace is additive
on indices, so the least trace of this product is at least
$r\,3(g-1)n_F/(4g)$. Applying induction and cancelling $r$ proves
\eqref{eq:trace-cutoff}.

Apply this bound to the product over $\mathcal U$. All factors have
nonnegative Fourier trace, so the identity factor must contribute a
term of trace at most $g_0(4/3)^{g_0}k/16$. This gives the assertion with
$C_0=g_0(4/3)^{g_0}|\mathcal U|/4$.
\end{proof}

We first apply Lemma~\ref{lem:theta-cutoff} to $H$ for each marking,
testing its Fourier coefficients as polynomials in the remaining
parameters. Discard a marking if $H$ vanishes identically. The marking
induced by the lift survives since its chosen minors are units. We impose
the equations for all surviving markings on the same unknown coefficients.
For the expansion parameter $t$ of the next section the required order is
\begin{equation}\label{eq:jet-limit}
       K_0=\left\lceil 2L_0 C_0 eD_1\right\rceil .
\end{equation}
Here $D_1$ includes the degree bound for the product in
Section~\ref{sec:series}, as allowed in Proposition~\ref{prop:degree}.
In particular $K_0=O(1+D_1)$.

\section{The branches of the finite projection}\label{sec:branches}

We now expand the trace \eqref{eq:trace} near a degeneration at which
the inverse images of a projected point can all be described explicitly.
Introduce independent nonzero parameters $d_a$ and $\beta_{ac}$, where
$1\le a\le g_0$ and $1\le a<c\le g_0$, and write
\begin{equation}\label{eq:fourier-parameters}
 e^{\pi i\tau_{aa}/L_0}=t d_a,\qquad
 e^{2\pi i\tau_{ac}/L_0}=\beta_{ac},\qquad U_a=e^{2\pi i z_a}.
\end{equation}
A term with Fourier index $T$ in a product of the $\vartheta_\lambda$
has $t$-degree $2L_0\tr(T)$. Its exponents in the $d_a$ and $\beta_{ac}$
are $2L_0T_{aa}$ and $2L_0T_{ac}$, respectively. These distinguish all
indices of the same trace. For any fixed nonzero complex values of the
parameters we may choose local logarithms for small $t\ne0$. The diagonal
imaginary parts of $\tau$ tend to infinity and the others stay bounded,
so the resulting theta expansions converge.

For $m\in\Z^{g_0}$ put
\[
 \eta(m)=\prod_a d_a^{m_0^2m_a^2}
     \prod_{a<c} \beta_{ac}^{m_0^2m_am_c}.
\]
The term indexed by $m$ in \eqref{eq:theta} becomes
$t^{m_0^2\norm{m}^2}\eta(m)U^m$. To obtain the fiber above $y_i$, solve
\begin{equation}\label{eq:fiber-equations}
    (l_j-y_{ij}l_0)\mathsf G\Theta(z)=0,\qquad 1\le j\le g_0.
\end{equation}

\begin{lemma}\label{lem:projection-branches}
Fix any finite list of projected values $y_1,\ldots,y_s\in\C^{g_0}$,
allowing repetitions. There is a nonempty Zariski open set of the
remaining parameters, depending on this list, on which each fiber at
$y_i$ has $\delta=N^{g_0}g_0!$ branches for small nonzero $t$.
For each $\nu\in\{0,\ldots,N-1\}^{g_0}$ exactly $g_0!$ are given by
\begin{equation}\label{eq:branch-chart}
      U_a=t^{-m_0^2(2\nu_a+1)}V_a(t),
    \qquad V_a(0)\ne0 .
\end{equation}
On each branch the normalized coordinates $X=\mathsf G\Theta/l_0(\mathsf G\Theta)$
are power series. The values $l(X)$ have distinct constant terms
within each fiber.
\end{lemma}

\begin{proof}
After \eqref{eq:branch-chart} the least $t$-order of a term of
\eqref{eq:theta} is $-\kappa_\nu$, where
\[
  \kappa_\nu=m_0^2\sum_a\nu_a(\nu_a+1).
\]
Indeed the excess order is
$m_0^2\sum_a(m_a-\nu_a)(m_a-\nu_a-1)$. Multiply the column by
$t^{\kappa_\nu}V^{-\nu}$. Its constant terms are supported on the
classes $\nu+\epsilon\bmod N$ with $\epsilon\in\{0,1\}^{g_0}$, and
are $\eta(\nu+\epsilon)V^\epsilon$ there. These are the coordinates
of the Segre embedding of $(\bbP^1)^{g_0}$ after a diagonal change
of scale.

For fixed $y_i$ the restrictions of the forms in
\eqref{eq:fiber-equations} give $g_0$ general hyperplanes in this
embedding. Their intersection consists of $g_0!$ simple points in
the torus, since a general intersection is transverse, avoids the
boundary, and has degree
$[x_1\cdots x_{g_0}](x_1+\cdots+x_{g_0})^{g_0}=g_0!$.
The form $l_0$ can be chosen independently of the differences
$l_j-y_{ij}l_0$. We take it nonzero at all these points. The supports
for distinct $\nu$ are distinct since $N\ge3$, and every coordinate
on the support is nonzero. Thus the initial projective points are
distinct even across charts, and a general $l/l_0$ separates them.
Intersecting the finitely many nonempty open conditions gives the
assertion simultaneously for all $i$, including repetitions of a
projected value.

After the displayed rescaling the series converge normally for small
$|t|$ near each torus solution. Indeed on a compact neighborhood in
the torus the coefficients are bounded by $C^{1+\norm{m}^2}$ for
some $C$, while the excess order grows quadratically with positive
leading term. The invertible initial Jacobian therefore gives a unique
convergent lift of each solution by the implicit function theorem.

We may also impose that a cleared grid minor for absence of base
points in Section~\ref{sec:projection} be nonzero as a series.
Such a minor exists since general projection forms are base point free
on a fixed smooth complex fiber. Nonvanishing of one nonzero series
coefficient is a nonempty open condition by \eqref{eq:fourier-parameters}.
The projection is then finite of degree $\delta$ for all sufficiently
small nonzero $t$. The lifted points remain distinct and exhaust each
prescribed fiber.
\end{proof}

\subsection{The trace on a generic fiber}

In the power series notation we retain $t_i=l(X_i)$ for the value of the
primitive element on the branch at the $i$th mark. By
Lemma~\ref{lem:projection-branches} the trace in \eqref{eq:trace} is the
sum over all tuples of branches. By \eqref{eq:coordinate} we may use the
coordinates $X_i$ just constructed in place of $u_i(t_i)/f_i'(t_i)$,
retaining the factors $q_i(t_i)f_i'(t_i)^K$ in the trace. The values
$\hat t_i$ need not be roots of $f_i$ at these parameters. We therefore
include every tuple even when only one will contribute at the input.

\section{The Fourier expansion of a branch contribution}\label{sec:series}

Fix one branch for each $i$, and use this choice in every occurrence of
the corresponding mark. Write $z_i$ for its point on the universal
cover, $\nu_i$ for its chart, and $V_{ia}(t)$ for its units in
\eqref{eq:branch-chart}. As in \eqref{eq:weighted-polynomial}, the shifted
index $w=w(w^\circ)$ is affine in the signed digits $w^\circ$. In the
frames with normalized singleton and pair values, \eqref{eq:cube} gives
\begin{equation}\label{eq:analytic}
 F_w=
 F\!\left(\sum_i w_i z_i\right)
 \prod_i \omega(F(z_i))^{-A_i(w)}
 \prod_{i<j}\omega(F(z_i+z_j))^{-B_{ij}(w)} .
\end{equation}
Here $A_i(w)=2w_i^2-w_i\sum_jw_j$ and $B_{ij}(w)=w_iw_j$ as in
\eqref{eq:frame}. This is the same normalization as for the net in
\cite[Eq.~(3.1)]{Z}. Section~\ref{sec:clearing} proves the cleared
identity wherever these singleton and pair values are nonzero, even
if some intermediate division in the parity calculation would fail.

\subsection{The order of a summand}

Generically $\gamma$ in \eqref{eq:complex-basis} has order zero. Write
\[
 \omega(F(z_i))=t^{-\kappa_i}L_i(t),\qquad
 \omega(F(z_i+z_j))=t^{-\kappa_{ij}}L_{ij}(t).
\]
The orders are determined by the charts alone. In fact
\[
 \kappa_i=\kappa_{\nu_i},\qquad
 \kappa_{ij}=m_0^2\sum_a(\nu_{ia}+\nu_{ja}+1)^2 .
\]
For a single point the minimizing indices are the corners used in
Lemma~\ref{lem:projection-branches}. For a pair the unique minimizer
has $m_a=\nu_{ia}+\nu_{ja}+1$. The leading vectors in both cases are
nonzero. Thus one general $\omega$ makes all $L_i,L_{ij}$ units.

For the coordinate $*$ in \eqref{eq:analytic}, the term with
$m\equiv r\bmod N$ is
\begin{equation}\label{eq:fourier-term}
 \frac{\mathsf G_{*r}}{\gamma}\,t^{E(m,w)}\eta(m)
 \prod_{i,a} V_{ia}(t)^{m_aw_i}
 \prod_i L_i(t)^{-A_i(w)}
 \prod_{i<j} L_{ij}(t)^{-B_{ij}(w)},
\end{equation}
where
\begin{align}
 E(m,w)
 &=m_0^2\bigg(\norm{m}^2-\sum_a m_a\sum_i(2\nu_{ia}+1)w_i\bigg)
  \notag\\
 &\hspace{1.5em}+\sum_i\kappa_i A_i(w)
       +\sum_{i<j}\kappa_{ij}B_{ij}(w).
 \label{eq:fourier-order}
\end{align}
All exponents in this expression and in the external factors of
\eqref{eq:frame} are integral quadratics in the original digits and $m$.

The order can be negative, so we bound the poles of each summand
before truncating the Fourier series.

Let $B_1$ bound the absolute values of the sums
$\sum_i(2\nu_{ia}+1)w_i$ and $B_2$ the sum of absolute values of the
terms in the second line of \eqref{eq:fourier-order}. The digit bounds
give $B_1,B_2\le\D$ by summing absolute values, uniformly over the charts.
Since $2|m_a|B_1\le m_a^2+B_1^2$,
\begin{equation}\label{eq:fourier-lower}
 E(m,w)\ \ge\ \frac{m_0^2}{2}\big(\norm{m}^2-g_0 B_1^2\big)-B_2 .
\end{equation}
Choose an integer $M>m_0^2g_0 B_1^2/2+B_2$ of size at most $\D$.
Multiplication by $t^M$ makes all orders strictly positive. For each
$r\in\{0,\ldots,N-1\}^{g_0}$ put $m=r+Nz$. To keep the terms of
order at most $K_0$ before shifting, it suffices to add the single ball
$\norm{z}^2\le R_0^2$, where we may take
\[
 R_0^2=\left\lceil\frac{2}{N^2}
   \left(g_0B_1^2+\frac{2(K_0+B_2)}{m_0^2}
            +g_0(N-1)^2\right)\right\rceil .
\]
This follows from \eqref{eq:fourier-lower} and
$N^2\norm{z}^2\le2\norm{m}^2+2\norm{r}^2$. The squared radius is
at most $\D$, and all the exponents on the enlarged domain have
absolute value at most $\D$.

\subsection{Clearing the structural denominators}

Multiply \eqref{eq:fourier-term} by
$a(w^\circ)\widetilde C(w,\xi)$ and sum over the signed digits and
Fourier indices. By \eqref{eq:weighted-polynomial} and \eqref{eq:trace},
the multiplier left outside the sum is
\begin{equation}\label{eq:outside-branch}
   H^{D_1} D^{e_h}\prod_{i=1}^s q_i(t_i)f_i'(t_i)^K .
\end{equation}
In forming $D$ we use the explicit numerator and denominator polynomials
of \eqref{eq:denominator}. The degree in $\bb$ of the product
$D^{e_h}\prod_i q_i(t_i)f_i'(t_i)^K$ is at most $D_1\le\D$ by
Proposition~\ref{prop:degree}.

For a polynomial $J$ of structural degree at most $j$ evaluate
$H^jJ((H_i/H)_i)$ directly as a polynomial. At a product add the two
degree bounds, and at a sum multiply the term with smaller bound by the
appropriate power of $H$. This forms \eqref{eq:outside-branch} using
only $H,H_i$ and the remaining inputs, even when $H$ has positive
$t$-order. The divisions defining $X_i$ have unit denominators after
removing the common order in \eqref{eq:branch-chart}. Hence
\eqref{eq:outside-branch} has no negative powers of $t$.

More precisely, first split the fiber algebras over the Laurent series
field with algebraically closed constant field. The initial values of
the $\delta$ roots of each $f_i$ are distinct. Evaluation at the roots
thus identifies the algebra with a product, in which the trace is the
sum of the components. This proves the branch formula before truncation,
even if $H(0)=0$. Write $J_b(t)$ for \eqref{eq:outside-branch} on a
tuple $b$ of branches and $S_b(t)$ for its inner weighted sum.
Then $J_b$ and $t^M S_b$ are power series. For $0\le j\le K_0$,
\[
 [t^j](H^{D_1}R)=
      [t^{j+M}]\sum_b J_b(t)\bigl(t^M S_b(t)\bigr).
\]
The sum on the right includes every tuple, independently of the values
of $\hat t_i$. Terms outside the indicated Fourier ball have shifted
order greater than $K_0+M$, even after multiplication by $J_b$.
The displayed coefficient therefore uses only the two power series
modulo $t^{K_0+M+1}$. In particular no inverse of a positive-order
grid determinant is needed.

\section{Exact arithmetic on the branches}\label{sec:arithmetic}

We describe the calculation at a specialization of the parameters in a
fixed cyclotomic field $K_{\rm cyc}$. The specializations in
Section~\ref{sec:interpolation} have bit length at most $\D$ and satisfy
the open conditions used above. We compute the series by coefficient
recursion over finite algebras. Convergence was used to identify the
series with the complex trace. All their coefficients will be obtained
by exact arithmetic.

\subsection{The initial algebras}

There are $N^{g_0s}\le\D$ tuples $(\nu_1,\ldots,\nu_s)$ of charts.
For one such tuple let $\mathcal A_i$ be the coordinate algebra over
$K_{\rm cyc}$ of the initial intersection for the $i$th mark. By
Lemma~\ref{lem:projection-branches} it is finite \'etale of rank $g_0!$.
Work over
\[
     \mathcal A=\bigotimes_{i=1}^s\mathcal A_i,
     \qquad
     \dim_{K_{\rm cyc}}\mathcal A=(g_0!)^s\le\D .
\]
The tensor factors are separate even if two marks have the same projected
value. Each initial system has fixed size and degree, so elimination
gives its multiplication table in time polynomial in the coefficient bit
length. In each factor the constant Jacobian is invertible. Solving
successively for the coefficients of $V_{ia}(t)$ therefore gives all
branches in that chart at once. The orders in \eqref{eq:fourier-order}
are common to every component of $\mathcal A$. Taking
$\Tr_{\mathcal A/K_{\rm cyc}}$ coefficientwise sums precisely the
geometric branch values of this tuple.

Lemma~\ref{lem:numerical} requires one rational power basis. Regard
$\mathcal A$ as a finite \'etale algebra over $\Q$, including the
cyclotomic field in the basis. For a rational basis $b_1,\ldots,b_v$
try the elements
\[
      \alpha_c=\sum_{j=1}^v c^{j-1}b_j,\qquad c\in\Z .
\]
There are $v$ distinct $\Q$-algebra homomorphisms
$\mathcal A\to\overline{\Q}$, even when $\mathcal A$ is a product
of fields. For any two, equality of their values on $\alpha_c$ is
a nonzero polynomial condition of degree at most $v-1$. At most
$(v-1)\binom v2$ integers fail to separate these homomorphisms.
Test the determinant of $1,\alpha_c,\ldots,\alpha_c^{v-1}$, and use
the first successful choice. Expressing $\alpha_c^v$ in this basis
gives the monic relation. Retain the change of basis to compute the
relative trace over $K_{\rm cyc}$.

\subsection{Bit lengths}

Put $K_1=K_0+M$. All coefficients needed through order $K_1$ have
bit length bounded by $\D$. We give details for the implicit recursion,
where a bound on the number of arithmetic operations alone would not
control the denominators.

In each chart remove the common power of $t$ and $V^\nu$ as in
Lemma~\ref{lem:projection-branches}, and expand the resulting equations
at $V(0)$ in the displacement $W=V-V(0)$. The excess order formula
bounds all lattice indices occurring through order $K_1$ by
$O(1+\sqrt{K_1})$. It suffices to retain degree $K_1$ in $W$ since
$W$ has positive order. Ordinary binomial expansion, also for negative
powers of the units, gives at most $\D$ coefficients of bit length at
most $\D$, as the number of variables in a single chart is fixed.

Move the constant Jacobian times $W$ to the left and apply its inverse.
In a recursive expansion of a coefficient of order $k\ge1$, each leaf
has positive $t$-order. Each remaining term linear in $W$ also has a
coefficient divisible by $t$, and all other internal vertices have
at least two children.
Thus each expansion tree has $O(k)$ vertices. Expand an $r$-fold
product with $r\ge2$ as $r-1$ binary products. The number of vertices
is still $O(k)$ since the sum of the numbers of children counts the
edges of the original tree. Each multiplication now uses a bounded
number of basis indices. A common denominator
for the input coefficients, inverse Jacobian and multiplication table,
raised to $O(k+1)$, clears every such tree. The number of ordered tree
shapes is at most exponential in $k$, and each vertex has at most
$\D$ choices of terms and basis indices.
Thus summing all the contributions adds at most
$O((k+1)\log(2+\D))$ bits. This proves the claimed bit bound for the
recursion, which we implement by ordinary truncated products.

The tensor multiplication tables use products of $s$ entries. Powers
up to degree $v$ and determinants of size at most $v$ in the basis
calculation have bit length polynomial in $v$ and in the original bit
lengths, by a common denominator and the determinant bound. For the
parity polynomials, each step has bounded degree in a bounded number
of inputs. The logarithm of the number of terms before collection
therefore grows at most by a fixed factor plus a constant at each of
$O(s)$ steps. Products over the $2^s$ parity classes, powering by
$e_h$ and the remaining products in \eqref{eq:outside-branch} preserve
the bound $\D$ on bit lengths. These estimates also cover truncation
of unit inverses by the geometric series after the constant term has
been inverted.

\subsection{Reduction to the numerical lemma}

For any analytic unit $L(t)$ with exponent $Q$, let $L^+(t)$ and
$L^-(t)$ be the truncations of $L(t)$ and $L(t)^{-1}$ through order
$K_1$. For an integer $J>\max |Q|$ on all the balls we have
\begin{equation}\label{eq:unit-powers}
 L(t)^Q\equiv L^+(t)^{Q+J}L^-(t)^J\pmod{t^{K_1+1}} .
\end{equation}
We use the same rule for constant units. The external factors
$b(\xi)^{Q+J}c(\xi)^J$ of Section~\ref{sec:trace} retain their two
prescribed representatives. The equality $c=b^{-1}$ is required only
in the input ring.

For a fixed residue $r$, take the scalar series $\mathsf G_{*r}/\gamma$
outside the sum. After \eqref{eq:unit-powers} the remaining products
are ordinary polynomials in $t$. Write $d_\lambda$ for the degree
bound of each polynomial base and $W_\lambda$ for the upper bound on
its shifted exponent. Including the shifted power of $t$ itself, a
common degree bound is
\[
 D_2=M+E_{\max}+\sum_\lambda d_\lambda W_\lambda\le\D ,
\]
where $E_{\max}$ bounds $|E(m,w)|$ on the enlarged balls. Evaluate the
weighted sum at the integer nodes $1,\ldots,D_2+1$.
Each evaluation has the form \eqref{eq:numerical} over the rational
power basis of $\mathcal A$ with the one extra ball of
Section~\ref{sec:series}. All exponents are positive, and their
coefficients have polynomial bit length in $n$ by the explicit shifts
and \eqref{eq:fourier-order}.

The two polynomial representatives in \eqref{eq:unit-powers} need
not be reciprocal at a node. Evaluation at a nonzero integer does
not factor through the quotient by $t^{K_1+1}$. We evaluate the
ordinary polynomial products of the chosen representatives and
interpolate through the full degree $D_2$. This works over $\mathcal A$
since every nonzero integer difference of nodes is a unit there.
Only then do we reduce the answer modulo $t^{K_1+1}$ and apply
\eqref{eq:unit-powers}. Truncate the outside factors, including
$\mathsf G_{*r}/\gamma$, to the same precision, multiply, and take
the trace over $K_{\rm cyc}$ for each chart tuple. Summing also over
the residues and reading degrees $M$ through $M+K_0$ gives precisely
the required coefficients of $H^{D_1}R$.
The number of calls to Lemma~\ref{lem:numerical} is bounded by $\D$,
and the remaining bit cost is bounded by $\D$. The total still satisfies
\eqref{eq:numerical}.

\section{Integral interpolation and specialization}\label{sec:interpolation}

For each monomial $\mathfrak m$ of total degree at most $D_1$ in
$\bb,\omega,\xi$ introduce one unknown integer $c_{\mathfrak m}$.
For every surviving marking we require
\begin{equation}\label{eq:interpolation-system}
 \sum_{\mathfrak m} c_{\mathfrak m}
  [t^j]\bigl(H^{D_1}\mathfrak m\bigr)
   =[t^j]\bigl(H^{D_1}R\bigr),\qquad 0\le j\le K_0 ,
\end{equation}
after the substitution \eqref{eq:structural-fractions}. The left side
uses the grid determinants alone. The right side is obtained by the
calculation of Section~\ref{sec:arithmetic}. The equations must hold
identically in the remaining parameters. We show that this can be
enforced at a finite set of specializations of size at most $\D$.

\subsection{The interpolation grid}

Both sides of \eqref{eq:interpolation-system} are Laurent polynomials
in $d_a,\beta_{ac}$ and polynomials in the entries of $\mathsf G$, the coefficients
of the forms and $\xi$. To see the bound on Laurent exponents, a term
of $t$-degree $j$ in a product of theta constants comes from vectors
$v$ with $\sum_v\norm{v}^2=j$, counting repetitions. Its diagonal
exponents sum to $j$ and its off-diagonal exponents have absolute
value at most $j/2$ by $2|v_av_c|\le v_a^2+v_c^2$. The other degrees
are bounded by the fixed degrees in \eqref{eq:structural-fractions}
times $D_1$, together with the degrees in $\omega,\xi$ from the
monomials. For the right side these same bounds follow from
Proposition~\ref{prop:degree}.
In particular the implicit series used for evaluation introduce no
additional parameter dependence in the resulting coefficients.
After clearing Laurent powers all degrees are bounded by $\D$.

For a fixed surviving marking we also need a nonzero polynomial
$\Delta$ whose nonvanishing suffices for the calculations. Include
the torus parameters, $\det\mathsf G$, the external unit representatives,
the constant terms of $\gamma$ and $\omega(\mathsf G\Theta(0))$, and
the first generically nonzero coefficient of $H$. This last coefficient
is found by Lemma~\ref{lem:theta-cutoff} and \eqref{eq:fourier-parameters}.
It suffices for all selected minors since $H$ contains their cleared
product. We clear Laurent powers throughout.

The initial Segre cuts must avoid the coordinate boundary and the zero
of $l_0$, have invertible Jacobians, and be separated by $l/l_0$ within
each fiber. We also need nonzero leading values of the singleton and
pair normalizers of Section~\ref{sec:series}. Each failure can be
expressed using at most two initial points in a fixed number of charts.
For example, failure of separation is equality of the two ratios at
distinct projective points. On affine charts one can impose nonvanishing
of a coordinate difference by adjoining its inverse. Use the finitely
many affine charts of the Segre variety for the boundary tests.
At every retained parameter point the four hyperplanes therefore
intersect properly and transversely. Their intersection number on
the Segre fourfold is $4!=24$, so the full set of simple torus
solutions is available at each such specialization.

\emph{The order of specialization.}
Write $\mathbf a$ for the remaining parameters, including $\xi$.
Substitute $y_i=y_i(\xi)$ in the bad systems \emph{before} elimination.
An exclusion polynomial for independent projected values could vanish
identically under this substitution. To see that the new systems have
no solution over $\overline{K_{\rm cyc}(\mathbf a)}$, first fix $\xi$
away from the roots of the external unit representatives. These are
nonzero polynomials since they represent units at the input.
Lemma~\ref{lem:projection-branches} applies to the resulting fixed
list, even if some entries coincide. Its open conditions intersect
the open set for the surviving marking since the parameter space is
irreducible and $H$ is independent of $\xi$. Then $\omega$ must avoid
only finitely many proper hyperplanes by Section~\ref{sec:series}.
This argument works for every such $\xi$. In particular one may
choose $\xi$ transcendental over $K_{\rm cyc}$ and the other
parameters algebraically independent over $K_{\rm cyc}(\xi)$ inside
these opens. This realizes the geometric generic case.

\emph{Effective exclusions.}
For one bad system write its equations as $F_j(\mathbf a,Z)=0$,
with $Z$ the point and inverse variables. Their number and their
degrees in $Z$ are bounded by constants. Over $K_{\rm cyc}(\mathbf a)$
solve for a certificate
\[
                    1=\sum_j C_j(Z)F_j(\mathbf a,Z).
\]
The effective Nullstellensatz gives a fixed bound on the degrees of
the $C_j$ in $Z$ \cite[Theorem~1.5 and Corollary~1.9]{Kollar}.
To apply the corollary, omit zero equations, handle a nonzero constant
directly and cube every positive-degree equation to avoid degree two.
This keeps the zero set and gives a certificate for the original
equations by absorbing the squares into the multipliers.

Coefficient comparison is now a linear system of fixed size. Set the
free variables to zero and clear a nonzero pivot determinant $D_0$
by Cramer's rule. The resulting polynomial identity puts $D_0$ in
the ideal generated by the $F_j$ over $K_{\rm cyc}[\mathbf a,Z]$.
Thus every parameter value admitting a bad point makes $D_0$ vanish.
The substituted coefficients have degrees and bit lengths at most
$\D$, so the same holds for $D_0$. Multiplying these determinants
for $O(1+s^2)$ tests up to fixed factors, together with the preceding
exclusions, gives the required nonzero $\Delta$ within the same bounds.

Use in each parameter an integer grid of side greater than the sum of
the degree bounds for $\Delta$ and for the cleared equations. The
number of parameters is fixed, so the grid has at most $\D$ points.
Impose \eqref{eq:interpolation-system} at the points with $\Delta\ne0$.
If an equation holds there, its cleared difference times $\Delta$
vanishes on the whole grid. Successive univariate interpolation shows
that this product vanishes identically. Since $\Delta$ is nonzero,
the equation is an identity.

\subsection{Return to the input ring}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:sum}]
Expand all entries of the combined system in a rational basis of the
cyclotomic field and clear rational denominators. Its dimensions and
entry bit lengths are at most $\D$. An integral solution exists by the
construction of \eqref{eq:trace}, which gives one polynomial valid for
all markings. Smith or Hermite normal form yields such a solution in
polynomial bit time in the size of the system \cite{H}.

Let $R^\circ\in\Z[\bb,\omega,\xi]$ be \emph{any} such solution.
For a surviving marking, substitute \eqref{eq:structural-fractions}
in $H^{D_1}(R^\circ-R)$. This is a polynomial in the theta constants,
homogeneous of degree $eD_1$. With the forms, $\mathsf G$ and $\xi$
fixed, write $a_T$ for its Fourier coefficients. The coefficient at
$t^j$ in \eqref{eq:fourier-parameters} is
\[
  \sum_{2L_0\tr(T)=j} a_T
     \prod_a d_a^{2L_0 T_{aa}}
     \prod_{a<c}\beta_{ac}^{2L_0 T_{ac}} .
\]
The sum is finite by positive semidefiniteness and bounded denominators.
Distinct symmetric indices give distinct Laurent monomials. Since the
display vanishes identically for $0\le j\le K_0$, every coefficient
required by Lemma~\ref{lem:theta-cutoff} vanishes. It follows that
$H^{D_1}(R^\circ-R)=0$ throughout the complex family. Consequently
$R^\circ=R$ wherever $H\ne0$, even if the point lies outside the
open set used in the branch calculation.

Put $a=u+v_p(D_w)$ and let $\mathcal O$ be the complete unramified
ring underlying the computation. Work for the proof in a finite unramified
extension $\mathcal O'$ containing the given lift. Choose lifts
of the linear forms and the power-basis generator. Let
$\widetilde{\bb}$ be the exact structural tuple defined on this
lift by the selected minors. These minors are units, so the tuple
reduces to the computed one in $\mathcal O'/p^a$. No exact lift
has to be found by the algorithm.

Include $\widetilde{\bb},\widetilde\omega,\widetilde\xi$ together
with the geometric data in the finitely generated field of
Section~\ref{sec:family}. Under its embedding into $\C$ the induced
marking survives and $H\ne0$ by the choice of minors. The external
polynomials are the same fixed integer polynomials on both sides.
The complex identity therefore gives, by injectivity of the embedding,
\[
 R^\circ(\widetilde{\bb},\widetilde\omega,\widetilde\xi)
       =R(\widetilde{\bb},\widetilde\omega,\widetilde\xi)
           \quad\text{in }\mathcal O'.
\]
Both evaluations are integral. Reduce this equality modulo $p^a$ and
use the injection $\mathcal O/p^a\hookrightarrow\mathcal O'/p^a$.
Neither $H$ nor any denominator from solving the interpolation
system is inverted in the input ring. In particular the possible
nonuniqueness of $R^\circ$ has no effect on the answer.

Only now do the prescribed external representatives have to satisfy
$f_i(\hat t_i)=0$ and the inverse relations for the scalar bases.
These congruences hold in $\mathcal O/p^a$ by construction, so
\eqref{eq:selector} applies. Divide out the
units $\prod_i f_i'(\hat t_i)^{K+1}$ and $D^{e_h}$, and multiply by the
recorded origin value $\rho$ of Section~\ref{sec:coords}. The result
is the left side of \eqref{eq:mass} for the samples $\theta(2W+2jV)$.
Dividing by $D_w$ as in Section~\ref{sec:digits} gives \eqref{eq:sum}
modulo $p^u$. The number of specializations, markings and numerical
calls per specialization is bounded by $\D$. Together with the sample
and projection costs of Sections~\ref{sec:coords}--\ref{sec:projection},
this proves the time bound.

\emph{Space for one summation.}
Store the fixed grid data, the $s$ marks, the pair values and the
$2^s$ parity entries. Each label has polynomial bit length and each
scalar occupies at most $\D$ bits, since $a\le\D$ and
$\log|k|=n^{O(1)}$. Section~\ref{sec:forms} covers direct summation for
bounded inputs. In the reconstruction, \eqref{eq:weighted-polynomial}
serves to specify the trace. We evaluate the cleared recurrences
of Section~\ref{sec:series} in the truncated algebras without listing
the digit terms or the expansion trees of Section~\ref{sec:arithmetic}.
For a chart tuple of rational rank $v$ a multiplication table has
at most $v^3$ entries and a series through order $K_1$ has
$(K_1+1)v$ rational coordinates. The ranks, orders, coefficient bit
lengths and number of such series are all bounded by $\D$.

Run Lemma~\ref{lem:numerical} successively at the required nodes.
Its workspace can be reused after each output is copied. The number
of parameters is fixed, and the number of grid values, the two
dimensions of the integer system and the bit length of each entry
are bounded by $\D$. The system and the polynomial-time normal form
calculation therefore fit in $\D$ bits. Neither the embedding into
$\C$ nor the auxiliary lift over $\mathcal O'$ is computed.
The only additional workspace needed while obtaining samples is
that of the current evaluation.
\end{proof}

\section{An isotropic plane determined by the input}\label{sec:plane}

We return to the prime-order problem. Throughout
Sections~\ref{sec:plane}--\ref{sec:complex}, assume $\ell>3$ and
$\ell\ne p$. Write $wP=([w_i]P)_{i=1}^4$ for a vector $w$ over
$\F_\ell$. Fix $a_0,b_0\in\F_\ell$ with $a_0^2+b_0^2=-1$ as in
Section~\ref{sec:conic}. Set
\[
\begin{aligned}
 e_1&=(1,0,a_0,b_0),& e_2&=(0,1,-b_0,a_0),\\
 d_1&=(1,0,-a_0,-b_0)/2,&d_2&=(0,1,b_0,-a_0)/2 .
\end{aligned}
\]
The only nonzero pairings in this basis, up to symmetry, are
$e_i\cdot d_i=1$. Put
\begin{equation}\label{eq:pencil}
 u(X)=e_1+Xd_2,\qquad v(X)=e_2-Xd_1,\qquad
 V_X=\Span_{\F_\ell}\{u(X),v(X)\}.
\end{equation}
The Gram matrix of $u(X),v(X)$ vanishes. Hence $V_X^\perp=V_X$.
Comparing the $e_i$-coefficients and then the $d_i$-coefficients gives
$V_X\cap V_{X'}=0$ for $X\ne X'$. Write $u=u(x)$, $v=v(x)$,
$U=\langle u\rangle$ and $V=V_x$. The inputs supply
\[
             uP=e_1P+d_2Q,\qquad vP=e_2P-d_1Q .
\]
In particular no auxiliary point such as $[x^2]P$ is required.

\begin{lemma}\label{lem:matrix}
The lattice $\Lambda=\{z\in\Z^4:z\bmod\ell\in V\}$ has a row basis $M$
with
\begin{equation}\label{eq:matrix}
 M^\top M=MM^\top=\ell I_4,\qquad
 \ker(M\bmod\ell)=\operatorname{row}(M\bmod\ell)=V .
\end{equation}
\end{lemma}
\begin{proof}
The lattice has covolume $\ell^2$. Its inner products lie in $\ell\Z$
by isotropy, so $\ell^{-1/2}\Lambda$ is integral and unimodular.
In dimensions one through four the open ball of radius $\sqrt 2$ has
volume greater than $2^{\dim}$. Minkowski's convex body theorem gives
a nonzero vector of squared norm less than two, hence of norm one.
It splits off orthogonally over $\Z$, leaving another integral unimodular
lattice. Induction gives an orthonormal basis. Rescaling gives the first
equality, and reduction of the row lattice gives the second since
$V^\perp=V$. Any two such bases differ by an integral orthogonal
matrix, hence by a signed permutation of the rows.
\end{proof}

The algorithm does not know $M$. The role of the two sums is to
determine a polynomial invariant of its rows.

\section{Descent of the line and plane sums}\label{sec:descent}

Work over a complete unramified discrete valuation ring of residue
characteristic $p$ with a smooth lift of \eqref{eq:curve}. We may enlarge
the ring by a finite unramified extension for geometric constructions.
All torsion used in this section has order prime to $p$, so its points
lift uniquely as torsion points after the residue field is enlarged.
We use the same letters for these lifts. In particular $Q=[x]P$ on
the lift. Write
\[
 H_P=\langle P\rangle,\quad L_E=\OO_E([O]),\quad
 \mathcal M=[\ell]^*L_E,\quad N=\mathcal M^{\boxtimes4}.
\]
Rigidify $L_E$ at the origin over the original lift, before any
extension for the auxiliary torsion, and use the pullback
rigidifications. Let
$\sigma$ be the pullback to $\mathcal M$ of the origin section and
$\Sigma=\sigma^{\boxtimes4}$. The normalization is specified in
Section~\ref{sec:lifts}.

\subsection{Translation operators}

Our convention for a theta-group element over $t$ is a family of maps
$T_z:N_{z+t}\to N_z$, acting by $(Ts)(z)=T_zs(z+t)$.
The same convention applies on one factor. For $D\in E[\ell]$ the
canonical lift $T_D$ on $\mathcal M$ fixes $\sigma$. Choose
$\widetilde P$ with $[\ell]\widetilde P=P$. It belongs to
$K(\mathcal M)=E[\ell^2]$, the kernel of the polarization. There is a
unique lift $A$ over this point satisfying
\begin{equation}\label{eq:symmetric}
                 A^\ell=T_P,\qquad IAI^{-1}=A^{-1},
\end{equation}
where $I$ is the rigidified inversion. Indeed the fiber of the theta
group is a $\mathbb G_m$-torsor over a local ring. Starting with any lift,
rescale it by an $\ell$th root of a unit to impose the first equality.
This requires at most an unramified extension. Then
$IAI^{-1}=\lambda A^{-1}$ with $\lambda^\ell=1$. Rescaling by the
unique $c\in\mu_\ell$ with $c^2=\lambda^{-1}$ gives both conditions
and proves uniqueness.

For an integral vector $w$ let $A_w=\boxtimes_i A^{w_i}$. It follows
that $A_w\Sigma$ depends only on $w\bmod\ell$, since $T_P$ fixes
$\sigma$. This periodicity concerns values on this section. The
operator $A^\ell$ itself lies over $P$. For $W=U$ or $V$ put
\begin{equation}\label{eq:SW}
 S_W=\sum_{w\in W}A_w\Sigma,\qquad
 K_W=H_P^4+D W^\perp+\widetilde P W ,
\end{equation}
where $D\in E[\ell]$ is independent of $P$. In the last term integer
representatives are understood modulo the first summand.

\begin{proposition}\label{prop:descent}
The section $S_W$ descends along $\pi_W:E^4\to E^4/K_W$ to a section
of a symmetric principal line bundle. Its reduction is nonzero as a
section. For the plane $V$, on both geometric fibers one has
\begin{equation}\label{eq:divisor}
 S_V(Z)=0\quad\Longleftrightarrow\quad
          (MZ)_i\in H_P\quad\text{for at least one }i .
\end{equation}
\end{proposition}

\begin{proof}
The theta commutator on $E[\ell^2]$ is perfect, with $E[\ell]$
maximal isotropic. The character of $E[\ell]$ given by commutation
with $A$ is nontrivial, and its kernel is $H_P$ since $T_P=A^\ell$.
Thus $AT_D=\zeta T_D A$ for a primitive $\ell$th root $\zeta$.
The translates $A_w\Sigma$ have distinct characters under the canonical
$E[\ell]^4$ translations. As $\ell$ is a unit the characters remain
distinct on reduction. Each translate has nonzero reduction, so their
sum does too.

The first two summands in $K_W$ have joint order $\ell^{8-\dim W}$.
Applying $[\ell]$ shows that adjoining the last multiplies this by
$\ell^{\dim W}$. The canonical lifts on the first two summands commute
with the $A_w$ since $A^\ell=T_P$ and the commutator with $T_{Dz}$
is $\zeta^{w\cdot z}=1$ for $z\in W^\perp$. A relation in the last
summand modulo the first two has integral coefficient vector $\ell h$
by applying $[\ell]$. Its lift is the prescribed canonical translation
by $hP$. Hence these operators give a splitting over $K_W$. It respects
inversion by \eqref{eq:symmetric} and fixes $S_W$, the last summand
acting by permutation.

Put $X=E^4$. Over the unramified base the quotient $Y=X/K_W$ exists
as an abelian scheme \cite[Proposition~2.5.1]{Carls}. Its quotient
map is a finite \'etale torsor under $K_W$. Via
$X\times_Y X\simeq X\times K_W$, $(z,z+h)\leftrightarrow(z,h)$,
the chosen maps $N_{z+h}\to N_z$ identify the two pullbacks of $N$.
The splitting law is exactly the cocycle condition on $X\times K_W^2$.
Faithfully flat descent \cite{Descent} therefore gives a line bundle
on $Y$ and descends $S_W$ by invariance. Compatibility with inversion
descends the symmetry, and ampleness follows by finite surjective
pullback. This is the relative form of the construction in
\cite[Chapter~VIII]{M}. The polarization degree is
$\ell^{16}/(\ell^8)^2=1$. These constructions commute with reduction
\cite{AV,FC}. For $W=U$ write the data as
\begin{equation}\label{eq:pi}
 \pi:E^4\longrightarrow A_1,\qquad
 \pi^*L_1=N,\qquad \pi^*\theta_1=S_U ,
\end{equation}
using the rigidification at zero to identify the lines.

For $W=V$, put $\eta:E\to E'=E/H_P$ and
$\psi=\eta^{\times4}\circ M$. The matrix $M$ preserves $H_P^4$,
kills $D V^\perp$ and sends $\widetilde P V$ into $H_P^4$ by
\eqref{eq:matrix}. Thus $K_V\subseteq\ker\psi$. As
$\deg M=(\det M)^2=\ell^4$, both groups have order $\ell^8$.
The points of $H_P$ sum to $O$ because $\ell$ is odd, whence
$\eta^*\OO_{E'}([O])\simeq L_E^\ell$. By the cube and
$M^\top M=\ell I_4$, pulling the product principal bundle back by
$\psi$ gives $N$. The canonical splitting and the one just constructed
differ by an inversion-invariant character of $K_V$. Its square is
trivial and $K_V$ has odd order, so the two splittings coincide.
The space of sections downstairs has rank one. The proportionality
factor with the product of the four origin sections is a unit by
nonvanishing on reduction. Its divisor gives \eqref{eq:divisor}.
\end{proof}

\section{Coherent lifts and inversion symmetry}\label{sec:lifts}

We work with one lift for each auxiliary prime. We first specify
the ring and the frames on it. Section~\ref{sec:deterministic}
constructs the auxiliary points and evaluates the resulting products.

\subsection{The coefficient ring for a probe}

For a prime $r>4$ distinct from $p,\ell$, choose an odd grid prime $m_0$
as in \eqref{eq:grid}, different from $p,\ell,r$. A fixed list of four
such candidate primes suffices. In the rest of the construction write
$m=rm_0$. Let $k=\F_q(E[m])$ and fix a basis $h_1,h_2$ of $E[m]$.
Frobenius acts on this basis, so $[k:\F_q]\le|\GL_2(\Z/m)|\le m^4$.
We take $r=O(n)$ as in Section~\ref{sec:recovery}. Since $q\ge(\sqrt\ell-1)^2$, we have
$2^{\Omega(n)}\le |k|$ and $\log|k|=n^{O(1)}$.
Section~\ref{sec:torsion} implements the arithmetic over $k$.

Put $R=W(k)$. A finite unramified extension $R'$ containing the
geometric choices of Section~\ref{sec:descent} is needed only in the
proof. The inclusion $R\to R'$ remains injective modulo every $p^u$.
Choose a single lift of the Weierstrass coefficients for this probe.
Lift $P,Q,h_1,h_2$ by Hensel's lemma on their prime-to-$p$ torsion
schemes. All integer relations are preserved by uniqueness. Fix these
data once at precision $p^{1+2e}$, where $e=v_p(D_w)$, taking reductions
for every lower precision.

Here is the cost of the lift, including when the torsion order is
exponential in $n$. Let $M$ be $\ell$ or $m$ and suppose a point
killed by $M$ is known modulo $p^h$. Lift it on the smooth curve to
any $Y$ modulo $p^{2h}$ by solving in a local coordinate with unit
partial derivative. Put $T=[M]Y$. The kernel of reduction modulo $p^h$
is the tangent module at the identity with coefficients in the
square-zero ideal $p^hR/p^{2h}R$. In particular $[p^h]T=O$.
Choose $0\le a<p^h$ with $aM\equiv1\bmod p^h$. Then
\[
                         Y-[a]T
\]
has the prescribed reduction and is killed by $M$. Multiplication by
$M$ is invertible on the kernel, proving uniqueness.

The group law on the universal smooth Weierstrass curve is a morphism
on a quasi-compact source. Fix a finite cover by local formulas and
choose a chart at the residue points for each operation. Its
denominators remain units over the truncated ring. Binary scalar
multiplication thus requires $O(\log M+h\log p)$ group operations
per doubling of precision. The cost is polynomial in $\log M$,
$\log|k|$ and the final precision, hence at most $\D$ here. The
following identities are proved over the complete rings and then reduced.

\subsection{Transport in a symmetric line bundle}

\begin{lemma}[Quadratic transport]\label{lem:transport}
Let $N$ be a symmetric line bundle rigidified at zero on an abelian
scheme over $R'$. Let $t\in K(N)$ and let $T$ be a theta-group lift
over $t$. \emph{Assume that the lift respects inversion}, in the sense
that
\begin{equation}\label{eq:invassumption}
                         ITI^{-1}=T^{-1}
\end{equation}
for the rigidified inversion $I$ on $N$. Put $c=T_0\in N_t^\vee$ and
write $\tau_t(z)$ for the rigidified dual trivialization of the line
\[
             B(z,t)=N_{z+t}\otimes N_z^{-1}\otimes N_t^{-1}.
\]
For every $j\in\Z$ the fiber map $(T^j)_z:N_{z+jt}\to N_z$ is, under
\eqref{eq:cube},
\begin{equation}\label{eq:transport}
              (T^j)_z=c^{\,j^2}\otimes\tau_t(z)^j .
\end{equation}
\end{lemma}

\begin{proof}
For fixed $t\in K(N)$ the bundle $B(-,t)$ is trivial. Its
trivialization taking value one at zero is unique. The biextension
identity gives
$\tau_t(z+z')=\tau_t(z)\otimes\tau_t(z')$, since both sides respect
the same rigidification and their ratio is a global unit on the product.
Thus $T_z=c\otimes\tau_t(z)$. Iterating the fiber maps gives
\begin{equation}\label{eq:iterate}
 (T^j)_z=c^j\otimes\tau_t(z)^j\otimes\tau_t(t)^{\binom j2}.
\end{equation}
Indeed, composing at $z+jt$ adds the factor
$c\otimes\tau_t(z)\otimes\tau_t(t)^j$. The same recurrence read
backward proves the formula for negative $j$.

The cube identifies $B(t,t)$ with $N_t^2$ and $N_{-t}$ with $N_t$.
At zero, inversion identifies the fiber map of $ITI^{-1}$ with $c$.
Equation~\eqref{eq:iterate} for $j=-1$ gives $c^{-1}\otimes\tau_t(t)$
for the fiber map of $T^{-1}$. By \eqref{eq:invassumption},
$\tau_t(t)=c^2$ as elements of $(N_t^2)^\vee$.
Substitution gives \eqref{eq:transport} since $j+2\binom j2=j^2$.
The binomial coefficient is an integer throughout, so the argument
works also in residue characteristic two.
\end{proof}

Symmetry of the bundle alone leaves a scalar ambiguity in the lift.
For example $t=0$ and $T=\lambda\,\mathrm{id}$ give $\lambda^j$.
If $\lambda^2\ne1$, the quadratic expression already fails at $j=2$.
The lifts in \eqref{eq:symmetric}, their integral powers and their
external products all satisfy \eqref{eq:invassumption}.

For a list $Z(a)=\sum_i a_i Z_i$ with dual frame $\eps(a)$, the lemma
gives the identity of functionals
\begin{equation}\label{eq:joint-frame}
 \eps(a)\circ (T^j)_{Z(a)}
 =\eps(a)\otimes c^{j^2}\otimes
              \bigotimes_i \tau_t(Z_i)^{ja_i}.
\end{equation}
The right side specifies a coherent frame on the enlarged list
$(Z_i,t)$. This comparison precedes evaluation of any section. It
therefore holds at zeros, and a rigidified pullback $N=\varphi^*L$
identifies it with the same comparison on the image list, including
when that list satisfies relations.

\subsection{Elliptic nets}

We recall the normalization of \cite[Section~3]{Z}. In
\eqref{eq:curve} write $L(x)=a_1x+a_3$ and
$N(x)=x^3+a_2x^2+a_4x+a_6$ locally for the Weierstrass polynomials.
For columns $R_j=(x_j,y_j)$ let $Z_j=2y_j+L(x_j)$ and
$R_v=\sum_j[v_j]R_j$. Write
\[
 A_j(v)=2v_j^2-v_j\sum_i v_i,\qquad B_{ij}(v)=v_iv_j .
\]
In the complex parametrization $x=\wp-(a_1^2+4a_2)/12$,
$2y+L(x)=-\wp'$, denote the Weierstrass sigma function by
$\sigma_E$ to distinguish it from the pulled-back section $\sigma$.
The net is
\begin{equation}\label{eq:net}
 W_v=\frac{\sigma_E(\sum_j v_j z_j)}
 {\prod_j\sigma_E(z_j)^{A_j(v)}
   \prod_{i<j}\sigma_E(z_i+z_j)^{B_{ij}(v)}} .
\end{equation}
Normalize the origin section of $L_E$ over $R$ to first derivative
one in this parameter, whose first-order term at $O$ is $x/y$.
This fixes the scale before pullback by $[\ell]$, so $\sigma$ is
defined over $R$.
The section values at each singleton and each pair sum are one in
the net frames. Expanding \eqref{eq:cube} with these choices gives
exactly the powers in \eqref{eq:net}. When the $Z_j$ and the differences
$x_i-x_j$ are units, the determinant formula of
\cite[Eq.~(3.2) and Lemma~3.1]{Z} gives the integral extension.
In particular $W_v$ reduces to zero precisely when $R_v$ reduces to $O$.
The comparison with the rigidified frames holds over the lift by
the characteristic-zero identity and integrality.

On each factor put $D_\nu=[\ell]h_\nu$ and $Z(c)=c_1h_1+c_2h_2$.
Let $\lambda_c$ be the frame on $\mathcal M$ pulled back from
the net on $(D_1,D_2)$. In Section~\ref{sec:joint-product} we
will add the two columns $P,Q$ to this list.

For nets with at most four columns whose reductions have odd order
greater than one and are pairwise distinct up to sign, all the $Z_j$ and abscissa differences
are units, even at $p=2$. To evaluate $W_t$, choose a bounded vector
$b_0\equiv t\bmod2$ with $W_{b_0}$ a unit. Here $e_1$ denotes the first coordinate vector.
The parity vector
and its shift by $2e_1$ cannot both represent zero, since $[2]R_1\ne O$. Put $u'=(t+b_0)/2$ and
$v'=(t-b_0)/2$. The cyclic relation
\[
       \sum_{\mathrm{cyc}} W_{u'+v'}W_{u'-v'} W_{w'}^2=0
       \qquad(w'=e_1)
\]
of \cite[Eq.~(3.4)]{Z} and \cite{Stange} expresses $W_tW_{b_0}$
using entries at $u',v'$ and their shifts by $\pm e_1$. Here we
first rewrite $W_{w'-u'}=-W_{u'-w'}$ by oddness of \eqref{eq:net}.
Since $\norm{b_0}_\infty\le3$, every child index is within $5/2$
of half its parent in the maximum norm. At depth $j$ the distance
from $t/2^j$ is therefore less than five. In fixed rank there
are only a bounded number of distinct indices per level.
Store each entry once and use the confluent determinant for
$\norm{t}_\infty\le5$.
For labels of polynomial bit length the cost at the working precision is at most $\D$.

\section{Composition of the two complete sums}\label{sec:composition}

Use $Z_1,\ldots,Z_8$ for the two small marks $h_1,h_2$ in each of the
four factors of $E^4$. For $a\in\Z^8$ let $Z(a)=\sum_i a_iZ_i$ and
let $\eps(a)$ be the product of the four small-point frames of
Section~\ref{sec:lifts}. Fix integer representatives of $u,v$ in the
proof. Define the initial sample over $R'$ by
\begin{equation}\label{eq:H0}
 H_0(a,j,k)=\eps(a)\big((A_{ju+kv}\Sigma)(Z(a))\big).
\end{equation}
Lemma~\ref{lem:joint-product} computes this product in $R$ from
$P,Q,h_1,h_2$ with one choice of $(\widetilde P,A)$ for all labels.
The intermediate sums therefore also belong to $R$.

To check coherence, apply \eqref{eq:joint-frame} on each factor,
use the pullback by $[\ell]$ and substitute $b_i=ju_i+kv_i$.
This gives a coherent frame on the list with arguments
\[
                        [\ell]Z(a)+juP+kvP .
\]
Changing $b_i$ by a multiple of $\ell$ does not change $A^{b_i}\sigma$.
The eight labels $a_i$ are kept as integers. Even when
two labels name the same torsion point, their frames can differ.

\begin{theorem}[Composition]\label{thm:composition}
Write $t=v\widetilde P$ and let $\pi,L_1,\theta_1$ be as in
\eqref{eq:pi}. Define
\begin{equation}\label{eq:H1}
 H_1(a,k)=\sum_{j=0}^{\ell-1} H_0(2a,2j,2k).
\end{equation}
These values are coherent samples of $\theta_1$ on the free list with
arguments $2\pi Z(a)+2k\pi t$. With these very samples the second sum is
\begin{equation}\label{eq:double}
 \sum_{k=0}^{\ell-1}H_1(2a,2k)=\eps(4a)\big(S_V(4Z(a))\big).
\end{equation}
Both identities hold on the lift, including at zeros of the sections.
\end{theorem}

\begin{proof}
For fixed $a,k$, apply Theorem~\ref{thm:sum} to the product principal
section on $E^4$ with offset $[\ell]Z(a)+kvP$ and direction $uP$.
The factor two in \eqref{eq:sum} doubles both the offset and the
summation term. Since $2$ permutes the indices modulo $\ell$, we get
\begin{align}
 H_1(a,k)
 &=\eps(2a)\big((A_v^{2k}S_U)(2Z(a))\big)\notag\\
 &=\big[\eps(2a)\circ(A_v^{2k})_{2Z(a)}\big]\,
               \theta_1(2\pi Z(a)+2k\pi t).\label{eq:bracket}
\end{align}
In the last line the bracket is a functional on the fiber of $L_1$ via
the rigidified identification $\pi^*L_1=N$.

To compute the bracket put $c=(A_v)_0\in N_t^\vee$. The product
operator satisfies \eqref{eq:invassumption}. Substituting $2a,2k$ into
\eqref{eq:joint-frame} yields
\begin{equation}\label{eq:coherent}
 \boxed{\displaystyle
 \eps(2a)\circ(A_v^{2k})_{2Z(a)}
  =\eps(2a)\otimes c^{\,4k^2}\otimes
              \bigotimes_{i=1}^{8}\tau_t(Z_i)^{4ka_i}.}
\end{equation}
Thus the frame on the last singleton is $c^4$ and the new mixed frames
are $\tau_t(Z_i)^4$. The other frames are exactly those induced by
doubling the old list. Every exponent is homogeneous quadratic in
$(a,k)$ and every base is fixed. Functoriality of \eqref{eq:cube}
identifies these lines with the corresponding lines on
$(2\pi Z_i,2\pi t)$. This proves the first assertion without dividing by
a section value. The normalization by $\rho$ in
Section~\ref{sec:coords} is undone in Section~\ref{sec:interpolation},
so distinct choices of interpolation data do not change this functional's
value on $\theta_1$.

The points $rZ_i$ form an ordered basis of $E^4[m_0]$ since
$h_1,h_2$ are a basis of $E[rm_0]$. The first call uses the basis
$[\ell]rZ_i$ and the second uses $2\pi(rZ_i)$. Both maps on
$m_0$-torsion are isomorphisms since $m_0$ is prime to $2\ell$
and $\deg\pi$ is an $\ell$-power. The substitutions into the two
displayed lists have polynomial total bit length.
The second call takes offset $2\pi Z(a)$ and direction $2\pi t$. Its
value is
\begin{align*}
 \sum_{k\bmod\ell} H_1(2a,2k)
 &=\eps(4a)\left(
       \sum_{k,j\bmod\ell}(A_{2ju+4kv}\Sigma)(4Z(a))\right)\\
 &=\eps(4a)\big(S_V(4Z(a))\big),
\end{align*}
since $(j,k)\mapsto 2ju+4kv$ is a bijection onto $V$.
\end{proof}

\emph{The role of the fiber map.}
We have $[\ell]t=vP\in K_U$ and $t\notin K_U$ since $v\notin U$.
Thus $\pi t$ has order $\ell$. As $K(L_1)=0$, no theta-group operator
on $L_1$ lies over $\pi t$. The map upstairs in \eqref{eq:bracket}
supplies a functional on a single descended fiber. This is all the
second summation needs.
\subsection{Precision at the two stages}\label{sec:precision}

The identity of lifts determines the precision required of each
call. With $e=v_p(D_w)$ the reductions are
\[
 \underbrace{p^{\,1+2e}}_{H_0}
 \quad\longrightarrow\quad
 \underbrace{p^{\,1+e}}_{H_1}
 \quad\longrightarrow\quad
 \underbrace{p}_{\text{plane sum}} .
\]
For $b,b'\in R$, the congruence $D_w b\equiv D_w b'\bmod p^{u+e}$
implies $b\equiv b'\bmod p^u$ by the valuation in $R$.
All other divisions after specialization use units. Thus arbitrary
representatives of the first answers modulo $p^{1+e}$ give the same
second answer modulo $p$. Each request passes a label to the first
summation and receives one scalar. The second summation may discard
an answer as soon as it has used it. A repeated request returns the
same residue by \eqref{eq:bracket}, even with fresh projection choices.

\section{A second proof by complex uniformization}\label{sec:complex}

Over $\C$ the two sums have a direct interpretation. Each
restricts the Fourier indices to one congruence class. The first
restriction gives the intermediate theta function, and the second
splits it into four factors.

\subsection{Translation in an odd theta series}

Choose periods $E=\C/(\Z+\tau\Z)$ with $\widetilde P=1/\ell^2$.
Indeed a primitive vector modulo $\ell^2$ extends to a determinant-one
basis, and elementary matrices lift such a basis integrally.
Then $P=1/\ell$ and we may take $D=\tau/\ell$. Changing the complement
from $D$ to $aD+bP$, with $a\ne0\bmod\ell$, preserves $K_W$ because
$H_P^4$ absorbs the added multiples of $P$. For $Z\in\C^4$
put $y=\ell Z$. Up to a fixed nonzero scale, $\Sigma$ is the product
of four odd theta functions
\begin{equation}\label{eq:odd}
 \Theta(y)=\sum_{\nu\in(2\Z+1)^4}
 \chi(\nu)\exp\!\left(\pi i\tau\|\nu\|^2/4+\pi i\nu^\top y\right),
 \qquad
 \chi(\nu)=(-1)^{\sum_i(\nu_i-1)/2}.
\end{equation}
On one factor the operator with the two normalizations
\eqref{eq:symmetric} is
\[
                         (As)(z)=-s(z+1/\ell^2).
\]
The period multipliers of $\mathcal M$ are unchanged by this shift.
Its $\ell$th power is minus translation by $1/\ell$, which fixes
$\sigma$ by the antiperiod of the odd theta function under a unit
shift. It therefore equals $T_P$. Conjugation by inversion gives the
inverse operator, so uniqueness proves the formula.

Let $\bOne$ be the all-ones vector and write
$\eee(t)=\exp(2\pi i t)$. Translation by $w$ contributes on index
$\nu$ the character
\begin{equation}\label{eq:char}
 (-1)^{\bOne^\top w}\exp(\pi i\nu^\top w/\ell)=
 \eee\!\left(\frac1\ell
            \left(\frac{\nu+\ell\bOne}{2}\right)^\top w\right).
\end{equation}
The integer vector inside makes the expression well defined on
$w\bmod\ell$. Summing over $U$ retains $\nu\cdot u\equiv0\bmod\ell$
and contributes a factor $\ell$.

Choose complex representatives of the $Z_i$ once and use their
integral combinations for $Z=Z(a)$. Denote the factor of $\eps(a)$
in the analytic trivialization, including the fixed section scale,
by $\rho_0(a)$. We obtain directly from \eqref{eq:H1}
\begin{equation}\label{eq:inner-analytic}
 H_1(a,k)=\rho_0(2a)\ell
 \sum_{\substack{\nu\in(2\Z+1)^4\\ \nu\cdot u\equiv0\bmod\ell}}
 \chi(\nu)\exp\!\left(
  \pi i\tau\|\nu\|^2/4+\pi i\nu^\top(2y+2kv/\ell)\right).
\end{equation}
The sign in \eqref{eq:char} is essential for the full character.
For the remaining shift $2kv$ the sign equals one.

\subsection{The quotient period lattice}

For $W=U$ or $V$ set
\[
 \Lambda_W=\{n\in\Z^4:n\bmod\ell\in W^\perp\}=B_W\Z^4 ,
\]
where $B_W$ has basis columns. In the coordinates $y=\ell Z$ the
period lattice of $E^4/K_W$ is precisely
$\Lambda_W^\vee+\tau\Lambda_W$. In fact the real periods are generated
by $\Z^4$ and $W/\ell$, which give $\Lambda_W^\vee$ by duality.
The coefficients of $\tau$ are generated by $\ell\Z^4$ and the lifts
of $W^\perp$. In the coordinates $B_W^\top y$ the period matrix is
$\Omega_W=\tau B_W^\top B_W$.

For clarity write the theta function with characteristic in the form
\[
 \vartheta\!\begin{bmatrix}\alpha\\ \beta\end{bmatrix}(\xi,\Omega)
  =\sum_{b\in\Z^4+\alpha}
     \exp\!\left(\pi i b^\top\Omega b+2\pi i b^\top(\xi+\beta)\right).
\]
In \eqref{eq:inner-analytic} the vectors $\nu/2$ range over
$\Lambda_U-\ell\bOne/2$, since $\ell$ is odd and $2$ is invertible
modulo $\ell$. In four dimensions
$\chi(\nu)=\eee((\nu/2)^\top\bOne/2)$. Substituting $\nu/2=B_U b$
in the series therefore gives a principal theta function of period
$\Omega_U$ with
\begin{equation}\label{eq:characteristic}
 \xi=B_U^\top(2y+2kv/\ell),\qquad
 \alpha=-\ell B_U^{-1}\bOne/2,\qquad
 \beta=B_U^\top\bOne/2 .
\end{equation}
Both characteristic vectors are half-integral because
$\ell\Z^4\subseteq\Lambda_U$. This is precisely the image of
$2Z(a)+2kt$ on the quotient. At $k=0$ the same Fourier restriction holds for
arbitrary complex $Z$, so the pulled-back divisors of this section and
$\theta_1$ agree. Faithfully flat descent through $\pi$ identifies
the divisors downstairs and hence the two principal sections up to a
single fixed scale.

To check the frames directly, the
period multiplier for an integral shift $m+\Omega n$ is
\[
 \exp\!\left(2\pi i\alpha^\top m
    -\pi i n^\top\Omega n-2\pi i n^\top(\xi+\beta)\right).
\]
For $B=B_U$ the pullback $\xi=\ell B^\top Z$ sends a period
$m+\tau n$ of $E^4$ to the pair of integral period labels
$(\ell B^\top m,\ell B^{-1}n)$ of the quotient. Inserting these
labels and \eqref{eq:characteristic} gives
\[
 (-1)^{\ell\bOne^\top(m+n)}
 \exp\!\left(-\pi i\tau\ell^2\norm n^2-2\pi i\ell^2n^\top Z\right),
\]
exactly the multiplier of $N$. For linear combinations of lifted
marks the quadratic terms expand into singleton and mixed terms as
in \eqref{eq:cube}.
The signs from $\alpha,\beta$ obey the same rule since $j^2\equiv j
\bmod 2$. Thus the analytic frame is coherent. The prefactor in
\eqref{eq:inner-analytic} consists of one fixed section scale and
the original change of frame on the small marks, independently of $k$.

\subsection{The second restriction}

Replace $(a,k)$ by $(2a,2k)$ and sum over $k$. Orthogonality imposes
$\nu\cdot v\equiv0\bmod\ell$ and contributes another factor $\ell$.
Now $\nu\bmod\ell\in V^\perp=V$. We can take $B_V=M^\top$ by
Lemma~\ref{lem:matrix}. Thus $\Omega_V=\ell\tau I_4$ and the argument
is $4\ell MZ$. The two characteristic vectors are
$-M\bOne/2$ and $M\bOne/2$. Every row sum of $M$ is odd because
the squared row norm is the odd integer $\ell$.

The final series is therefore a product of four odd theta functions
times a fixed nonzero scalar and the frame factor. This is the same
series obtained by summing \eqref{eq:char} over $V$ at $4Z$, proving
\eqref{eq:double}. It vanishes precisely when
\[
 4\ell(MZ)_i\in\Z+\ell\tau\Z\quad\text{for some }i,
 \qquad\text{equivalently}\qquad (4MZ)_i\in H_P
 \quad\text{for some }i.
\]
This recovers \eqref{eq:divisor} at the required argument. Over the
residue field the corresponding assertion follows from the unit
comparison in Proposition~\ref{prop:descent}.

\section{Recovery of the logarithm}\label{sec:recovery}

Keep the pencil \eqref{eq:pencil} fixed for all primes. The auxiliary
fields and lifts can vary with the prime because only the invariant
of the row lattice will be compared. Fix a prime $r$ as in
Section~\ref{sec:lifts} and a point $T_r$ of
order $r$. Since $4$ is invertible modulo $r$, the arguments $4Z(a)$
include $zT_r$ for every $z\in\F_r^4$. On the special fiber,
\eqref{eq:divisor} and \eqref{eq:double} show that the zero set on these
arguments is
\[
             \bigcup_{i=1}^{4}\{z\in\F_r^4:m_i\cdot z=0\},
\]
where $m_i$ are the rows of $M$. Indeed
$\langle T_r\rangle\cap H_P=\{O\}$. The normals are independent
modulo $r$ by \eqref{eq:matrix}. Enumerate the hyperplanes contained
in the zero set. Any other hyperplane would meet this union in at most
$4r^2<r^3$ points.

A projective normal $w$ determines the polynomial
$(m_i\cdot Z)^2=\ell(w\cdot Z)^2/(w\cdot w)$ modulo $r$ since
$m_i\cdot m_i=\ell$. Thus neither signs nor a matching of the four rows
across different primes are needed. We recover the integer polynomial
\begin{equation}\label{eq:invariant}
        F(Y,Z)=\prod_{i=1}^{4}\big(Y-(m_i\cdot Z)^2\big)
\end{equation}
by the Chinese remainder theorem. Here $Y$ is a formal variable.
The coefficient $1$-norm of each squared linear form is at most
$4\ell$ by Cauchy--Schwarz, so $\|F\|_1\le(1+4\ell)^4$. A product of
primes exceeding twice this quantity suffices. We may take $r=O(n)$
by elementary estimates for the product of primes, omitting $2,3,p,\ell$.

Now reduce \eqref{eq:invariant} modulo $\ell$ and substitute $Z=u(X)$.
Put $s=Md_2\bmod\ell$. We have $s\ne0$ since $d_2\notin V_x$, and
$Mu(X)=(X-x)s$ by \eqref{eq:matrix}. If $h$ coordinates of $s$
are nonzero, the coefficient of the lowest power of $Y$ present is
\[
       [Y^{4-h}]F(Y,u(X))=(-1)^h(X-x)^{2h}\prod_{s_i\ne0}s_i^2 .
\]
Thus the nonleading coefficients vanish simultaneously exactly at
$x$. Taking their monic gcd with $X^\ell-X$ removes all multiplicity
and gives $X-x$. Modular powering suffices for the large exponent.

\section{Reduction to prime order}\label{sec:general}

\begin{proof}[Proof of Corollary~\ref{cor:general} from Theorem~\ref{thm:prime}]
Put $N_E=\#E(\F_q)$ and $m=\ord(P)$. If the factorization of
$m$ is given, use it directly. Given the factorization of $N_E$,
start with $N_E$ and remove a prime factor whenever the smaller
multiple still kills $P$. This gives $m$ and its factorization.
If neither factorization is supplied, compute $N_E$ by Schoof's
algorithm \cite{Schoof,Z} and factor it by Lenstra and Pomerance
\cite{LP}. Then obtain $m$ as above.
If $[m]Q\ne O$, report nonmembership. For $m=1$ the remaining case
is immediate.

For each exact prime power $\ell^a\mid m$ use the Pohlig--Hellman
reduction \cite{PH}. Set $P'=[m/\ell^a]P$, $Q'=[m/\ell^a]Q$ and
$P_0=[\ell^{a-1}]P'$. If $x_j$ denotes the integer represented by the
lower digits already found, the next digit satisfies
\[
 [c_j]P_0=R_j,\qquad
 R_j=[\ell^{a-1-j}](Q'-[x_j]P'),\qquad
 x_{j+1}=x_j+\ell^jc_j,\qquad x_0=0 .
\]
First test $[\ell]R_j=O$ and handle $R_j=O$ directly. When
$\ell=p$, geometric $p$-torsion has rank at most one. For
$\ell\ne p$ the Weil pairing test $e_\ell(P_0,R_j)=1$ certifies
membership in $\langle P_0\rangle$ by alternation and nondegeneracy
\cite{T}. To evaluate it deterministically, take $T_0$ of prime
order in $\{5,7,11\}$ distinct from $p,\ell$ using the nonzero
torsion algebra of Section~\ref{sec:torsion}.
Use the disjoint divisors $[P_0]-[O]$ and $[R_j+T_0]-[T_0]$.
Writing $\dd(f_B)=\ell[B]-\ell[O]$, the pairing test compares
\[
       \frac{f_{P_0}(R_j+T_0)\,f_{R_j}(-T_0)}
            {f_{P_0}(T_0)\,f_{R_j}(P_0-T_0)}
                       \quad\text{with }1 .
\]
All evaluation points are outside $E[\ell]$, which contains the
supports of the intermediate divisors in Miller's calculation.
Thus every evaluation uses unit denominators. The auxiliary algebra
has bounded rank, so the $O(\log\ell)$ steps of a binary Miller
chain take polynomial bit time in $\log q$. The pairing value is independent of the auxiliary point.
A failed test excludes a logarithm. Otherwise each prime-order call
meets the membership promise. Recombine the answers by the Chinese
remainder theorem and verify the point equation.

Write $b(t)=1+\lfloor\log_2 t\rfloor$ for the binary length of $t>0$.
If $b(\ell)^2\le b(q)$, enumerate multiples successively in
$2^{O(\sqrt{\log q})}$ bit operations, retaining just the current
multiple and index. Otherwise $\log q=O((\log\ell)^2)$, so a single
polynomial field-size bound suffices in Theorem~\ref{thm:prime}.
There are at most $\log_2 m$ digit calls and
$\ell\le m\le N_E=q+O(\sqrt q)$ by Hasse. Process the prime powers
and their digits successively. Group operations, membership tests
and incremental CRT use polynomial space in $\log q$ outside the
current call. Given either factorization we obtain worst-case
bit time $L_q[1/2,2]$ and $2^{O(\sqrt{\log q})}$ working bits.

\emph{Space for integer factorization.}
For an integer $N$, the storage bound of Lenstra and Pomerance
\cite[remark following Theorem~10.3, p.~509]{LP} for their splitting
algorithm is
\[
                  S(N)=L_N[1/2,1/2].
\]
This bound applies to one attempt. To see the role of sparsity,
the factor base has at most $L_N[1/2,1/2]$ elements and the
generating set has size $(\log N)^{O(1)}$. There is one more
relation than the sum of these sizes. Each relation has only
$(\log N)^{O(1)}$ nonzero entries, with indices and coefficients
of polynomial bit length in $\log N$. The sparse linear solver
used in the splitting algorithm avoids storing a dense matrix
\cite[Algorithm~10.1 and proof of Theorem~10.3]{LP}.

Reuse the same storage on an unsuccessful split. For complete
factorization follow \cite[Algorithm~10.4]{LP}, releasing the
splitting data before descending into either factor. A depth-first
traversal stores only a polynomial number of additional bits for
pending factors and multiplicities. Integer roots for perfect-power
detection take polynomial time in $\log N$. Even the Jacobi sum
primality test used in \cite[proof of Theorem~10.5]{LP} takes
only $(\log N)^{O(\log\log\log N)}=L_N[1/2,0]$ bit operations,
so its workspace also fits.
The maximum of the splitting bounds for integers at most $N$
is at most $L_N[1/2,1/2]$. Indeed for any fixed $\epsilon>0$
one may bound the constant by $1/2+\epsilon$ above a fixed
threshold and absorb the finitely many smaller cases.

\emph{Time and space on the same computation.}
Let $T_N$ be the random bit cost of complete factorization and
$S_*(N)=L_N[1/2,1/2]$ the preceding uniform bound on its working
bits. We have $\mathbb E T_N\le L_N[1/2,1]$ by
\cite[Theorem~10.5 and Section~12]{LP}. Even on sequential tapes,
one can store the occupied cells as a list of index--value pairs,
reusing freed positions. Indices into these arrays take
$O(\log N)$ bits. A scan suffices to read or update a cell, so
the storage and the overhead per bit operation are both at most
$S_*(N)(\log N)^{O(1)}$. Since this bound holds on every run,
the expected time on tapes is at most
\[
 S_*(N)(\log N)^{O(1)}\,\mathbb E T_N\le L_N[1/2,3/2].
\]
This leaves the leading time constant of the digit calls unchanged.

Apply these bounds with $N=N_E$. Release the factoring workspace
before the digit calls. By Hasse's bound the replacement of $N_E$
by $q$ leaves both leading constants unchanged. This proves the
general case.
\end{proof}

\clearpage

\section{Deterministic evaluation of the two sums}\label{sec:deterministic}

We now complete the prime-order algorithm. The key is to evaluate
the product in \eqref{eq:H0} directly. Evaluating a single factor can require
choosing an $\ell$th root. In the product the three
unknown units occur with exponents divisible by $\ell$, so knowing
their $\ell$th powers suffices. This works even when the working
field contains $\mu_\ell$.

\subsection{Choosing the plane}\label{sec:conic}

Assume $\ell>3$, $\ell\ne p$ and $Q=[x]P$. Handle $Q=O,P,-P$ by
comparison. To construct \eqref{eq:pencil} we need a solution of
$a_0^2+b_0^2=-1$ in $\F_\ell$. If $\ell\equiv1\bmod4$, set $b_0=0$
and use Schoof's deterministic polynomial-time algorithm for a
square root of the fixed integer $-1$ modulo $\ell$ \cite{Schoof85}.

If $\ell\equiv3\bmod4$, write $\F_{\ell^2}=\F_\ell[i]$ with $i^2=-1$.
Start with $z=i$ in the norm-one group and put
\[
 c=\operatorname{N}(1+z)=2+z+z^{-1},\qquad (1+z)^2=cz .
\]
The order of $z$ is a power of two at least four, so $c\ne0$.
If $c$ is a square in $\F_\ell$, replace $z$ by $(1+z)/\sqrt c$.
The new element has norm one and square $z$, so its order doubles.
Otherwise $-c$ is a square and we take
\[
                  a_0+b_0i=(1+z)/\sqrt{-c}.
\]
This element has norm $-1$. The group of norm one has order $\ell+1$,
so there are $O(\log\ell)$ steps. Euler's criterion and the exponent
$(\ell+1)/4$ suffice for the tests and square roots. Fix the resulting
plane family for all probes.

\subsection{Computing the four factors together}\label{sec:joint-product}

Fix a probe $r$ and use the notation of Sections~\ref{sec:lifts}
and~\ref{sec:composition}.
For integers $j,k$, take fixed integral lifts of the four basis
vectors in Section~\ref{sec:plane} and set
\[
             a=je_1+ke_2,\qquad b=jd_2-kd_1 .
\]
Then $ju(x)+kv(x)\equiv a+xb\bmod\ell$. More importantly,
\begin{equation}\label{eq:three-products}
               a\cdot a\equiv b\cdot b\equiv a\cdot b
                   \equiv0\pmod\ell .
\end{equation}
Indeed, modulo $\ell$ the only nonzero pairings are $e_i\cdot d_i=1$
up to symmetry, and the two terms in $a\cdot b$ are $-jk$ and $jk$.
The algorithm knows $a,b$ even though it does not know $x$.

\begin{lemma}\label{lem:joint-product}
For every label $(C,j,k)$ of \eqref{eq:H0}, with $C\in\Z^8$, the
scalar $H_0(C,j,k)$ can be computed over $R$ without extracting
any $\ell$th root. The values for all labels agree with one common
choice of $(\widetilde P,A)$ in \eqref{eq:symmetric}.
\end{lemma}

\begin{proof}
Over a sufficiently large unramified extension $R'$ choose any such
pair once for all factors. Write $f(t)=(A^t\sigma)(0)$.
For $B=[t]P\ne O$ put $\gamma_B=f(t)$ and $\Gamma_B=\gamma_B^\ell$.
Since $A^\ell=T_P$ fixes $\sigma$, $f$ is periodic modulo $\ell$.
Applying \eqref{eq:transport} to $A^t$ and pulling back the net frame
by $[\ell]$ gives $f(jt)=\gamma_B^{j^2}W_j(B)$. Comparing $j$ and
$\ell+j$ therefore gives
\[
             \Gamma_B^{\ell+2j}=\frac{W_j(B)}{W_{\ell+j}(B)}
                       \qquad(j=1,2).
\]
All four net values are units since $B$ has order $\ell>3$. Since $\ell+2$ and $\ell+4$ are
coprime, B\'ezout gives $\Gamma_B$ in $R$ from $B$ alone. We do
this for $P,Q,P+Q$.

For one factor let $c=(c_1,c_2)$ be its part of $C$. Use
$D_\nu=[\ell]h_\nu$, $Z(c)=c_1h_1+c_2h_2$ and the frame $\lambda_c$
of Section~\ref{sec:lifts}. Put $\delta=\gamma_{P+Q}/(\gamma_P\gamma_Q)$.
For all integers $s,t$ we have
\begin{equation}\label{eq:joint-net}
\begin{aligned}
 &\lambda_c\big((A^{s+tx}\sigma)(Z(c))\big)\\
 &\quad=W_{(s,t,c_1,c_2)}(P,Q,D_1,D_2)\,
     \gamma_P^{s^2}\gamma_Q^{t^2}\delta^{st}
     \prod_{\nu=1}^2\beta_{P,\nu}^{s c_\nu}\beta_{Q,\nu}^{t c_\nu}.
\end{aligned}
\end{equation}
To see this, use \eqref{eq:joint-frame} with the integral substitution
$s+tx$ for the translation index. Under pullback by $[\ell]$ we
obtain a coherent frame on the free list $(P,Q,D_1,D_2)$. Compare
it with the net frame by \eqref{eq:cube}. The frames agree on the
small torsion sublist. The first two singleton ratios are $\gamma_P$
and $\gamma_Q$. Since the normalized net is one at their pair sum,
the ratio there is $\gamma_{P+Q}$, giving the mixed factor $\delta$.
The four remaining mixed lines supply the $\beta_{B,\nu}$.
The comparison is on fibers, so it remains valid at zeros and when
$[s]P+[t]Q=O$.

For $B=P,Q$ abbreviate $W_{i,j}=W_{(i,j)}(B,D_\nu)$.
Restricting \eqref{eq:joint-net} to these two columns gives
\begin{equation}\label{eq:beta-deterministic}
 \beta_{B,\nu}^{\ell}=\frac{1}{\Gamma_B^\ell W_{\ell,1}},
 \qquad
 \beta_{B,\nu}^{m}
   =\frac{W_{1,1} W_{0,1+m}}{W_{1,1+m} W_{0,1}} .
\end{equation}
At $(\ell,1)$ periodicity gives one. For the other equality the
labels $1$ and $1+m$ represent the same small point. Comparing the
frame change at indices $0$ and $1$ of $B$ cancels both that change
and the unknown $\gamma_B$. The reductions of $D_\nu$ and $B+D_\nu$
are nonzero by coprimality. All divisions are thus by units, and
$\gcd(m,\ell)=1$ gives the actual $\beta_{B,\nu}$ in $R$ by B\'ezout.

Apply \eqref{eq:joint-net} at $(s,t)=(a_i,b_i)$ in coordinate $i$.
Multiply all four nets and all their $\beta$ factors. By
\eqref{eq:three-products} the remaining multiplier is exactly
\begin{equation}\label{eq:joint-multiplier}
 \boxed{\displaystyle
 \Gamma_P^{(a\cdot a)/\ell}\,
 \Gamma_Q^{(b\cdot b)/\ell}
 \left(\frac{\Gamma_{P+Q}}{\Gamma_P\Gamma_Q}\right)^{(a\cdot b)/\ell}.}
\end{equation}
The exponents use the integer dot products before reduction.
Each coordinate contributes even when $[a_i]P+[b_i]Q=O$, since
the small shift can still give a nonzero value there. Periodicity
now identifies the product with \eqref{eq:H0} for the fixed geometric
choice, simultaneously for every label.
\end{proof}

The columns are pairwise distinct up to sign since $Q\ne O,\pm P$,
the $D_\nu$ form a basis, and $(m,\ell)=1$. The same holds on reduction, and all four points have odd order.
For the labels of polynomial bit length in Section~\ref{sec:composition}, the
recursion of Section~\ref{sec:lifts} thus costs at most $\D$ bit
operations and working bits per sample at precision $p^{1+2v_p(D_w)}$.

\subsection{Descent of the intermediate frame}

The scalar computation already suffices for Theorem~\ref{thm:sum}.
The same cancellation explains why the intermediate functional
itself is defined over $R$. For $\varphi\in\operatorname{Gal}(R'/R)$
write $\varphi(\widetilde P)=\widetilde P+B$. Then $[\ell]B=O$, so
$B=sD+b'P$ in the basis $D,P$ of $E[\ell]$.
Since $AT_B=\zeta^s T_BA$, the
operator $\zeta^{-s/2}AT_B$ has $\ell$th power $T_P$ and conjugation
by inversion sends it to its inverse. Uniqueness in
\eqref{eq:symmetric} therefore identifies it with $\varphi(A)$.
Commuting the powers gives, for $w\bmod\ell\in V$,
\[
       \varphi(A_w)=\zeta^{-s(w\cdot w)/2} A_w T_{wB}=A_w T_{wB}.
\]
The phase factor is one by isotropy, with the half taken modulo $\ell$.
Since $\varphi(D)\in\F_\ell^\times D+H_P$ and
$wB\in H_P^4+D U^\perp$, the subgroup $K_U$ of \eqref{eq:SW}
and its splitting are stable. Indeed the lift of $wB$ is its
canonical translation, which fixes $\Sigma$. This proves descent
of $\pi,L_1,\theta_1$ and, taking $w=v$, of $\pi t$ for
$t=v\widetilde P$. With $z=2Z(C)$ and $h=2kvB$, the conjugate of
the bracket in \eqref{eq:bracket} is
\[
         \eps(2C)\circ (A_v^{2k})_z\circ(T_h)_{z+2kt}.
\]
The last map identifies the two fibers by the prescribed splitting
over $K_U$. Thus the functionals on the descended fiber agree even
at a zero of $\theta_1$.

\subsection{Constructing the auxiliary torsion}\label{sec:torsion}

It remains to obtain the auxiliary torsion and a power basis without
randomized finite-field algorithms. The output of a probe is the
union of hyperplanes in Section~\ref{sec:recovery}. For any basis take $T_r=[m_0]h_1$.
It has order $r$, so the zero set is independent of the basis
even though individual samples can depend on it. We can thus
compute with several possible bases at once.

\emph{The algebra of bases.}
Write $G(X,Y)=0$ for \eqref{eq:curve}. The algebra
\[
             \F_q[X,Y]/(\psi_m(X),G(X,Y))
\]
of nonzero $m$-torsion points is finite \'etale of rank $m^2-1$.
Indeed $m$ is odd and prime to $p$, so the division polynomial
$\psi_m$ has one simple root for each pair $\{B,-B\}$ of nonzero
geometric $m$-torsion points. The two ordinates in each pair are
distinct. Take the tensor square over $\F_q$ and call the two
universal points $h_1,h_2$. Retain exactly the components on which
\[
        [i]h_1+[j]h_2\ne O
        \qquad\big((i,j)\in(\Z/m\Z)^2\setminus\{(0,0)\}\big).
\]
This is the basis condition. The resulting algebra is nonzero
because $E[m]$ is geometrically free of rank two over $\Z/m\Z$.

Here is how to perform the tests without factoring the algebra.
In a product of fields, multiplication by an element splits the
algebra into its kernel and image, the factors on which the element
is zero and a unit, respectively. Linear algebra finds both ideals
and their identities by decomposing $1$. Split as needed to choose
addition charts and test the relations, keeping all possible bases
until the tests finish. The total rank over $\F_q$ is at most
$(m^2-1)^2$, polynomial in $n$ since $r=O(n)$. The division
polynomials, group operations and tests thus take polynomial bit time.

Each surviving field factor is a copy of $\F_q(E[m])$ over $\F_q$,
since the two points of a basis generate all the torsion. Any nonempty
part now suffices. If any subsequent residue test gives different
answers on different factors, restrict to one nonempty part and
restart the entire probe over that part. This includes chart choices
during lifting and pivots in either summation. Discard any suspended
call. Each restart strictly lowers the rank.

\emph{An absolute power basis.}
Let $\mathcal B_0$ be the remaining residue algebra and let
$d_0=\dim_{\F_p}\mathcal B_0$. This dimension is polynomial in $n$.
For $p>d_0^3$ choose an $\F_p$-basis $b_0,\ldots,b_{d_0-1}$ and try
\[
           \xi_t=\sum_{j=0}^{d_0-1}b_j t^j,\qquad 0\le t\le d_0^3 .
\]
There are $d_0$ algebra maps $\mathcal B_0\to\overline{\F}_p$.
Each pair agrees on $\xi_t$ for at most $d_0-1$ values of $t$,
since it disagrees on some basis vector. As
$\binom{d_0}{2}(d_0-1)<d_0^3$, some $\xi_t$ separates all the maps.
Then $1,\xi_t,\ldots,\xi_t^{d_0-1}$ form a basis by the Vandermonde
determinant, a condition we test by linear algebra.

For $p\le d_0^3$ let $F$ be the $p$-power Frobenius. The kernel
of $F-1$ is a product of copies of $\F_p$, one per field factor.
If it contains a nonscalar, split on its $p$ possible values and
retain one nonempty part. Repeat until a field of degree $d'$ remains.
Factor this polynomially bounded degree by trial division. For every
exact prime power $s^a\Vert d'$ choose by linear algebra
\[
       b_s\in\ker(F^{s^a}-1)\setminus\ker(F^{s^{a-1}}-1).
\]
The two subfields have degrees $s^a$ and $s^{a-1}$, so $b_s$ has
degree $s^a$. The sum of the $b_s$ generates the field. Indeed, if $F^k$
fixes the sum, $F^{kd'/s^a}$ fixes all other summands and therefore
also $b_s$. Thus $s^a\mid k$ for every $s$, as required. In degree
one use the basis consisting of one.

\emph{Lifting and specialization.}
Lift the squarefree defining polynomial of the generator to a monic
polynomial over $\Z_p$. The quotient is a product of unramified
rings. Hensel lifting the root of the input field's defining
polynomial gives a map from $W(\F_q)$ into this product lifting
the given residue map. Lift the torsion as in Section~\ref{sec:lifts}
and keep these lifts throughout the probe.

To justify this implementation, apply Sections~\ref{sec:coords}--\ref{sec:interpolation}
separately over each field component. The generator projects to a
generator in every component. In Section~\ref{sec:trace} the same
integer polynomials in this generator represent the prescribed
residues simultaneously. Their degrees are less than $d_0$, which
suffices even when a component has smaller degree. In
Section~\ref{sec:interpolation} the embedding into $\C$ is made
separately for each lifted component, keeping these external
polynomials fixed. The resulting integral identity holds in every
component, hence in the product. Divisions by units are certified
on the residue algebra, and division by $D_w$ uses the common
precision schedule of Section~\ref{sec:precision}.

Use the common subfield $\F_q$ for the search in Section~\ref{sec:forms}.
Hasse's bound gives the required size. Until a split occurs, all
tests agree across the factors, so the bound for any one component
applies.

\subsection{Worst-case time and space}

\begin{proof}[Proof of Theorem~\ref{thm:prime}]
If $Q=O$, return zero. For $\ell=2,3$ use direct comparison.
For $\ell=p>3$ use Semaev's additive differential \cite{Semaev,Z}.
Fix a nonzero invariant differential $\omega$ and set $c(O)=0$.
For $R\in E[p]\setminus\{O\}$ choose $f_R$ with
$\dd(f_R)=p[R]-p[O]$. The differential $df_R/f_R$ is regular,
so $df_R/f_R=c(R)\omega$. The divisor relation for a chord makes
$c$ additive on $p$-torsion. If $c(R)=0$ for $R\ne O$, then $f_R$
would be a $p$th power and $[R]-[O]$ would be principal, a contradiction.
Thus $c$ is injective and $x=c(Q)/c(P)$ in $\F_p$.
For $R\ne O$ the pole of $f_R$ at $O$ has order $p$, so
$f_R=t^{-p}(a+bt+\cdots)$ with $a\ne0$ and
$df_R/f_R=(b/a+O(t))\,dt$. A Miller addition chain computes
$a,b$ in polynomial time \cite[Section~4.1]{Z}.

For $\ell>3$ different from $p$, perform the direct comparisons of
Section~\ref{sec:conic}, then apply Theorem~\ref{thm:composition}
with the samples of Lemma~\ref{lem:joint-product}. By
Theorem~\ref{thm:sum} each summation costs $T$ bit operations
from \eqref{eq:numerical} and makes at most $\D$ sample requests.
An initial sample costs at most $\D$. The outer sum and all its
inner calls therefore cost at most
\[
             T+\D\big(T+\D^2\big)
                       =2^{(2+o(1))X_n}
                       \quad\text{bit operations},
\]
since $\log_2\D=O(\sqrt n)=o(X_n)$. There are only polynomially
many probes and rank decreases, so the bound holds for the full
computation. Recover $x$ from \eqref{eq:invariant} and check $[x]P=Q$.
This gives worst-case bit time $L_\ell[1/2,2]$.
By Theorem~\ref{thm:sum} one suspended outer call and one active
inner call each use at most $\D$ working bits. The probe data also
fit in $\D$ bits by the rank bound of Section~\ref{sec:torsion} and
the precisions of Section~\ref{sec:precision}. The $r^4$ zero tests and the
coefficients of \eqref{eq:invariant} require only polynomial
additional space. The total is $2^{O(\sqrt{\log\ell})}$ bits.
\end{proof}

\clearpage
\appendix

\section{Common weights for simultaneous residues}\label{app:weights}

At each level $\nu$ of \eqref{eq:digits} the single radius $R_\nu$ controls all $d$
pairs of digits. The following identity of Zhang explains why the same weight table
works for every residue vector. We write $\eee(t)=\exp(2\pi i t)$ throughout these
appendices.

\begin{lemma}[Common weights, {\cite[Lemma~6.1]{Z}}]\label{lem:weights}
Let $\Arad\ge2$ be even, $B=\Arad^2+1$, $N_0=4B$ and
$H_d=\lfloor dN_0^2/12\rfloor$, where $d\ge1$. For $z\in(\Z/B\Z)^d$ put
\[
 a_j(z)=\#\bigl\{(v,w)\in\Z^{2d}\mid
 v+\Arad w\equiv z\pmod B,\quad \|v\|^2+\|w\|^2=j\bigr\}.
\]
There are rational $c_j$ satisfying
\begin{equation}\label{eq:common-weights}
 \sum_{j=0}^{H_d}c_j a_j(z)=1
 \qquad\text{for all }z\in(\Z/B\Z)^d.
\end{equation}
One can compute the $c_j$ and a positive common denominator in $(B+d)^{O(1)}$ bit operations.
\end{lemma}

\begin{proof}
Give $\Z^2$ twice its usual inner product. The lattice $L_B$ of pairs representing
zero has basis $(B,0),(-\Arad,1)$, with Gram matrix and scaled inverse
\[
 G=2B\begin{pmatrix} B&-\Arad\\-\Arad&1\end{pmatrix},
 \qquad N_0G^{-1}=2\begin{pmatrix}1&\Arad\\ \Arad&B\end{pmatrix}.
\]
Let $L=L_B^d$, $D=L^\vee/L$ and $Q_L(x)=\langle x,x\rangle/2$. The pairing $\beta$
on $D$ induced by the inner product modulo one is nondegenerate. The formula for
$G^{-1}$ gives $N_0D=0$ and $N_0Q_L=0$ modulo one. Since
$L\subseteq\Z^{2d}\subseteq L^\vee$, the fiber over $z$ is a coset of $L$ with
class $\delta_z\in D$ on which $Q_L$ is integral.

For $\operatorname{Im}\tau>0$ form the column with components
\[
 \theta_\delta(\tau)=\sum_{x\in L+\delta}\eee(\tau Q_L(x)),\qquad \delta\in D.
\]
Use the weight $d$ slash operator
$(F|_d M)(\tau)=(c\tau+e)^{-d}F(M\tau)$ for $M\in\mathrm{SL}_2(\Z)$ with bottom row
$(c,e)$. The translation $T$ and inversion $S_0$ act on the theta column by the
matrices
\[
 U_T e_\delta=\eee(Q_L(\delta))e_\delta,\qquad
 U_{S_0} e_\delta=\frac{(-i)^d}{\sqrt{|D|}}
     \sum_{\gamma\in D}\eee(-\beta(\gamma,\delta))e_\gamma .
\]
The second formula follows by Poisson summation on the translate, with covolume
$\sqrt{|D|}=(2B)^d$. Either Fourier sign gives the same column since
$\theta_{-\gamma}=\theta_\gamma$. In particular all transforms are bounded at
infinity. Only $\theta_0$ contributes to the constant term after inversion, so for
$q=\eee(\tau)$ we have
\begin{equation}\label{eq:inverted-constant}
 [q^0](\theta_{\delta_z}|_dS_0)=\frac{(-i)^d}{(2B)^d}.
\end{equation}

\emph{The multiplier on $\Gamma_1(N_0)$.}
For $a\in D$ define
\[
 X_a e_b=e_{a+b},\qquad Z_a e_b=\eee(\beta(a,b))e_b,\qquad
 V_{r,s}(a)=\eee(rsQ_L(a))X_{ra}Z_{sa}.
\]
Conjugation of $V_{r,s}(a)$ by $U_T$ replaces $(r,s)$ by $(r,r+s)$, and conjugation
by $U_{S_0}$ replaces it by $(s,-r)$. Indeed the latter sends $X_{ra},Z_{sa}$ to
$Z_{-ra},X_{sa}$, whose interchange contributes $\eee(-2rsQ_L(a))$. Thus a word for
$M$ acts on $(r,s)^\top$ by $JMJ$, where $J$ interchanges the coordinates. The
operators depend only on $r,s$ modulo $N_0$. When $M\equiv I\pmod{N_0}$ the word
matrix therefore commutes with every $X_a,Z_a$. Commutation with the $Z_a$ forces
it to be diagonal by nondegeneracy of $\beta$, and commutation with the $X_a$ makes
it scalar. Each $M\in\Gamma_1(N_0)$ is congruent to a power of $T$, which acts
trivially on the integral components. Those components consequently have a common
multiplier.

\emph{A bound on the order of vanishing.}
Suppose $F=\sum_z b_z\theta_{\delta_z}$ is nonzero. The bottom row modulo $N_0$
determines a coset in $\Gamma_1(N_0)\backslash\mathrm{SL}_2(\Z)$, so the index
$m_0$ is at most $N_0^2$. Form the product of $F|_d M$ over a set of
representatives containing the identity. The full modular group permutes the
factors up to scalars, and the product transforms by a character. The relations
$S_0^4=I$ and $S_0^2=(S_0T)^3$ imply that this character has order dividing twelve.
The twelfth power of the product is therefore a nonzero holomorphic form of weight
$12dm_0$ for the full group. The valence formula gives
\[
 12\ord_\infty F\le dm_0\le dN_0^2.
\]
The coefficients of $\theta_{\delta_z}$ are precisely $a_j(z)$. A relation among
their truncations through $H_d$ thus holds for the whole series. By
\eqref{eq:inverted-constant} its coefficients sum to zero. Consequently the rule
sending each truncated vector to one defines a rational linear functional on their
span. Extending it to $\Q^{H_d+1}$ gives \eqref{eq:common-weights}.

\emph{Computing the functional.}
In $\mathcal R=\Q[t]/(t^{H_d+1})$ compute the one-coordinate series $V_b$ for
$b\bmod B$ by enumerating $|v|,|w|\le\sqrt{H_d}$. Start with
$(1,1)\in\mathcal R\oplus\Q$. At each of $d$ steps apply all $B$ maps
\[
 (V,c)\longmapsto(VV_b,c)
\]
to the retained pairs and keep a maximal linearly independent sublist of their
images. Linearity shows inductively that the sublist spans all pairs for that
number of coordinates. Each step has at most $B(H_d+2)$ candidates. The retained
polynomials are actual products, with coefficients bounded by
$(1+2\sqrt{H_d})^{2d}$. At the last step solve for the second coordinate as a
functional of the first. Setting the free variables to zero allows the absolute
determinant of a nonsingular pivot minor to serve as common denominator. The minor
bounds give polynomial bit lengths throughout the rational elimination.
\end{proof}

\section{Quadratic constraints and finite Fourier inversion}\label{app:tables}

We use the same transformation twice, first for the digit tables of
Section~\ref{sec:digits} and later for the shorter tables of
Appendix~\ref{app:boxes}. We give the form with signed weights from
\cite[\S8.2]{Z}.

Let $J_i$ for $1\le i\le h'$ be rational polynomials of degree at most two,
nonnegative on $\R^s$ and integral on $\Z^s$. The table $a_{i,j}$ is supported on
$0\le j\le m_i$, with $|a_{i,j}|\le A_*$ and $A_*\ge1$. Put
\[
 V=\sum_{i=1}^{h'}\frac{J_i}{m_i+1}.
\]
Allow an initial factor $\exp(-\pi G_0)\eee(Q)$, where $G_0\ge0$ and $Q$ are
rational quadratics, together with any affine interval restrictions. Assume the
quadratic part of $G_0+V/2$ is positive definite and choose $B_*\ge1$ with
\begin{equation}\label{eq:mass-bound}
 \sum_{z\in\Z^s}\exp\bigl(-\pi(G_0(z)+V(z)/2)\bigr)\le B_* .
\end{equation}
If $U\ge1$ bounds the maximum absolute row sum of the inverse quadratic matrix, one
may take $B_*=(1+\lceil\sqrt U\rceil)^s$. Indeed completion of the square bounds
the sum by a product of translated one-dimensional Gaussian sums. Each such sum is
bounded by the maximum plus the integral, as follows by integrating the lattice
point counts in the superlevel intervals. In both applications the bit length of
$B_*$ is polynomial in $n$ by the minor bounds for the inverse matrix.

\subsection{Damped congruences}

For target absolute error $2^{-P_0}$ and $h'>0$, take
\[
 P_f=P_0+\lceil\log_2 B_*\rceil+h'\lceil\log_2 A_*\rceil+12,
 \qquad L'_i=8h'(m_i+1).
\]
Replace the $i$th table evaluated at $J_i$ by
\begin{equation}\label{eq:damped-table}
 e^{-\pi P_fJ_i/(m_i+1)}
 \sum_{j=0}^{m_i}a_{i,j}e^{\pi P_fj/(m_i+1)}
       \mathbf1_{J_i\equiv j\bmod L'_i}.
\end{equation}
On the support the replacement is exact. At every other point a nonzero product
requires $V\ge8h'$, and at most one entry per table contributes. Reserving $V/2$
for \eqref{eq:mass-bound} and using $P_f-1/2\ge P_f/2$, we bound the total added
mass by
\begin{equation}\label{eq:table-tail}
 B_*A_*^{h'}\exp(\pi P_fh'-4\pi P_fh')<2^{-P_0-5}.
\end{equation}
For $h'=0$ we keep the original Gaussian.

Finite Fourier inversion in \eqref{eq:damped-table} gives the multiplier and added phase
\begin{equation}\label{eq:table-coefficient}
 C_i(b_i)=\frac1{L'_i}\sum_{j=0}^{m_i}a_{i,j}e^{\pi P_fj/(m_i+1)}
                       \eee(-b_i j/L'_i),
 \qquad \frac{b_iJ_i}{L'_i},\quad b_i\bmod L'_i .
\end{equation}
The new Gaussian exponent is $G=G_0+P_fV$, with $P_f=0$ for an empty list. There
are $\prod_i L'_i$ frequency tuples and the sum of the absolute product weights is
at most $\prod_i[(m_i+1)A_*2^{5P_f}]$. One tuple takes a separate scan of each
table. The periods are independent of $P_f$, a fact we shall use in counting the
effect of the $g$ digit positions.

\subsection{Recovery at an auxiliary prime}

At a good evaluation point in Lemma~\ref{lem:numerical}, reduce each cleared
integer weight modulo the auxiliary prime $b$ and take its least nonnegative
representative. For a generator $\rho$ of $\F_b^\times$ let $f_j$ be the least
nonnegative representative of $\rho^j$. The product of powers at the point gives
$f_{P(z)}$ for an integer-valued quadratic $P$. The integer to be recovered is
\begin{equation}\label{eq:integer-target}
 \sum_{z\in\Z^s} f_{P(z)}
 \prod_{\nu=1}^d\mathbf1_{I_\nu}(p_\nu(z))
 \prod_{i=1}^{h'}a_{i,J_i(z)} .
\end{equation}
Here $I_\nu$ are the digit intervals and $p_\nu$ the corresponding integral affine
functions. The low levels carry the reduced entries of the cleared weight tables.
For the top ball and the additional balls the entries are one on the support. Each
sphere contributes a single point mass. Every variable occurs in a squared norm,
giving positive definiteness with $G_0=0$. We can use $A_*=b$ even when the
unreduced weights occupy $\D$ bits.

Expand $f$ first by Fourier inversion of period $b-1$. Its coefficient $1$-norm is
at most $b^2$, and the added phases $aP/(b-1)$ are quadratic. Set
$P_0=10+2\lceil\log_2 b\rceil$ in \eqref{eq:damped-table} for each such phase. The
total error in \eqref{eq:table-tail} is then at most $b^2 2^{-P_0-5}$.
Appendix~\ref{app:errors} bounds the arithmetic error as well. The tuple count in
Section~\ref{sec:digits} bounds the bit length of \eqref{eq:integer-target} by
$O(n)+(h'+1)\lceil\log_2 b\rceil+O(1)$. Rounding to the nearest integer and then
reducing modulo $b$ recovers the desired residue.

There are $g+O(1)$ tables, of which $g$ have length $O(dB^2)$ and the rest have
length at most $\D$. The resulting $\D Y^2$ bound on the number of frequencies is
derived in Appendix~\ref{app:constant}. We turn to the affine restrictions that
remain at each frequency.

\section{Joint evaluation of affine intervals}\label{app:interval}

The following form of \cite[Theorem~9.1]{Z} suffices since the Gaussian exponents
in our application are nonnegative.

\begin{theorem}\label{thm:interval}
Let $G,Q$ be rational quadratics on $\R^s$, with $G\ge0$ and positive definite
quadratic part. Suppose $\sum_{z\in\Z^s}e^{-\pi G(z)}\le2^b$. For integral affine
$p_i$ and integer intervals $I_i=[a_i,a_i+L_i)$ of lengths at most $L\ge1$, the sum
\begin{equation}\label{eq:interval-sum}
 \sum_{z\in\Z^s} e^{-\pi G(z)}\eee(Q(z))
       \prod_{i=1}^d\mathbf1_{I_i}(p_i(z))
\end{equation}
can be evaluated to absolute error $2^{-M}$ in bit time
\begin{equation}\label{eq:interval-cost}
 2^{O(s+d\log\log(n+4))}
 (1+\log_2(2L)+\log_2(n+2))^d n^{O(1)}
\end{equation}
and $2^{O(s+d\log\log(n+4))}n^{O(1)}$ working bits. Here the input length,
$s,d,\log_2(2L)$ and the nonnegative integers $b,M$ are polynomial in $n$. The
forms $p_i$ may be dependent.
\end{theorem}

\begin{proof}
An empty interval gives zero. For $d=0$ use Theorem~\ref{thm:gaussian} below.
Suppose henceforth that $d\ge1$ and the intervals are nonempty.

\emph{Dyadic scales.}
Let $F(x)=\int_0^x e^{-\pi u^2}\,du$. For interval $i$ put $\beta_i=a_i-1/2$ and
\[
 E_{i,\sigma}(u)=F((u-\beta_i)/\sigma)-F((u-\beta_i-L_i)/\sigma).
\]
Choose the least power of two $A_0\ge2\sqrt{M+b+d+20}$. Put
$J_i=\lceil\log_2(2A_0L_i)\rceil$ and $\sigma_j=L_i/2^j$ for this interval. At
scale $\sigma_{J_i}$ every integer is at scaled distance at least $A_0$ from either
endpoint. The Gaussian tail bound gives error at most $2e^{-\pi A_0^2}$ in the
indicator. Since the smoothed indicators lie in $[0,1]$, telescoping the product
bounds the error in \eqref{eq:interval-sum} by $d2^{b+1}e^{-\pi A_0^2}<2^{-M-5}$.

Write the last scale as
\[
 E_{i,L_i}+\sum_{j=1}^{J_i}(E_{i,\sigma_j}-E_{i,2\sigma_j})
\]
and separate the two endpoints in each difference. Expanding the product gives
\begin{equation}\label{eq:interval-groups}
 N_G=\prod_i(1+2J_i)
 \le \bigl[O(1+\log_2(2L)+\log_2(n+2))\bigr]^d
\end{equation}
groups. In each group the factors are, up to sign, $f_i(x_i)=F(x_i)-F(y_i)$ for
rational affine $x_i=x_i(z)$ and $y_i=x_i-1$ or $x_i/2$. In either case
$|f_i(x)|\le 32e^{-\pi x^2/4}$. For the first case integrate using
$(x-v)^2\ge x^2/2-1$ for $0\le v\le1$. For the second use the Gaussian tail
starting at $|x|/2$.

\emph{A shared damping parameter.}
For a fixed group form
\begin{equation}\label{eq:shared-damping}
 H(\epsilon)=\sum_{z\in\Z^s}e^{-\pi G(z)}\eee(Q(z))
      \prod_{i=1}^d e^{-\pi\epsilon x_i^2}f_i(x_i).
\end{equation}
The preceding majorant gives absolute and locally uniform convergence on
$\operatorname{Re}\epsilon>-1/8$, so $H$ is holomorphic there and $|H|\le2^{b+5d}$.
We need $H(0)$. Set
\[
 \Lambda_0=M+b+5d+\lceil\log_2 N_G\rceil+32,\quad
 l_0=128\Lambda_0,\quad P=12l_0,\quad
 \epsilon_j=2+\frac{j}{64l_0}\quad(0\le j\le l_0).
\]
Interpolate at the $\epsilon_j$ and evaluate at zero. On the circle of center $2$
and radius $2+1/16$, the distance to each node is at least $131/64$, whereas
$\epsilon_j\le129/64$. The radius divided by the minimum distance to zero is $33$.
Hence the Cauchy interpolation remainder is at most
\[
 33\cdot2^{b+5d}(129/131)^{l_0+1}<2^{-M-5}/N_G,
\]
since $(129/131)^{128}<1/4$. The Lagrange weights $\lambda_j$ at zero satisfy
\[
 \sum_j|\lambda_j|\le
 \sum_{j=0}^{l_0}\frac{(129l_0)^{l_0}}{j!(l_0-j)!}
 =\frac{(258l_0)^{l_0}}{l_0!}<2^{10l_0}.
\]
They are rational of polynomial bit length. An absolute error $2^{-P}$ per node
therefore contributes at most $2^{-2l_0}$ per group. The same $l_0+1$ evaluations
suffice for the entire product of $d$ factors.

Appendices~\ref{app:indices} and~\ref{app:boxes} give the evaluation at a node in
time and space $2^{O(s+d\log\log(n+4))}n^{O(1)}$. Generating the groups
successively and using \eqref{eq:interval-groups} gives \eqref{eq:interval-cost}.
Including final rounding, the total error is bounded by
\[
 2^{-M-5}+N_G(2^{-M-5}/N_G+2^{-2l_0})+2^{-M-2}<2^{-M}.
\]
\end{proof}

\section{Fourier indices as lattice variables}\label{app:indices}

Fix a node $2\le\epsilon\le2+1/64$ of \eqref{eq:shared-damping}. To compute
$H(\epsilon)$ to absolute error $2^{-P}$ we use two additional integer variables
for each interval, following \cite[\S\S9.3--9.4]{Z}. The first represents a Fourier
index. The second allows us to absorb the reciprocal of that frequency into the
quadratic phase.

\subsection{Half-integer frequencies}

Put $R=P+b+20d+40$, $D=8R$, $J=DR$ and $r_j=2j+1$. For either relation $y=x-1$ or
$y=x/2$ approximate $F(x)-F(y)$ by
\begin{equation}\label{eq:half-frequencies}
 \mathcal F(x,y)=\sum_{j=-J}^{J-1}e^{-\pi r_j^2/(4D^2)}
 \frac{\eee(r_jx/(2D))-\eee(r_jy/(2D))}{\pi i r_j}.
\end{equation}
We claim the uniform estimate
\begin{equation}\label{eq:uniform-half}
 e^{-\pi\epsilon x^2}|\mathcal F(x,y)-F(x)+F(y)|<2^{-2R}.
\end{equation}
Indeed, by Poisson summation,
\[
 \frac1D\sum_{j\in\Z}e^{-\pi(j+1/2)^2/D^2}\eee((j+1/2)u/D)
   =\sum_{k\in\Z}(-1)^k e^{-\pi(u-kD)^2}.
\]
For $|u|\le2R$ the nonzero translates on the right contribute at most
$4e^{-\pi(D-2R)^2}$ in absolute value. The tail omitted on the left has modulus at
most
\[
 2e^{-\pi R^2}/D+2\int_R^\infty e^{-\pi v^2}\,dv\le4e^{-\pi R^2}.
\]
If $|x|\le R$, integration from $y$ to $x$ gives \eqref{eq:half-frequencies} with
error at most $32Re^{-\pi R^2}$. If $|x|>R$, bound the left side of
\eqref{eq:uniform-half} by $(4J+1)e^{-2\pi R^2}$. These two estimates prove
\eqref{eq:uniform-half}. Each damped approximant has modulus at most two, so the
error after replacing the product and summing over $z$ is at most
$d2^{b+d-2R}<2^{-P-5}$.

\subsection{A shared parameter for the reciprocals}

In every factor of \eqref{eq:half-frequencies} replace $1/(\pi i r)$ by
\[
 A(t,r)=\frac{t}{\eee(rt/2)-1},\qquad A(0,r)=\frac1{\pi i r}.
\]
Write $\mathcal H(t)$ for the resulting sum in \eqref{eq:shared-damping}. Take
\[
 l_1=8(P+b+d\lceil\log_2(8J)\rceil+40),\quad A_1=64J+4l_1,
 \qquad t_j=\frac1{P_j},\quad P_j=A_1+j,\quad 0\le j\le l_1 .
\]
On the closed disk of center $1/A_1$ and radius $2/A_1$ one has
$|\pi i rt|\le6\pi J/A_1<1/3$. The estimate $|e^w-1-w|\le |w|^2 e^{|w|}/2$ shows
that $A(t,r)$ is holomorphic there after removal of the singularity at zero and
satisfies $|A(t,r)|\le2/(\pi|r|)$. Thus $|\mathcal H(t)|\le2^b(8J)^d$ throughout
the disk. Since the nodes lie within $1/(5A_1)$ of its center, the Cauchy
interpolation remainder at zero is at most
\[
 2\cdot 2^b(8J)^d(5/9)^{l_1+1}<2^{-P-5}.
\]
Multiplying the factors in the Lagrange formula at zero gives
\begin{equation}\label{eq:reciprocal-weights}
 \omega_j=\frac{(-1)^{l_1-j}P_j^{l_1}}{j!(l_1-j)!},\qquad
 \sum_{j=0}^{l_1}|\omega_j|\le W_2=[2(A_1+l_1)]^{l_1}.
\end{equation}

At a node $t=1/P'$ the ratio $\zeta=\eee(r/(2P'))$ satisfies $\zeta^{P'}=-1$ since
$r$ is odd. Hence
\[
 A(1/P',r)=-\frac1{2P'}\sum_{k=0}^{P'-1}\eee(rk/(2P')).
\]
Expand the $2^d$ choices of endpoints $X_i=x_i$ or $y_i$, leaving the indices
$j_i,k_i$ as lattice variables. Up to sign and the factor $(2P')^{-d}$ the sum for
one choice is
\begin{equation}\label{eq:short-box-sum}
\begin{aligned}
 &\sum_{\substack{z\in\Z^s,\ -J\le j_i<J\\ 0\le k_i<P'}}
 \exp\left(-\pi\left[G(z)+\epsilon\sum_i x_i(z)^2+
                          \sum_i\frac{r_{j_i}^2}{4D^2}\right]\right)\\
 &\hspace{25mm}{}\times
 \eee\left(Q(z)+\sum_i\frac{r_{j_i}X_i(z)}{2D}
                  +\sum_i\frac{r_{j_i}k_i}{2P'}\right).
\end{aligned}
\end{equation}
The phase is quadratic in all variables. The damping separates the original
variables from the $2d$ new ones, whose interval endpoints are polynomially bounded
in $n$.

The total absolute weight of the endpoint choices is $2^d/(2P')^d\le1$. Request
accuracy $2^{-M'}$ in \eqref{eq:short-box-sum}, where
$M'=P+12+\lceil\log_2 W_2\rceil$. By \eqref{eq:reciprocal-weights} the error
propagated to $t=0$ is at most $2^{-P-12}$. With the truncation and contour errors
this leaves room to round within $2^{-P-2}$. Both sets of nodes and weights, as
well as the factors $(2P')^{-d}$, are common to all groups. Their denominators have
polynomial bit length and there are only polynomially many distinct denominators.
Their product and a common dyadic grid therefore suffice for exact accumulation
before rounding.

\section{Summation over short boxes}\label{app:boxes}

We now bound the cost of \eqref{eq:short-box-sum}. The important feature of the
argument in \cite[Lemma~9.2]{Z} is that each reduction in the size of the box
introduces only two quadratic constraints, independently of its dimension.

\begin{lemma}\label{lem:short-boxes}
Let $x\in\Z^m$ range over a box with integer half-open intervals whose endpoints
have absolute value at most $B_0=n^{O(1)}$, $B_0\ge1$. Suppose $G_0$ satisfies the
hypotheses on $G$ in Theorem~\ref{thm:interval}, $G_1$ is a sum of nonnegatively
weighted affine squares and $Q_0$ is quadratic. Under the same rationality and bit
length assumptions the sum
\[
 \sum_{x\ \mathrm{in\ the\ box}}\sum_{z\in\Z^s}
    e^{-\pi(G_0(z)+G_1(x))}\eee(Q_0(z,x))
\]
can be computed to absolute error $2^{-M'}$ in time and space
$2^{O(s+m\log\log(n+4))}n^{O(1)}$ for $M'=n^{O(1)}$.
\end{lemma}

\begin{proof}
The case $m=0$ is Theorem~\ref{thm:gaussian}. For $m\ge1$ retain the ball
$\|x\|^2\le mB_0^2$ and expand each interval indicator as a difference of two
translates of $H(y)=\mathbf1_{y\ge0}$. On this ball each of the $2^m$ terms has a
vector $y$ of affine arguments with
\begin{equation}\label{eq:short-norm}
 \|y\|^2\le mW^2,\qquad W=2B_0.
\end{equation}

\emph{One reduction of $W$.}
Take the least even $A\ge W^{1/5}$, put $T=A^2+1$ and $H_T=\lfloor4mT^2/3\rfloor$.
Applying Lemma~\ref{lem:weights} in dimension $m$ and modulus $T$ gives
\[
 1=\sum_{\substack{w,v\in\Z^m\\R\le H_T}}c_R,\qquad
 r=y-Tw-Av,\qquad R=\|r\|^2+\|v\|^2.
\]
In fact each representation $r+Av\equiv y\pmod T$ determines one $w$. Since
$\|r+Av\|^2\le TR$, we obtain
\begin{equation}\label{eq:short-reduction}
 \|y-Tw\|^2\le TH_T,\qquad
 \|w\|^2\le 2mW^2/T^2+2H_T/T .
\end{equation}
Now expand
\[
 \prod_{i=1}^m H(y_i)
 =\sum_{I\subseteq\{1,\ldots,m\}}
 \prod_{i\notin I}H(w_i)\prod_{i\in I}(H(y_i)-H(w_i)).
\]
Whenever a difference is nonzero, $|y_i|\le|y_i-Tw_i|$. Thus we may impose
$\sum_{i\in I}y_i^2\le TH_T$ on each summand \emph{before} expanding its
differences. This order ensures that the bound holds even at points where the
separated terms cancel. The expansion yields at most $3^m$ signed terms, with
arguments $y'_i=w_i$ or, for $i\in I$, possibly $y_i$. By
\eqref{eq:short-reduction} and $W^{2/5}\le T\le10W^{2/5}$,
\[
 \|y'\|^2\le TH_T+\|w\|^2<1400mW^{6/5}.
\]
Consequently \eqref{eq:short-norm} holds again with $W'=\lceil40W^{3/5}\rceil$.

\emph{Iteration and the last ball.}
Starting at $W_0=2B_0$, take the least $k$ such that
$(3/5)^k\lceil\log_2(2B_0)\rceil\le1$. Then $k=O(\log\log(n+4))$. From
$W_{j+1}\le41W_j^{3/5}$ we find
\[
 W_k\le 2\cdot41^{5/2},\qquad
 \sum_{j<k}\log_2(2W_j)=O(\log(2B_0)+k).
\]
The rounded powers may be computed by integer comparisons. For the final argument
$y^{(k)}$ enumerate the nonnegative integer vectors $u$ with $\|u\|^2\le mW_k^2$
and impose $\|y^{(k)}-u\|^2\le0$. Their number is bounded by
\[
 e^{\pi m}\sum_{u\in\Z^m}e^{-\pi\|u\|^2/W_k^2}
 \le [e^\pi(1+W_k)]^m.
\]
Enumeration by residual squared radius takes polynomial work per output since every
admissible prefix extends by zeros.

\emph{Simultaneous transformation.}
There are at most
\[
 N_p=(2\cdot3^k\lceil24(1+W_k)\rceil)^m
\]
paths, including the choices of $u$. Each has at most $2k+2$ tables. Besides the
initial and final constraints, the two lengths per step are bounded by $1+4mT^2/3$
and $1+4mT^3/3$. By the bound for $\sum_{j<k}\log_2(2W_j)$, the binary logarithm of
the product of the periods in \eqref{eq:damped-table} is
\begin{align*}
 &O\bigl(\log(2B_0)+(k+1)\log(2m+2k+2)\bigr)\\
 &\hspace{15mm}=O\bigl(\log(n+2)+m\log\log(n+4)\bigr).
\end{align*}
For each path apply Appendix~\ref{app:tables} once to all its tables. A null
direction of the joint quadratic part must vanish on the original $z$ by $G_0$ and
on $x$ by the initial ball. At each successive step the squares in $R$ force the
new $v$ and then $w$ to vanish in that direction. This proves positive
definiteness. The recurrence and Lemma~\ref{lem:weights} give polynomial bit
lengths for the affine coefficients and the rational weights. The logarithm of the
bound in \eqref{eq:mass-bound} is polynomial as well.

Use $P_0=M'+\lceil\log_2N_p\rceil+4$ on each path. The estimate in
Appendix~\ref{app:errors} allows us to sum the signed results on a common dyadic
grid with final rounding error at most $2^{-M'-2}$. The vectors $r$ are determined,
so the unrestricted lattice rank for one frequency is exactly $s+m+2mk$.
Theorem~\ref{thm:gaussian} and sequential enumeration of paths and frequencies now
give the asserted bounds.
\end{proof}

For \eqref{eq:short-box-sum} take $m=2d$, with $G_0=G+\epsilon\sum_i x_i^2$. The
$2^d$ endpoint choices and the polynomially many interpolation nodes preserve the
bound $2^{O(s+d\log\log(n+4))}n^{O(1)}$ for one group in
Theorem~\ref{thm:interval}.

\section{Lattice Gaussians with a linear phase}\label{app:linear}

The unrestricted algorithm of \cite[Appendix~A]{Z} uses a normalization by the
minimum on each translate. We give its dimension and precision estimates, since the
rank increases in Appendix~\ref{app:boxes}. Write $\|x\|_G^2=x^\top Gx$.

\begin{lemma}\label{lem:linear-gaussian}
Let $F$ be nonsingular of size $r$, $G$ symmetric positive definite, and $c,\xi$
column vectors. If these data are rational of total bit length $N$, one can compute
\begin{equation}\label{eq:linear-gaussian}
 T(G,F,c,\xi)=\sum_{x\in F\Z^r+c} e^{-\pi\|x\|_G^2}\eee(\xi^\top x)
\end{equation}
to absolute error $2^{-P}$ in deterministic time and space $2^{O(r)}(N+P)^{O(1)}$.
\end{lemma}

\begin{proof}
Rank zero is immediate. Write $\Lambda=F\Z^r$ and for $h\in\{0,c\}$ and $a\in\{0,1\}^r$ put
\[
 S_{h,a}=\Lambda+h+Fa/2,\qquad d_{h,a}=\min_{x\in S_{h,a}}\|x\|_G^2 .
\]
Appendix~\ref{app:cvp} supplies the exact minima and all minimizers. For $\tau\ge1$
let $M_\tau(h,a)$ be the sum of $\exp(-\pi\tau(\|x\|_G^2-d_{h,a}))$ over $S_{h,a}$,
and $Z_\tau(h,a)$ the same sum with phase $\eee(\xi^\top x)$. Thus $M_\tau\ge1$ and
$|Z_\tau|\le M_\tau$. The desired sum is $e^{-\pi d_{c,0}}Z_1(c,0)$.

\emph{Doubling.}
Given $x,y\in S_{h,a}$ put $u=(x+y)/2$ and $v=(x-y)/2$. The sum and difference of
the integer coefficient vectors have the same parity $b$. The change of variables
is a bijection onto the disjoint union of $S_{h,a\oplus b}\times S_{0,b}$ over
binary $b$, where $\oplus$ denotes componentwise addition modulo two. Applying the
inverse $(u+v,u-v)$ to minimizers and using the parallelogram identity gives
\[
 \Delta_b=d_{h,a\oplus b}+d_{0,b}-d_{h,a}\ge0 .
\]
For $w_b=e^{-2\pi\tau\Delta_b}$ we obtain
\begin{equation}\label{eq:gaussian-doubling}
 \begin{aligned}
 M_\tau(h,a)^2&=\sum_b w_bM_{2\tau}(h,a\oplus b)M_{2\tau}(0,b),\\
 M_\tau(h,a)Z_\tau(h,a)&=\sum_b w_bZ_{2\tau}(h,a\oplus b)Z_{2\tau}(0,b).
 \end{aligned}
\end{equation}
The second identity places the phase on $x=u+v$ alone. The frequency $\xi$ is
unchanged throughout. Taking the positive square root in the first identity gives a
divisor at least one for the second.

\emph{A uniform bound and initialization.}
Let $q_0$ be the product of the positive denominators of the entries of $F/2$ and
$c$, and $g_0$ the corresponding product for $G$. Then $R=g_0q_0^2$ clears the
squared norms of all points and their differences. In the shell of excess $k/R$ at
most $[2(k+1)]^r$ points occur. Indeed, two points congruent in their coefficients
modulo $2(k+1)$ have midpoint in the translate and hence squared distance at most
$4k/R$. For distinct points their difference is $2(k+1)Fz$ with $z\ne0$, giving
squared distance at least $4(k+1)^2/R$.

Since $(k+1)^r\le r!\binom{k+r}{r}$ and $(1-e^{-\pi/R})^{-1}\le1+R$, summing the
binomial series yields
\[
 M_\tau(h,a)\le U=2^r r!(1+R)^{r+1}.
\]
At $\tau=2^J$ the total contribution of nonminimal terms to either table has
modulus at most $Ue^{-\pi(2^J-1)/R}$. Choose
\begin{align*}
 u&=\lceil\log_2U\rceil,\qquad v=r+3u+16,\\
 J&=\max\{6,2\lceil\log_2(1+R(P+u+5v+16))\rceil\},\\
 p_0&=P+(J+5)v,\qquad \eta=2^{-p_0}.
\end{align*}
Since $1+J\le2^{J/2}$ we have $2^J\ge1+R(p_0+u+16)$, so the omitted mass is below
$\eta/16$. Initialize the real table with the minimizer counts and the complex
table with their phase sums. The shell bound at $k=0$ gives at most $2^r$ phases
per entry. Computing each within $2^{-p_0-r-6}$ on a common dyadic grid and
rounding the sum to $p_0$ fractional bits per component gives initial error below
$\eta$.

\emph{Propagation of absolute errors.}
Suppose the errors in the child tables are at most $E\in[\eta,1]$. Compute each
$w_b$ within $\eta$, clipping to $[0,1]$, and accumulate the products exactly as
dyadics. Perturbing the two factors first and then the weight on the exact product
costs at most $(2U+1+U^2)E$ per term. The error on either right side in
\eqref{eq:gaussian-doubling} is at most $B=4\cdot2^r U^2E$. The first approximate
sum is nonnegative. Taking its square root cannot enlarge the error bound since the
true root is at least one. Round the root within $\eta$ by integer square root and
clip to $[1,U]$. Division in the second identity and rounding within $\eta$ give
\[
 |\widehat Z-Z|\le B+U(B+\eta)+\eta\le2^vE.
\]
This also bounds the error in the real entry. After $J$ steps the bound is
$2^{Jv}\eta=2^{-P-5v}$, justifying the induction. Compute the factor
$e^{-\pi d_{c,0}}$ within $\eta$ and round the product within $2^{-P-2}$. Since
$|Z_1|\le U$, the total error is below $2^{-P}$.

Appendix~\ref{app:errors} gives the elementary exponential evaluations. Both $J$
and $p_0$ are polynomial in $N+P$. Each step uses $2^{O(r)}$ operations on numbers
of polynomial bit length. The distance table and two consecutive levels suffice,
even if all accesses use sequential scans.
\end{proof}

\section{Unrestricted Gaussians with a quadratic phase}\label{app:quadratic}

\begin{theorem}[{\cite[Theorem~A.1]{Z}}]\label{thm:gaussian}
Let $G,Q$ be rational quadratics on $\R^s$, with $G\ge0$ and positive definite
quadratic part. Given data of total bit length $N$, one can compute
\[
 \sum_{z\in\Z^s}e^{-\pi G(z)}\eee(Q(z))
\]
to absolute error $2^{-P}$ in deterministic bit time and space
$2^{O(s)}(N+P)^{O(1)}$, with an absolute polynomial exponent.
\end{theorem}

\begin{proof}
Complete the square, writing $G(z)=\|z-a\|_A^2+t$ with $t\ge0$. The centered mass
is at most $2^u$ for a polynomially bounded $u$ by the argument of
\eqref{eq:mass-bound}. Thus computing both the centered sum and $e^{-\pi t}$ to
absolute error $2^{-P-u-4}$ suffices to restore the scalar and round to the
required accuracy. We give the algorithm for the centered sum with $P$ denoting its
requested precision. The case $s=0$ is direct.

\emph{The Gram matrix of the parity classes.}
At a recursive step write $z=2x+\epsilon$ with $\epsilon\in\{0,1\}^s$. The
$J_0=2^s$ child sums $S_\epsilon$ have matrix $4A$, center
$a_\epsilon=(a-\epsilon)/2$ and phase
\[
 Q(2x+\epsilon)=4x^\top Cx+b_\epsilon^\top x+c_\epsilon,
 \qquad C=C^\top.
\]
We first show how to evaluate $G_{\epsilon\eta}=S_\epsilon\overline{S_\eta}$ using
only Lemma~\ref{lem:linear-gaussian}. In the product put $u=x+y$, $v=x-y$. The
condition $u\equiv v\pmod2$ is imposed by averaging $\eee(\rho^\top(u-v)/2)$ over
binary $\rho$. Write
\begin{align*}
 B&=2A,\qquad a'=a_\epsilon+a_\eta,\qquad b'=a_\epsilon-a_\eta,\qquad
 c'=c_\epsilon-c_\eta,\\
 D&=4C,\qquad f=(b_\epsilon-b_\eta+\rho)/2,\qquad
 g=(b_\epsilon+b_\eta-\rho)/2 .
\end{align*}
The summand for fixed $\rho$ becomes
\[
 e^{-\pi(\|u-a'\|_B^2+\|v-b'\|_B^2)}
 \eee(u^\top Dv+f^\top u+g^\top v+c').
\]
With $u$ fixed this is a Schwartz function of $v$. Poisson summation in $v$ with
Fourier kernel $\eee(-v^\top k)$ gives
\[
 \frac1{\sqrt{\det B}}
 \sum_{u,k\in\Z^s}
 e^{-\pi(\|u-a'\|_B^2+\|\nu\|_{B^{-1}}^2)}
 \eee(f^\top u-b'^\top\nu+c'),\qquad \nu=k-D^\top u-g .
\]
This is $D_0T(G,F,c,\xi)$ in the notation of \eqref{eq:linear-gaussian}, with
\begin{equation}\label{eq:triangular-lattice}
 \begin{aligned}
 F&=\begin{pmatrix}I&0\\-D^\top&I\end{pmatrix},
 & c&=\binom{-a'}{-g},& \xi&=\binom{f}{-b'},\\
 G&=\diag(B,B^{-1}),&
 D_0&=\frac{\eee(c'+f^\top a')}{\sqrt{\det B}} .
 \end{aligned}
\end{equation}
The triangular matrix is invertible and the metric is positive definite, proving
absolute convergence of the transformed sum.

To obtain absolute error $2^{-p_G}$ in a Gram entry, choose $V\ge0$ with
$|D_0|\le2^V$ by rational comparison of $1/\det B$ with powers of four. Use
$|T|\le2^u$ from Lemma~\ref{lem:linear-gaussian} in rank $2s$. Evaluate each factor
within $2^{-l}$ for $l=p_G+u+V+8$. For $D_0$ it suffices to evaluate the phase
within $2^{-l-V-4}$ and the inverse square root within $2^{-l-4}$ by scaled integer
square root. The product error is at most $2^{-l}(2^u+2^V+1)<2^{-p_G-2}$. Averaging
on a common dyadic grid and rounding gives the required accuracy. The determinant
and inverse matrix have polynomial bit lengths by minor bounds, and $u,V$ are
polynomially bounded.

\emph{Selection of a single child.}
At a step with target error $\delta=2^{-m}$ put
\[
 \tau=\frac{\delta}{16J_0},\qquad p_G=2m+2s+10,\qquad
 2^{-p_G}=\tau^2/4.
\]
Choose an index $*$ of largest approximate real diagonal entry. If this entry is at
most $4\tau^2$, every child has magnitude below $3\tau$, so zero is accurate to
within $\delta$. Otherwise
\[
 |S_*|^2>15\tau^2/4,\qquad
 |S_\epsilon|^2\le |S_*|^2+\tau^2/2,
 \qquad |S_\epsilon|\le 2|S_*|.
\]
Recurse on $S_*$ alone, requesting error $\tau/4$. For each entry of the selected
column we then have
\begin{equation}\label{eq:gram-division}
 \left|\frac{\widehat G_{\epsilon *}}{\overline{\widehat S_*}}
                     -S_\epsilon\right|
 \le\frac{\tau^2/4+2|S_*|\tau/4}{|S_*|-\tau/4}\le\tau .
\end{equation}
Sum the column of dyadics exactly, divide once and round within $\delta/4$. The
resulting error is at most $J_0\tau+\delta/4<\delta$.

\emph{Stopping and complexity.}
Let $A_0$ be the initial matrix and let $h$ be the least nonnegative integer with
$2^h\ge\|A_0^{-1}\|_\infty$, using the maximum absolute row sum. At depth $k$ the
matrix is $4^kA_0\succeq\mu_k I$ for $\mu_k=2^{2k-h}$ and the precision is
$m=P+(s+6)k$. Stop when $\mu_k\ge64(s+m+1)^2$. Retain the componentwise nearest
integer vector to the center, resolving ties deterministically. Each other vector
has a coordinate at distance at least $1/2$ from the center. Reserving half of the
damping for summation gives the omitted mass bound
\[
 e^{-\pi\mu_k/8}(1+\sqrt{2/\mu_k})^s<2^{-m-6}.
\]
Computing the retained term within $2^{-m-2}$ suffices.

The depth is polynomial. Indeed for $H_0=N+h+P+s+8$ and $k=4H_0$ we have
$\mu_k\ge2^{7H_0}$ and $s+m+1\le5H_0^2$. The accumulated substitution from the
initial variable is $z=2^kx+d_k$ with $0\le d_{k,i}<2^k$. Reconstructing the data
from it keeps all bit lengths polynomial in $N+P$. The child magnitudes are bounded
by $(1+2^{h/2})^s$ by the translated Gaussian estimate.

Each step computes at most $2J_0$ Gram entries, the diagonal and one column, each
an average of $J_0$ linear-phase sums in rank $2s$. There is one recursive call per
level. Lemma~\ref{lem:linear-gaussian} gives the claimed bounds.
\end{proof}

\section{Closest vectors in a rational metric}\label{app:cvp}

We give the preprocessing for the translates in Lemma~\ref{lem:linear-gaussian},
following \cite[Appendix~A.2]{Z} and the Voronoi method of \cite{MV}. Scaling the
lattice and targets by $q_0$ and the metric by $g_0$, as defined in that lemma,
gives integral coordinates and an integral positive definite metric $D=g_0G$. All
squared lengths are scaled by the known factor $g_0q_0^2$. In this appendix we use
the scaled inner product and its norm.

\subsection{A list of inequalities and the query algorithm}

For a lattice $L_0$ of rank $r$ retain one shortest vector in every nonzero class
of $L_0/2L_0$ and its negative. Let $\mathcal A$ denote the list. The closed
Voronoi cell $\mathcal V$ of zero is defined by the inequalities
\begin{equation}\label{eq:voronoi}
 2\langle x,v\rangle\le\|v\|^2\qquad (v\in\mathcal A),
\end{equation}
also when $L_0$ lies in a larger ambient space. To see sufficiency, let $w$ be an
omitted nonzero vector and choose its representative $v$, taking $v=0$ in the zero
class. The lattice vectors $(w+v)/2$ and $(w-v)/2$ are both nonzero, sum to $w$,
and have squared norms summing to $(\|w\|^2+\|v\|^2)/2\le\|w\|^2$. Induction on the
integral squared norm and addition of the two inequalities prove the inequality for
$w$.

Rank zero is immediate. Otherwise put
\[
 \rho=\max_{v\in\mathcal A}\frac{2\langle x,v\rangle}{\|v\|^2}.
\]
If $\rho\le1$, then $x$ is shortest in $x+L_0$. If $\rho>1$, subtract a maximizing
$v$. The squared norm decreases strictly. Moreover $y=x/\rho$ belongs to
$\mathcal V$ and $\|y-v\|=\|y\|$, so $y-v$ belongs to $\mathcal V$ as well. By
convexity $(x-v)/\rho\in\mathcal V$. Thus a query begun in $2\mathcal V$ stays
there.

A fixed coset has at most $3^r$ points in $2\mathcal V$. Indeed if $x-y=3w$ for
$w\in L_0$ and $x,y\in2\mathcal V$, the inequalities for $w,-w$ give
$3\|w\|^2\le2\|w\|^2$. Hence reduction modulo $3L_0$ is injective on the
intersection. For an arbitrary $x$, take the least nonnegative $j$ with
$2^j\ge2\|x\|+1$. Every nonzero lattice vector has norm at least one, whence
$x\in2^j\mathcal V$. Descend successively through the lattices
$2^{j-1}L_0,\ldots,L_0$, scaling the same list. Each new query starts in twice the
corresponding cell.

\subsection{Construction by prefixes}

Apply LLL with parameter $3/4$ in the integral metric \cite[Proposition~1.26 and
Remark~1.38]{LLL}. Write $b_i$ for the reduced columns, $h_i$ for their
Gram--Schmidt lengths and $L_i$ for the prefix lattices. We have
$h_{i+1}^2\ge h_i^2/2$. For any prescribed coefficient parity $\epsilon$ in $L_i$,
backward rounding to the nearest permitted integer gives a vector of squared norm
at most
\[
 \sum_{j\le i}h_j^2\le(2^i-1)h_i^2 .
\]
The last coefficient $k$ contributes $k^2h_i^2$ by itself. It therefore suffices to
try $|k|\le\sqrt{2^i-1}$ of parity $\epsilon_i$. For each $k$ find the shortest
element of
\[
 kb_i+\sum_{j<i}\epsilon_jb_j+2L_{i-1}
\]
by the preceding query using the list for $L_{i-1}$. Retain a minimizer over $k$
and its negative. Building each prefix list once requires at most
\[
 \sum_{i=1}^r 2^i(2\lfloor\sqrt{2^i-1}\rfloor+1)
\]
queries.

For the half translates $S_{h,a}$ in Lemma~\ref{lem:linear-gaussian} refine each
translate by coefficient parity $b$ into the cosets $h+Fa/2+Fb+2\Lambda$, with the
same coordinate scaling as above. Distinct global minimizers in a single such coset
would have a strictly shorter midpoint in $S_{h,a}$. Thus retaining all parity
minima tied for the smallest distance finds every minimizer. This requires at most
$2^{2r+1}$ queries.

\subsection{Bit lengths}

For completeness, perform full backward size reduction in increasing column order
before testing for an exchange, restarting after each exchange. Let $D_{\rm init}$
be the initial product of prefix Gram determinants. Size reduction preserves the
product, and each LLL exchange multiplies it by at most $3/4$. It is a positive
integer of polynomial initial bit length by minor bounds. Each prefix determinant
lies between one and $D_{\rm init}$, so
\[
 D_{\rm init}^{-1}\le h_i^2\le D_{\rm init}.
\]
After full size reduction the column lengths are at most $\sqrt{rD_{\rm init}}$.
Let $C$ be the larger of this bound and the maximum original length. At the start
of a reduction pass the projection coefficients of a column are bounded by
$C\sqrt{D_{\rm init}}$. During backward reduction the subtracted multiples satisfy
\[
 |z_i|\le C\sqrt{D_{\rm init}}+1+\tfrac12\sum_{j>i}|z_j|
 \le (C\sqrt{D_{\rm init}}+1)(3/2)^r.
\]
This adds polynomially many bits to intermediate norms. Since
$\|x\|_2^2\le\|D^{-1}\|_\infty\|x\|^2$ and the inverse has polynomial bit length,
the coordinates also have polynomial bit length. Projection coefficients can be
recomputed by rational elimination with Gram minors.

The enumerated $k$ has $O(r)$ bits. The number of lattice scales is polynomial, and
the nonincreasing residual norms bound the bit lengths in every query. Each scale
needs at most $3^r$ strict descents, each scan at most $2^{r+1}$ comparisons.
Together with the query counts this proves the required $2^{O(r)}N^{O(1)}$ time and
space bounds, including preprocessing.

\section{Absolute precision and recovery of integers}\label{app:errors}

We specify the arithmetic for both applications of Appendix~\ref{app:tables}. All
error bounds are absolute values in $\C$. We may replace logarithmic ceilings in
precision requests by integer upper bounds obtained from binary lengths.

\subsection{Products of Fourier coefficients}

Associate to each table in \eqref{eq:table-coefficient} the bound
$W_i=(m_i+1)A_*2^{5P_f}$ and the period $L'_i$. If the generator table of
\eqref{eq:integer-target} occurs, include it with $W_i=b^2$ and $L'_i=b-1$. Let $a$
be the total number of tables, $W=\prod_iW_i$ and $N_f=\prod_iL'_i$. Each factor
has modulus at most $W_i$. The remaining sum per frequency has modulus at most
$B_*$ by \eqref{eq:mass-bound}, since $G\ge G_0+V/2$. Take
\begin{equation}\label{eq:precision-tables}
 \eta=\frac{2^{-P_0-8}}{N_f(1+B_*)(1+W)},\qquad
 \theta=\frac{\eta}{8\max(1,a)W}.
\end{equation}
Approximate every coefficient within $\theta$. Since $W_i\ge1$, the product error is at most
\[
 W((1+\theta)^a-1)\le2aW\theta\le\eta/4.
\]
Compute the inner sum within $\eta$, using Theorem~\ref{thm:interval} for the first
application and Theorem~\ref{thm:gaussian} for the second. Multiply and add the
resulting dyadics exactly on a common grid. The total arithmetic error is bounded
by
\[
 N_f\eta(B_*+W+1)\le2^{-P_0-8}.
\]
For \eqref{eq:integer-target} we must also include $b^2 2^{-P_0-5}$ from
\eqref{eq:table-tail}. With $P_0=10+2\lceil\log_2b\rceil$ the combined error is
below $1/4$ even after a final rounding within $2^{-P_0-2}$. Hence nearest-integer
rounding is exact. For the signed rational weights of Appendix~\ref{app:boxes} the
tail contributes at most $2^{-P_0-5}$, so the total error is below $2^{-P_0}$.
Empty products require only the inner evaluation.

\subsection{Evaluation of a coefficient}

Reduce the rational phase modulo one. A summand before division by the period has the form
\[
 a_j\exp(\pi(\gamma+2i\alpha)),\qquad
 0\le\gamma\le P_f,\quad |\alpha|\le1.
\]
Take $A\ge1$ bounding $|a_j|$, including the generator table when present, and use
$P_f=0$ if only that table occurs. Approximate $\pi$ to absolute error $2^{-q_*}$
with
\[
 q_*=\lceil\log_2(1/\theta)\rceil+\lceil\log_2 A\rceil+
 5P_f+\lceil\log_2(P_f+2)\rceil+20 .
\]
For example, the arctangent series in Machin's identity supplies this precision in
polynomial time. The resulting error in the argument is at most $(P_f+2)2^{-q_*}$
and the derivative of the exponential along the segment is bounded by $2^{5P_f+2}$.
At the approximate argument $w$, take Taylor terms through degree $j-1$ with
$j\ge\max(6|w|,q_*)$. The integral remainder and $j!\ge(j/e)^j$ give the bound
\[
 2^{5P_f+2}|w|^j/j!\le2^{5P_f+2-j}.
\]
After multiplication by the weight these estimates leave room to round each summand
to a common dyadic grid with total error at most $\theta/2$. Sum exactly and divide
by the period, which bounds the number of summands. One more rounding within
$\theta/2$ gives the required accuracy.

For $e^{-\pi x}$, $x\ge0$, at absolute precision $2^{-l}$ return zero if $x\ge l$.
Otherwise compute $\pi$ with $\lceil\log_2(l+2)\rceil+8$ extra bits and use the
same Taylor argument on the nonpositive real axis, where the derivative has modulus
at most one. A rational phase reduced modulo one is handled on the imaginary axis.
Thus the elementary evaluations in Appendices~\ref{app:linear}
and~\ref{app:quadratic} take polynomial time in precision and input length.

\section{The leading constant and working space}\label{app:constant}

We collect the bit costs of Lemma~\ref{lem:numerical} and its two applications. Put
$\lambda=\log_2 n$ and $X_n=\sqrt{n\lambda}$. As in Section~\ref{sec:digits}, the
value of $\D$ may change from one occurrence to the next, with
$\log_2\D=O(\sqrt n)$.

\subsection{The number of frequencies}

There are $s=O(\sqrt n)$ original lattice variables and $g=\lceil a/d\rceil$ low
digit levels in \eqref{eq:parameters}. At level $\nu$ a single radius $R_\nu$
covers all $d$ pairs. The top ball and the additional blocks give only a fixed
number of further tables of length at most $\D$. The generator period $b-1$ is also
bounded by $\D$. With $h'=g+O(1)$ the number of frequencies in
\eqref{eq:integer-target} is therefore bounded by
\begin{equation}\label{eq:frequency-count}
 N_f\le \D(8h')^{h'}(1+4dB^2/3)^g\le\D B^{2g}=\D Y^2 .
\end{equation}
Indeed $g\log_2(n+2)=O((\log n)^{3/2})=O(\sqrt n)$.
For the outer transform the matrix of $V/2$ is diagonal, with entries
$1/(2(m_i+1))$ on block $i$. Thus $\log_2 B_*=O(s\sqrt n)=O(n)$.
Reducing each cleared weight modulo $b$ gives $\log_2 A_*=O(\sqrt n)$
and $P_f=O(n)$. Since $h'=O(\sqrt{\log n})$, both $\log_2 W$ and the
precision requests $\log_2(1/\eta),\log_2(1/\theta)$ in
\eqref{eq:precision-tables} are $O(n\sqrt{\log n})$. After the bases
have been evaluated, preparing the reduced data once costs at most $\D$. Forming a
coefficient tuple requires scans of the separate reduced tables with polynomial
work per entry. In particular the coefficients of $P(z)$ in
\eqref{eq:integer-target} are sums of at most $\D$ integers of polynomial bit
length, so they too have polynomial bit length. The same holds for all the rational
data passed to Theorem~\ref{thm:interval}, and the precision request itself is
polynomial.

\subsection{The cost per frequency}

Each interpolation uses polynomially many nodes shared over all intervals. The
short boxes in \eqref{eq:short-box-sum} have $m=2d$ variables and require
$k=O(\log\log(n+4))$ reductions. The resulting unrestricted rank $s+m+2mk$ is
$O(\sqrt n)$ since $d\log\log(n+4)=O(\sqrt n)$. Thus the endpoint and parity
choices, the paths, the short periods and the unrestricted Gaussian computation
together cost at most $\D$ per group. With $L\le Y$, \eqref{eq:interval-groups}
gives, for some constant $C_0$,
\begin{align*}
 \log_2 N_G
 &\le d\log_2\bigl(C_0(1+\log_2(2Y)+\log_2(n+2))\bigr)\\
 &\le \tfrac d2\log_2 n+O(d\log\log(n+4)).
\end{align*}
The second estimate uses $\log_2Y=n/d+O(\sqrt n)$ and $d\asymp\sqrt{n/\lambda}$.
The rational interpolation weights have polynomially many denominators of
polynomial bit length. For sums on a common dyadic grid the additional number of
integer bits is bounded by the ceiling of the logarithm of the number of terms.
Frequencies, groups and paths are generated successively. Hence a sequential scan
of the current data costs at most $\D$.

\subsection{Working space for Lemma~\ref{lem:numerical}}\label{sec:numerical-space}

We give a schedule attaining the time and space bounds simultaneously.
In Appendix~\ref{app:weights} the discriminant group and the full set
of residue vectors occur only in the existence proof. A step of the
construction keeps at most $B(H_d+2)$ candidates of length $H_d+2$.
The determinant bounds there put the entire elimination in
$(B+d)^{O(1)}\le\D$ bits. Store the $g$ resulting tables separately.
Their lengths add in the storage bound and their periods multiply
in \eqref{eq:frequency-count}.

The polynomial representatives, after clearing denominators and
Kronecker substitution, have degree and coefficient bit length at most
$\D$. The coefficient norm bound in Section~\ref{sec:digits} gives a
stopping threshold of at most $\D$ bits for the CRT modulus. Enumerate
primes and good nodes successively. Even retaining all the interpolated
residues through the threshold takes at most $\D$ bits, as the number
of primes and the number of nodes per prime are at most $\D$.
For a power-basis output the final monic reduction uses at most $\D$
successive multiplications by the companion matrix. A common denominator
of the matrix raised to the number of steps clears the new denominators,
and the matrix row sum bound gives at most $\D$ bits per coordinate.

At a node, mixed-radix counters for the outer frequencies and the
interval groups need
\[
 O\bigl(1+g+d+\log_2 N_f+\log_2 N_G\bigr)=O(X_n)
\]
bits. Theorem~\ref{thm:interval} bounds the workspace for one frequency
by $2^{O(s+d\log\log(n+4))}n^{O(1)}\le\D$. In particular the
closest-vector lists and the two successive levels of the linear
Gaussian tables have rank parameter at most $2(s+2d+4dk)$.
The quadratic phase algorithm follows a single child, with polynomial
depth and polynomial precision. We reuse this workspace for each
group and frequency.

To check the size of the outer accumulator, let $a$ be the number of
tables in Appendix~\ref{app:errors}. Round the coefficient factors and
inner sums to a common dyadic grid with $p_*$ fractional bits meeting
\eqref{eq:precision-tables}. The estimates above allow $p_*=n^{O(1)}$.
Each product then needs at most $(a+1)p_*$ fractional bits per component.
The sum of the moduli of the rounded products is at most
$N_f(1+B_*)(1+W)$ by the product error estimate. Thus a partial sum
needs only polynomially many integer bits, even in the presence of
cancellation. Within a group the common denominators described in
Appendix~\ref{app:indices} also have polynomial bit length.
No array indexed by all frequencies or all groups is formed.
Sequential scans of the resulting $\D$ working bits cost at most
another factor $\D$, absorbed in \eqref{eq:numerical}.

\subsection{Composition of the two sums}

Section~\ref{sec:deterministic} bounds the number of numerical
calls by $\D$. This adds only $O(\sqrt n)$ to the logarithm of the
cost. For $d\sim c\sqrt{n/\lambda}$ we obtain the upper bound
\begin{equation}\label{eq:leading-cost}
 2\log_2Y+\tfrac d2\lambda+O(\sqrt n)
 =\frac{2n}{d}+\frac d2\lambda+O(\sqrt n)
 =\left(\frac2c+\frac c2+o(1)\right)X_n .
\end{equation}
Since $2/c+c/2-2=(c-2)^2/(2c)$, the minimum is attained at $c=2$, as in
\eqref{eq:parameters}. Finally $(\ln 2)X_n\sim\sqrt{\ln\ell\,\ln\ln\ell}$ for the
prime-order problem. This gives the bound $L_\ell[1/2,2]$.
\clearpage
\begingroup
\small
\phantomsection

\endgroup

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\setlength{\itemsep}{.12em}
\setlength{\parskip}{0pt}
\bibitem{ABH}
Akshima, R.~Bacho, Y.-H.~Huang, E.~Kiltz, A.~Nishaburi, S.~Nooripoor,
N.~Tittelbach and E.~Wiedijk.
\href{https://eprint.iacr.org/2026/3187}{A subexponential time algorithm for elliptic curve discrete logarithm}.
Cryptology ePrint Archive, 2026/3187.
\href{https://github.com/bochum-crypto/subexponential-ecdl/blob/252d44eb1c3ec92a2ce6a7dc5dc17ce49a5a22ee/subexponential-ecdl.pdf}{Version 0.1, 28 October 2026}.

\bibitem{BL}
C.~Birkenhake and H.~Lange.
\href{https://doi.org/10.1007/978-3-662-06307-1}{\emph{Complex Abelian Varieties}}.
Second edition, Springer, 2004.

\bibitem{Carls}
R.~Carls.
\href{https://math.leidenuniv.nl/scripties/carls.pdf\#page=39}{\emph{A Generalized Arithmetic Geometric Mean}}.
PhD thesis, University of Groningen, 2004, Proposition~2.5.1.

\bibitem{C}
F.~Caucci.
\href{https://arxiv.org/abs/1902.07774}{The basepoint-freeness threshold and syzygies of abelian varieties}.
arXiv:1902.07774, Corollary~1.2.

\bibitem{CF}
R.~Chai and X.~Fan.
\href{https://github.com/raullenchai/open-research/blob/8529d621eeebb280003c4c74511ce25f45321e9d/secp256k1-lhalf/paper/secp256k1_lhalf_short_note.pdf}{Elliptic curve discrete logarithms in $L[1/2,\sqrt6]$ time --- and why Bitcoin is still 100\% safe}.
Short note and \href{https://x.com/Raullen/status/2133079403152454037}{announcement by Chai on X}, 16 December 2026.

\bibitem{FC}
G.~Faltings and C.-L.~Chai.
\emph{Degeneration of Abelian Varieties}.
Springer, 1990, Chapter~I.

\bibitem{T}
S.~D.~Galbraith.
\href{https://www.math.auckland.ac.nz/~sgal018/crypto-book/ch26.pdf}{\emph{Mathematics of Public Key Cryptography}}.
Cambridge University Press, 2012, Chapter~26.

\bibitem{Kaa}
K.~Kaarelson.
\href{https://github.com/kaarelkaarelson/fast-ecdlp/blob/9cfd7cd726fbde27bfe5d987156ceac40b480f1c/paper.pdf}{A fast algorithm for elliptic-curve discrete logarithms}.
Version 1, 31 October 2026, Theorem~1.
\href{https://github.com/kaarelkaarelson/fast-ecdlp/blob/d1deb5abe008e981206ed58cbd83012b6afc3740/v2/paper.pdf}{Version 2, 1 November 2026}.

\bibitem{H}
R.~Kannan and A.~Bachem.
Polynomial algorithms for computing the Smith and Hermite normal forms of an integer matrix.
\emph{SIAM Journal on Computing} \textbf{8} (1979), 499--507.

\bibitem{Kollar}
J.~Koll\'ar.
\href{https://doi.org/10.1090/S0894-0347-1988-0944576-7}{Sharp effective Nullstellensatz}.
\emph{Journal of the American Mathematical Society} \textbf{1} (1988), 963--975.

\bibitem{LLL}
A.~K.~Lenstra, H.~W.~Lenstra Jr. and L.~Lov\'asz.
Factoring polynomials with rational coefficients.
\emph{Mathematische Annalen} \textbf{261} (1982), 515--534.

\bibitem{LP}
H.~W.~Lenstra Jr. and C.~Pomerance.
\href{https://doi.org/10.1090/S0894-0347-1992-1137100-0}{A rigorous time bound for factoring integers}.
\emph{Journal of the American Mathematical Society} \textbf{5} (1992), 483--516.

\bibitem{LZR}
S.~Liu, B.~Zhang and K.~Ren.
\href{https://eprint.iacr.org/2026/3020}{A deterministic subexponential-time algorithm for the discrete logarithm problem}.
Cryptology ePrint Archive, 2026/3020.

\bibitem{MV}
D.~Micciancio and P.~Voulgaris.
\href{https://doi.org/10.1137/100811970}{A deterministic single exponential time algorithm for most lattice problems based on Voronoi cell computations}.
\emph{SIAM Journal on Computing} \textbf{42} (2013), 1364--1391.

\bibitem{Mill}
P.~Miller.
\href{https://x.com/paulmillr/status/2132996184528531848}{Post on X on the $\sqrt6$ bound for curves with $j=0$}.
16 December 2026.

\bibitem{AV}
J.~S.~Milne.
\href{https://www.jmilne.org/math/CourseNotes/AV.pdf}{\emph{Abelian Varieties}}.
Course notes.

\bibitem{M}
B.~Moonen.
\href{https://www.math.ru.nl/~bmoonen/BookAV/ThetaGr.pdf}{The theta group of a line bundle}.
Chapter~VIII of the notes on abelian varieties.

\bibitem{PH}
S.~C.~Pohlig and M.~E.~Hellman.
An improved algorithm for computing logarithms over $\mathrm{GF}(p)$ and its cryptographic significance.
\emph{IEEE Transactions on Information Theory} \textbf{24} (1978), 106--110.

\bibitem{S}
O.~K.~Richter and M.~Westerholt-Raum.
\href{https://arxiv.org/abs/1501.07733}{Sturm bounds for Siegel modular forms}.
arXiv:1501.07733, Lemma~2.1 and Eqs.~(2.3)--(2.4).

\bibitem{Sar}
A.~Saroha.
\href{https://eprint.iacr.org/2026/3145}{The deterministic discrete-logarithm algorithm of Liu, Zhang and Ren is slower than exhaustive search below $2^{2^{2^{524279}}}$: a parameter fix, and an extension to every elliptic curve}.
Cryptology ePrint Archive, 2026/3145.

\bibitem{Schoof85}
R.~Schoof.
\href{https://pages.cs.wisc.edu/~cs812-1/Schoof85.pdf}{Elliptic curves over finite fields and the computation of square roots mod $p$}.
\emph{Mathematics of Computation} \textbf{44} (1985), 483--494.

\bibitem{Schoof}
R.~Schoof.
Counting points on elliptic curves over finite fields.
\emph{Journal de Th\'eorie des Nombres de Bordeaux} \textbf{7} (1995), 219--254.

\bibitem{Semaev}
I.~A.~Semaev.
Evaluation of discrete logarithms in a group of $p$-torsion points of an elliptic curve in characteristic $p$.
\emph{Mathematics of Computation} \textbf{67} (1998), 353--356.

\bibitem{Descent}
The Stacks Project Authors.
\href{https://stacks.math.columbia.edu/tag/023T}{Descent of quasi-coherent modules, Tag 023T}.

\bibitem{Stange}
K.~E.~Stange.
Elliptic nets and elliptic curves.
\emph{Algebra \& Number Theory} \textbf{5} (2011), 197--229.

\bibitem{Z}
K.~Zhang.
\href{https://hexagonmath.org/pdf/2612.02490v1}{\emph{Elliptic Curve Discrete Logarithms in $L[1/2]$ Time}}.
Research preprint, 16 December 2026.
\href{https://github.com/kzoacn/math/releases/tag/ec-dlog-sqrt12-v1}{Version 1 released on 15 December 2026 UTC}.

\bibitem{ZCM}
K.~Zhang.
\href{https://github.com/kzoacn/math/blob/c2c6968e5acc5d9d74a7b25863c8f4e8d6e1413d/preprints/A-deterministic-subexponential-algorithm-for-elliptic-curve-discrete-logarithms-December-15-2026/supplement/research/README.md\#L33-L35}{Working notes on short endomorphisms and CM orders}.
Research supplement, 15 December 2026.
\end{thebibliography}
\end{document}